\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{conjecture}[theorem]{Conjecture}
\DeclareMathOperator{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}

\title{The Typical Random Game Has Fewer Nash Equilibria Than the Average\thanks{This paper is part of a continuing series of studies in game theory and economic theory by the author. Other papers in the series include \emph{Identifying a Deviator in a Coalition} (\href{https://doi.org/10.5281/zenodo.25134285}{doi:10.5281/zenodo.25134285}); \emph{Continuation Resets in Recursive Stochastic Games} (\href{https://doi.org/10.5281/zenodo.25139020}{doi:10.5281/zenodo.25139020}); \emph{Finite Private Implementation Is Undecidable} (\href{https://doi.org/10.5281/zenodo.25110340}{doi:10.5281/zenodo.25110340}); \emph{Private Information and the Limits of Coordination} (\href{https://doi.org/10.5281/zenodo.25109693}{doi:10.5281/zenodo.25109693}); \emph{How Many Private Messages Does Coordination Require?} (\href{https://doi.org/10.5281/zenodo.25105024}{doi:10.5281/zenodo.25105024}); \emph{A Finite Certificate for Exact-Equilibrium Nonexistence in Cyclic Quitting Games} (\href{https://doi.org/10.5281/zenodo.25037246}{doi:10.5281/zenodo.25037246}), the first of a group of papers on quitting games; \emph{A Doubling Construction that Makes the Lemke--Howson Algorithm Exponential from Every Starting Label on Zero-Sum Games} (\href{https://doi.org/10.5281/zenodo.24636373}{doi:10.5281/zenodo.24636373}); and \emph{Pittel's Second-Moment Conjecture for Nearly Balanced Stable Matching Markets Is False} (\href{https://doi.org/10.5281/zenodo.24634627}{doi:10.5281/zenodo.24634627}). The series continues. The current list, with a summary of each paper and links to its programs and archived versions, is at \url{https://github.com/tatashbar/tatashbar/blob/main/REPOSITORIES.md}; for the latest additions see its sections ``Computing equilibria'', ``Information design and coordination'', ``Quitting games'' and ``Matching markets''.}}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily
represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.1, 12 December 2026}
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
Let $N_n$ be the number of Nash equilibria, mixed ones included, of an $n\times n$ bimatrix game whose
$2n^2$ payoffs are independent standard normal. McLennan and Berg showed that $\E N_n=e^{\beta n+o(n)}$ with
$\beta\approx 0.2816$. We ask whether a typical game has about this many equilibria. A replica-symmetric
computation of Berg (2000), set against the annealed one of Berg and Weigt (1999), indicates that it does not; we prove this.
First, for every $\varepsilon>0$ the probability that $N_n>e^{(0.27909+\varepsilon)n}$ is at most $e^{-c(\varepsilon)n}$ for
all large $n$, so $N_n\le e^{-0.0025n}\E N_n$ with probability $1-e^{-cn}$. The proof conditions on the ``qualities'' of the
pure strategies, the row sums of the row player's payoff matrix and the column sums of the column player's, which all
equilibria share. Through an exact conditional Kac--Rice formula we show that, for every $\varepsilon>0$, the conditional
mean count given the qualities lies between $e^{(s_c-\varepsilon)n}$ and $e^{(s_c+\varepsilon)n}$ with probability
$1-e^{-c(\varepsilon)n}$, where $s_c$ is the value of an explicit variational problem; interval arithmetic certifies
$0.27908613\le s_c\le0.279088$. Second, the exponent $\beta_2=\lim\frac1n\log\E N_n^2$ exists and is given by an explicit
variational formula; we certify $\beta_2\ge0.5715780$, so $\E N_n^2/(\E N_n)^2\ge e^{0.00828n}$ for all large $n$; a
floating-point search of the variational problem (not certified) finds no larger value, and we conjecture that $\beta_2$
equals this bound. Third, for supports of size $d=\lfloor n^\iota\rfloor$, $\iota<\frac12$, the number of equilibria with $d\times d$
supports concentrates around its mean $e^{d\log(\pi(1-\iota)\log n)+o(d)}$, which gives
$\log N_n\ge(1-\varepsilon)n^\iota\log(\pi(1-\iota)\log n)$ with high probability. The mean follows from facet counts of
Gaussian polytopes, and for fixed $d\ge2$ both the mean $(1+o(1))(\pi\log n)^{d-1}/d$ and the concentration follow from
earlier work on Gaussian polytopes and from estimates of B\'ar\'any, Vempala and Vetta; we give a self-contained proof. Evaluating Berg's replica-symmetric
functional at independent payoffs gives the predicted typical rate $0.27725$, which is not proved.
\end{abstract}

\section{Introduction}

A random game is the standard benchmark for asking how many equilibria a ``generic'' strategic situation has.
For two players with $n$ strategies each and independent standard normal payoffs, McLennan and Berg
\cite{McLennanBerg2005} computed the expected number of Nash equilibria,
\begin{equation}\label{eq:MB}
\E N_n = e^{\beta n+o(n)},\qquad \beta = 0.281644\ldots,
\end{equation}
attained by equilibria whose supports contain a fraction $\alpha^*=0.3159\ldots$ of the strategies of each
player (their abstract states the error term as $O(\log n)$; we use only $o(n)$). Expected counts of this kind are the main quantitative statement about multiplicity of equilibria in
random games; see also \cite{McLennan2005,Berg1999,BergWeigt1999}. An expectation can, however, be carried by rare
games. Whether a \emph{typical} game has $e^{\beta n}$ equilibria is a separate question, and it has three
natural levels:
\begin{enumerate}
\item[(L1)] does $\frac1n\log N_n$ converge in probability, and to what constant $\beta^*$?
\item[(L2)] is $\beta^*=\beta$, or is the typical game exponentially poorer in equilibria than the mean?
\item[(L3)] how does $\E N_n^2/(\E N_n)^2$ grow: bounded, subexponentially, or exponentially?
\end{enumerate}
Statistical physics has addressed (L1) and (L2) heuristically. Berg and Weigt \cite{BergWeigt1999} computed the
``annealed'' entropy, which is $\beta$. They noted that it is an upper bound for the typical (``quenched'') entropy,
and that the replica computation of the quenched entropy differs from it by at most a few per cent.
Berg \cite{Berg1999} carried out the replica-symmetric quenched computation for payoff matrices with correlation
$\kappa$ ($\kappa=0$ is the independent case). His values lie below the annealed values of Berg and Weigt, for instance
$0.358$ against their $0.362$ at $\kappa=1$; at $\kappa=0$ his value is shown only graphically (his Figs.~1 and~2, near
$0.277$), and he reports that replica symmetry is locally stable there. Neither paper states the comparison as a
conclusion, but together these heuristic computations indicate that a typical game has exponentially fewer equilibria than
the mean; Theorem~\ref{thm:B} below proves it. The value $0.2772491$
quoted below is our numerical evaluation of Berg's replica-symmetric functional at $\kappa=0$, that is, the value of his curve
at $\kappa=0$ to more digits; like the functional, it is heuristic, not proved. Galla \cite{Galla2007}
studied the number of equilibria and replicator dynamics in related random games. Apart from the second-moment bound of
B\'ar\'any, Vempala and Vetta \cite{BaranyVempalaVetta2007} for equilibria whose supports have a fixed
size, which they use to show that such equilibria exist with high probability, we know of no rigorous result on the variance
or on the concentration of the number of mixed equilibria. Other work on random games concerns pure
equilibria \cite{Dresher1970,Powers1990,Stanford1995,RinottScarsini2000,AmietEtAl2021}, small-support equilibria and
their algorithmic use \cite{BaranyVempalaVetta2007}, evolutionarily stable strategies \cite{HartRinottWeiss2008},
zero-sum and coordination games \cite{BergEngel1998,Roberts2006}, dominance solvability \cite{AlonRudovYariv2021}, the connectivity structure of random games
\cite{DaskalakisDimakisMossel2011}, and learning and best-response dynamics
\cite{PangalloEtAl2019,AmietEtAl2021,CollevecchioEtAl2024,Heinrich2023}. For pure equilibria the count converges to a Poisson law
\cite{Powers1990,RinottScarsini2000}. For comparison with $e^{0.28n}$, the maximal number of equilibria of a
nondegenerate $n\times n$ game is exponential in $n$, between about $2.414^n/\sqrt n$ \cite{vonStengel1999} and $2.598^n/\sqrt n$ \cite{Keiding1997}.
Von Stengel's construction, which gives the lower bound, disproves the conjecture of Quint and Shubik that $2^n-1$ is the
maximum \cite{QuintShubik1997}. The closest analogue in ecology, random Lotka--Volterra systems
with uncorrelated interactions, is predicted by replica methods to have a typical number of equilibria
exponentially below the mean \cite{RosEtAl2023}; see also \cite{LacroixDoussalRos2026} for Gaussian non-reciprocal
force fields.

The mechanism behind our second main result, Theorem~\ref{thm:B} below, is a familiar one in probabilistic combinatorics.
When a count depends on a few global statistics whose fluctuations are of the same exponential order as the count, the
mean can be carried by atypical values of those statistics, and conditioning on them is the standard way to reach the
typical behaviour (and, in the examples below, to repair the second moment): compare the role of the number of edges for spanning trees, Hamilton
cycles and perfect matchings in $G(n,p)$ \cite{Janson1994}, small subgraph conditioning
\cite{RobinsonWormald1994,Janson1995}, and balanced second moments for random constraint satisfaction
\cite{AchlioptasPeres2004,CojaOghlanPanagiotou2016}. For counts of critical points of random functions, the Kac--Rice first and second
moments are the standard tool \cite{Fyodorov2004,AuffingerBenArousCerny2013,Subag2017,BenArousFyodorovKhoruzhenko2021}; the second moment
matches the squared mean in some landscapes \cite{Subag2017,Kivimae2023} and not in others, where replica methods
predict a quenched complexity strictly below the annealed one \cite{RosBenArousBiroliCammarota2019}. Whether a large
random linear system has a componentwise positive solution, which is the feasibility question behind an equilibrium of a
given support, is studied in \cite{BizeulNajim2021}. We use the conditioning only for the first moment: it gives Theorem~\ref{thm:B}, and we do not
show that it explains the second-moment excess of Theorem~\ref{thm:A}.

What is standard here is the Kac--Rice framework, the idea of conditioning on shared statistics, and the large-deviation
estimates. What is new is the following.
Our contributions are an exact Kac--Rice identity for pairs of overlapping support pairs, which gives
Theorem~\ref{thm:A} and, with an upper bound on the determinant factor, the exact second-moment exponent
(Theorem~\ref{thm:Aexact}); the identification of shared statistics for Nash equilibria (the strategy qualities) and an
exact conditional Kac--Rice formula, from which we compute the exponential rate of the conditional mean given the
qualities (Theorem~\ref{thm:cond}); the resulting bound on the typical count, Theorem~\ref{thm:B}, which proves what the replica computations of
Berg and Weigt and of Berg indicate; and a proof that the number of equilibria of each support size
$d=\lfloor n^\iota\rfloor$, $0<\iota<\frac12$, concentrates (Theorem~\ref{thm:G}; its mean also follows from a facet estimate of B\"or\"oczky, Lugosi and Reitzner,
Remark~\ref{rem:polytope}), which gives a stretched-exponential
lower bound on the typical count. For each fixed support size $d\ge2$ the mean count follows from classical results on
Gaussian polytopes and the concentration from estimates of B\'ar\'any, Vempala and Vetta (Remarks~\ref{rem:polytope}
and~\ref{rem:fixedd}); we give a self-contained proof of this case (Theorem~\ref{thm:C}), which is also the first step
towards Theorem~\ref{thm:G}. The two main theorems are
related as follows. Theorem~\ref{thm:B} alone already implies, by Cauchy--Schwarz, that the ratio in (L3) grows
exponentially, with a rate that we do not compute (see the paragraph after Theorem~\ref{thm:B}). Theorem~\ref{thm:A} gives an
explicit exponent, $0.00828$, and its proof does not use the qualities. At the optimum of the variational problem the two
supports overlap more than independent supports would ($x\approx0.40\,\alpha$ against $\alpha^2$), although an excess of
about $0.0012$ remains even at the independent overlap (Remark~\ref{rem:pairnum}). If the replica prediction
$\beta^*=0.27725$ is correct, conditioning on the qualities removes about $58\%$ of the gap $\beta-\beta^*$ between the mean
rate and the typical rate, since $(\beta-0.279088)/(\beta-0.27725)=0.58$. Whether conditioning on the qualities also
lowers the exponent of the second-moment ratio is not proved here; the heuristic Remark~\ref{rem:sanov} gives
$2\,\mathrm{KL}(\nu^*)\approx0.0025$ as a lower estimate for the part of the exponent $0.0083$ that is due to the qualities,
not as a measure of that part. Finally, every constant that a theorem states as a bound is certified by interval
arithmetic (the bound $\beta_2\le0.57157802$ mentioned in Section~\ref{sec:discussion} is not part of this claim and has not
been checked independently), and the programs are public (Section~\ref{sec:how}). The results are for iid
Gaussian payoffs; the proofs use Gaussianity in the conditional Kac--Rice formula, and we do not treat other payoff
laws.

\paragraph{Results.} We show that the ratio in (L3) grows exponentially, with an exponent given by a variational
formula, and that the typical game has exponentially fewer equilibria than the mean (the inequality in (L2)).

\begin{theorem}[Second moment]\label{thm:A}
$\liminf_{n\to\infty}\frac1n\log \E N_n^2\ge 0.5715780$, while $\frac1n\log\E N_n\to\beta\le 0.28164439$
(\cite{McLennanBerg2005} and Lemma~\ref{lem:betacert}). Hence
$\E N_n^2/(\E N_n)^2\ge e^{0.00828\,n}$ for all sufficiently large $n$.
\end{theorem}

\begin{theorem}[The typical game has exponentially fewer equilibria than the mean]\label{thm:B}
For every $\varepsilon>0$ there is $c(\varepsilon)>0$ such that $\P\big(N_n> e^{(0.27909+\varepsilon)n}\big)\le e^{-c(\varepsilon)n}$ for all large $n$.
Since $\E N_n=e^{\beta n+o(n)}$ by \eqref{eq:MB} and $\beta\ge 0.2816443$ (Lemma~\ref{lem:betacert}), $N_n/\E N_n\le e^{-0.0025 n}$ with probability at least $1-e^{-cn}$ for some $c>0$ and all large $n$.
\end{theorem}

The proof bounds the conditional mean given the $2n$ quality statistics $R=(R_i)$ (row sums of $A$) and $C=(C_j)$
(column sums of $B$), on an event of probability $1-e^{-cn}$, by $e^{(0.27909+\varepsilon)n}$ (for support fractions in
$[0.282,0.35]$; other support sizes are handled by the unconditional mean). The constant is a certified
upper bound, $0.279088$, for the value $s_c$ of a low-dimensional variational problem (a supremum over $(\alpha,r,\tau)$ of an
infimum over one multiplier, defined in Section~\ref{sec:typical}), whose numerical value (not certified) is $0.2790861$;
interval arithmetic also certifies $s_c\ge0.27908613$. This bound on the conditional mean is sharp:

\begin{theorem}[The conditional rate]\label{thm:cond}
For every $\varepsilon>0$ there is $c(\varepsilon)>0$ such that $\P\big(|\frac1n\log\E[N_n\mid R,C]-s_c|>\varepsilon\big)\le e^{-c(\varepsilon)n}$
for all large $n$.
\end{theorem}

So $s_c$ is the conditional annealed complexity, and the gap $\beta-s_c$ is exactly what a first-moment bound given the
qualities gains; to improve Theorem~\ref{thm:B} by a conditional first-moment argument one must condition on more than the
qualities. We do not prove that $s_c$ is the rate of $N_n$
itself. Theorem~\ref{thm:A}'s exponent agrees to ten digits with the replica-symmetric prediction for $m=2$ replicas,
whose saddle point is symmetric under exchange of the replicas; our lower bound uses a symmetric family of tilts of the
same form, which is consistent with the agreement.

Theorem~\ref{thm:B} alone already forces the ratio in (L3) to grow exponentially: with $a_n=e^{(0.27909+\varepsilon)n}$,
Cauchy--Schwarz gives $\E N_n\le a_n+(\E N_n^2)^{1/2}\P(N_n>a_n)^{1/2}$, hence $\E N_n^2/(\E N_n)^2\ge\frac14 e^{c(\varepsilon)n}$ for
large $n$. That rate $c(\varepsilon)$ comes from large deviations of the qualities and is not computed. What
Theorem~\ref{thm:A} adds is an explicit exponent, $0.00828$, obtained from an exact identity rather than from the quality
mechanism. Theorem~\ref{thm:Aexact} in Section~\ref{sec:exact} shows that $\beta_2=\lim\frac1n\log\E N_n^2$ exists and
equals the supremum of an explicit finite-dimensional variational problem of which Theorem~\ref{thm:A} evaluates one point
of the symmetric restriction. Floating-point searches (not certified) find the supremum at the symmetric point, which we
state as a conjecture:

\begin{conjecture}\label{conj:sharp}
$\lim_{n\to\infty}\frac1n\log\E N_n^2=\beta_2^{\rm sym}$, where $\beta_2^{\rm sym}$ is the value of the
symmetric tilt problem of Section~\ref{sec:second} (numerically $\beta_2^{\rm sym}=0.5715780083$; only the lower bound
$0.5715780$ is certified).
\end{conjecture}

By Theorem~\ref{thm:Aexact} the conjecture is equivalent to a statement about a finite-dimensional optimisation
problem, which a certified branch and bound could settle; we have not done this.

Finally, at fixed support sizes $d\ge2$ the count does concentrate (for $d=1$ it is asymptotically Poisson). Let $Z_d$ be the
number of equilibria whose supports have size $d\times d$. Theorem~\ref{thm:C} in Section~\ref{sec:fixedd} shows that
$Z_d/\E Z_d\to1$ in probability, with $\E Z_d\sim(\pi\log n)^{d-1}/d$, so $N_n/(\log n)^K\to\infty$ in probability for
every $K$. Neither half is new for fixed $d$: the asymptotic mean follows from the expected number of facets of a Gaussian
polytope, computed by R\'enyi and Sulanke \cite{RenyiSulanke1963} and Raynaud \cite{Raynaud1970} (Remark~\ref{rem:polytope}),
and the variance bound follows from the second-moment estimates of B\'ar\'any, Vempala and Vetta
\cite{BaranyVempalaVetta2007} (Remark~\ref{rem:fixedd}). We give a self-contained proof from the
pair identity, because its estimates carry over to supports of size $n^\iota$ (Theorem~\ref{thm:G}), where they give
$\log N_n\ge(1-\varepsilon)n^\iota\log(\pi(1-\iota)\log n)$ with high probability. For these supports the mean also follows
from a facet estimate of B\"or\"oczky, Lugosi and Reitzner \cite{BoroczkyLugosiReitzner2024} (Remark~\ref{rem:polytope});
what is new there is the concentration.

\paragraph{Mechanism.} Because mixed strategies sum to one, the payoff of row $i$ against any mixed strategy $y$
of the column player is $R_i/n+\tilde a_i\cdot y$, where $R_i=\sum_j a_{ij}$ is the row sum and
$\tilde a_i$ is the row centred at its mean. The row sums are independent $N(0,n)$ variables, so $t_i=R_i/\sqrt n$ is standard normal, and each enters
every equilibrium that the row could belong to: a row with a high sum is in many supports, a row with a low sum in
few. All equilibria of a game therefore depend on the same qualities
$(R_i)$ of the rows of $A$ and $(C_j)$ of the columns of $B$. These are only $2n$ numbers, so their empirical law
has large deviations on the scale $e^{-cn}$, the same scale as the count itself. What we prove is that on events of
probability $1-e^{-cn}$ for the qualities, the conditional mean count is at most $e^{(0.27909+\varepsilon)n}$, exponentially below
$\E N_n$, so the mean is carried by atypical quality profiles; numerically these are profiles that are less dispersed
than $N(0,1)$ (Remark~\ref{rem:sanov}). Column sums of $A$ and row sums of $B$ play no role: adding a
constant to a column of $A$ does not change any best response. This mechanism concerns the first moment; the proof of
Theorem~\ref{thm:A} does not use it.

\paragraph{What remains open.} We do not prove that $\frac1n\log N_n$ converges, nor any exponential lower bound
$N_n\ge e^{cn}$ with high probability; what we prove is a stretched-exponential lower bound, $\log N_n\ge(1-\varepsilon)n^\iota\log(\pi(1-\iota)\log n)$ with high probability for every $\iota<\frac12$ (Corollary~\ref{cor:polylog} and Theorem~\ref{thm:G}). The replica-symmetric computation (Section~\ref{sec:replica}) predicts
$\beta^*=0.2772491$, below the conditional rate $s_c=0.27909$; $\beta^*$ is heuristic, and if it is right, conditioning on the qualities accounts for about 58\% of the gap $\beta-\beta^*$.

\paragraph{Status of this version.} This is version v1.1. It differs from version v1.0 only in the report on the certificate \texttt{certcond\_sharp.py}, which has now been rerun in full on a second machine with the same result (Section~\ref{sec:how} and Appendix~\ref{app:cert}); no statement, proof or constant changed. Two further computations are reported at the end of
Section~\ref{sec:discussion} but are not part of the results; updates will be posted at
\url{https://github.com/tatashbar/typical-random-game-fewer-nash-equilibria}.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}ll@{}}
\hline
Symbol & Meaning\\\hline
$N_n$, $N_{n,k}$ & number of Nash equilibria; those with support size $k$\\
$E(I,J)=E_A\cap E_B$ & event that the support pair $(I,J)$ carries an equilibrium\\
$\alpha=k/n$ & support fraction\\
$\beta$, $\beta^*$ & annealed rate $\lim\frac1n\log\E N_n$; replica-symmetric prediction of the typical rate\\
$g(\alpha,u)$, $G(\alpha)$ & one-factor first-moment functional and its maximum over $u$ (Lemma~\ref{lem:jensen}, Corollary~\ref{cor:everyalpha})\\
$R_i$, $C_j$, $t_i$ & qualities: row sums of $A$, column sums of $B$; $t_i=R_i/\sqrt n$\\
$m_1,m_2,r$ & empirical absolute and second moments of $k$ standard normals, $r=m_2/m_1^2\ge1$\\
$\Lambda$, $I(r)$ & log-moment generating function of $(|g_1|,g_1^2)$; large-deviation rate of $r$\\
$\sigma,\tau,u$ & $\sigma=\sqrt{\alpha/(r-\alpha)}$, threshold $\tau$, and $u=\tau/\sqrt{1+\sigma^2}$\\
$\Psi(\sigma,\tau,\lambda)$, $c(\sigma)$ & $\E\log(\Phi(\tau-\sigma Z)+e^\lambda\varphi(\tau-\sigma Z))$; base multiplier\\
$\mathcal B(\alpha,r,\tau)$ & exponent of the conditional one-factor sum (Proposition~\ref{prop:C3})\\
$s_1$, $s_c$ & conditional variational value per factor; $s_c=\sup_\alpha2s_1(\alpha;N(0,1))\approx0.2790861$ (numerical)\\
$\mathcal J(u)$ & $\sup_\alpha2g(\alpha,u)=2\log(\Phi(u)+\frac12e^{-u^2/2})$ (Lemmas~\ref{lem:reduction} and~\ref{lem:certcond})\\
$\Delta(z)$, $\Delta_0(z)$ & conditional determinant factor and its value at $\mu_I=0$ (Lemmas~\ref{lem:C1} and~\ref{lem:D2})\\
$c_m$ & $\E|\det G|=\prod_{d\le m}\E\chi_d$ for an $m\times m$ Gaussian $G$; $c_{k-1}=2^{(k-1)/2}\Gamma(k/2)/\Gamma(1/2)$\\\hline
\end{tabular}
\caption{Main notation.}\label{tab:notation}
\end{table}

\section{The model and the one-support formula}\label{sec:one}

Let $A,B$ be $n\times n$ matrices with independent $N(0,1)$ entries; player 1 (rows) receives $x^\top Ay$ and
player 2 (columns) $x^\top By$. With probability one the game is nondegenerate, every equilibrium has supports
$I$ (rows) and $J$ (columns) with $|I|=|J|$, and each support pair carries at most one equilibrium. Write
$N_n=\sum_{(I,J)}\one\{E(I,J)\}$.

\begin{lemma}[Factorisation]\label{lem:fact}
$E(I,J)=E_A(I,J)\cap E_B(I,J)$, where $E_A(I,J)$ is the event that there are $y\in\R^J$, $y>0$,
$\one^\top y=1$, and $v\in\R$ with $(Ay)_i=v$ for $i\in I$ and $(Ay)_i<v$ for $i\notin I$; and $E_B(I,J)$ is the
analogous event for $B$ with rows and columns exchanged. $E_A(I,J)$ is measurable with respect to the columns
$A_{\cdot J}$ and $E_B(I,J)$ with respect to the rows $B_{I\cdot}$. In particular $\P(E(I,J))=p_k^2$ with
$p_k=\P(E_A(I,J))$, $k=|I|$.
\end{lemma}

\begin{lemma}[One support]\label{lem:one}
Let $k=|I|=|J|$, $M=A_{IJ}$ and $z=M^{-1}\one$. Then $z$ has a rotation-invariant law, so $|z|$ is independent of
the direction $\hat z=z/|z|$, which is uniform on the sphere, and $1/|z|$ has the law of $|T|$ with $T\sim N(0,1/k)$.
$E_A(I,J)$ holds iff either $\hat z$ lies in the open positive orthant and $a_i\cdot\hat z<1/|z|$ for all $i\notin I$, or $\hat z$
lies in the open negative orthant and $a_i\cdot\hat z>1/|z|$ for all $i\notin I$. Consequently
\[
p_k = 2^{1-k}\,\E\big[\Phi(T)^{\,n-k}\big],\qquad T\sim N(0,1/k),
\]
and $\E N_n=\sum_k\binom nk^2p_k^2$.
\end{lemma}

\begin{proof}
For $y=z/\one^\top z$ and $v=1/\one^\top z$ the equalities $(My)_i=v$ hold, $y>0$ iff $z$ is one-signed, and
$(Ay)_i<v$ iff $a_i\cdot z<1$ when $\one^\top z>0$ (reversed otherwise). By the Kac--Rice formula for the map
$z\mapsto Mz-\one$, the density of $z$ is $\E[|\det M|\mid Mz=\one]\prod_{i\in I}\varphi(1/|z|)/|z|$. Given
$Mz=\one$, in an orthonormal basis $(\hat z,e_2,\dots,e_k)$ the matrix $M$ has first column $\one/|z|$ and an
independent $k\times(k-1)$ Gaussian block $H$, so $\E[|\det M|\mid Mz=\one]=|z|^{-1}\E|\det[\one,H]|$ does not
depend on the direction of $z$. Hence the density of $z$ is a function of $|z|$, and in polar coordinates the
density of $T=1/|z|$ on $(0,\infty)$ is proportional to $e^{-kT^2/2}$. For $i\notin I$, the $a_i\cdot\hat z$ are iid $N(0,1)$
and independent of $z$, so the outside rows contribute $\Phi(1/|z|)^{n-k}$ in the positive orthant and
$\Phi(-1/|z|)^{n-k}$ in the negative orthant. Each orthant has probability $2^{-k}$, so
$p_k=2^{-k}\E[\Phi(|T|)^{n-k}+\Phi(-|T|)^{n-k}]=2^{1-k}\E[\Phi(T)^{n-k}]$ by the symmetry of $T$.
\end{proof}

\begin{remark}[Gaussian polytopes]\label{rem:polytope}
Lemma~\ref{lem:one} has a geometric reading. $E_A(I,J)$ is the event that the points $a_{iJ}\in\R^k$, $i\in I$, span a facet
of the convex hull $P_n(k)$ of the $n$ points $a_{iJ}$, $1\le i\le n$, whose outer normal lies in the open positive orthant
(the ``useful'' facets of B\'ar\'any, Vempala and Vetta \cite{BaranyVempalaVetta2007}). The law of these points is invariant
under changes of sign of coordinates, so each of the $2^k$ orthants carries the same expected number of facet normals, and
$2\binom nk\E[\Phi(T)^{n-k}]=2^k\binom nkp_k$ is the expected number of facets $\E f_{k-1}(P_n(k))$ of a Gaussian polytope.
Hence $\E N_{n,k}=\big(2^{-k}\E f_{k-1}(P_n(k))\big)^2$, where $N_{n,k}$ is the number of equilibria with supports of size $k$
(B\'ar\'any, Vempala and Vetta \cite[Lemma~5]{BaranyVempalaVetta2007} state $\E N_{n,k}$ as the square of the expected number
of useful facets). Part~(a) of Theorem~\ref{thm:C} therefore also follows from the classical asymptotic
$\E f_{d-1}(P_n(d))=(1+o(1))\,2^d\pi^{(d-1)/2}d^{-1/2}(\log n)^{(d-1)/2}$ for fixed $d$, due to R\'enyi and Sulanke
\cite{RenyiSulanke1963} for $d=2$ and to Raynaud \cite{Raynaud1970} for $d\ge3$ (we take the statement from
\cite[eq.~(1)]{BoroczkyLugosiReitzner2024}). For $d$ growing with $n$, Theorem~1.1 of B\"or\"oczky, Lugosi and Reitzner \cite{BoroczkyLugosiReitzner2024}
(for $d\ge78$ and $n\ge e^ed$) gives $2^{-d}\E f_{d-1}(P_n(d))=\big((\pi+o(1))\log\frac nd\big)^{(d-1)/2}$ as $n/d\to\infty$;
with the identity above and $d=\lfloor n^\iota\rfloor$ this gives part~(a) of Theorem~\ref{thm:G}. We give direct proofs of
Theorems~\ref{thm:C}(a) and~\ref{thm:G}(a) because their estimates are needed for the second moments.
\end{remark}

Laplace's method gives
\begin{equation}\label{eq:beta}
\beta=\max_{\alpha\in(0,1),\,s\in\R}\;2\Big[H(\alpha)-\alpha\log 2+(1-\alpha)\log\Phi(s)-\tfrac{\alpha}{2}s^2\Big],
\end{equation}
$H$ the binary entropy. This is McLennan and Berg's rate.

\begin{lemma}[Closed form of $\beta$]\label{lem:betacert}
$\beta=2\log\big(\Phi(\sqrt{2/\pi})+\frac12e^{-1/\pi}\big)=0.28164438249643\ldots$, attained at $s^*=\sqrt{2/\pi}$ and
$\alpha^*=e^{-1/\pi}/\big(2\Phi(\sqrt{2/\pi})+e^{-1/\pi}\big)=0.31591589\ldots$. In particular $0.2816443\le\beta\le0.28164439$.
\end{lemma}
\begin{proof}
For $a,b>0$, $\sup_{\alpha\in(0,1)}[H(\alpha)+(1-\alpha)\log a+\alpha\log b]=\log(a+b)$, attained at $\alpha=b/(a+b)$ (Gibbs). With
$a=\Phi(s)$ and $b=\frac12e^{-s^2/2}$ the bracket in \eqref{eq:beta}, maximised over $\alpha$, is $\log(\Phi(s)+\frac12e^{-s^2/2})$. Its
derivative in $s$ is $e^{-s^2/2}(\frac1{\sqrt{2\pi}}-\frac s2)/(\Phi(s)+\frac12e^{-s^2/2})$, positive for $s<\sqrt{2/\pi}$ and negative after, so
the maximum over $s$ is at $s^*=\sqrt{2/\pi}$. The digits are from a 120-bit ball evaluation (\texttt{code/beta\_lower.py}; the
earlier branch and bound \texttt{code/beta\_cert.py} gives the same upper bound independently).
\end{proof}
\section{The second moment}\label{sec:second}

\subsection{Pair formula}
Take two support pairs $(I_s,J_s)$, $s=1,2$, with $|I_s|=|J_s|=k$, $|I_1\cap I_2|=a$, $|J_1\cap J_2|=b$. By
Lemma~\ref{lem:fact}, $\P(E(I_1,J_1)\cap E(I_2,J_2))=q(a,b)\,q(b,a)$, where $q(a,b)$ is the probability that both
$A$-events hold (rows overlap $a$, columns overlap $b$); for $B$ the roles of rows and columns are exchanged.
Write $J=J_1\cup J_2$, $m=|J|=2k-b$, $a_i\in\R^J$ for row $i$ of $A$ restricted to $J$, $M_s=A_{I_sJ_s}$, and $\tilde v\in\R^J$
for $v\in\R^{J_s}$ extended by zeros. $S^{k-1}_+$ is the positive orthant of the unit sphere of $\R^{J_s}$.

\emph{Signed polar coordinates.} Off a null set, $E_A(I_s,J_s)$ holds iff $z_s=M_s^{-1}\one$ is one-signed and, for
$i\notin I_s$, $a_{iJ_s}\cdot z_s<1$ if $\one^\top z_s>0$ and $>1$ if $\one^\top z_s<0$. Write $z_s=\epsilon_s|z_s|u_s$
with $u_s\in S^{k-1}_+$, $\epsilon_s=\pm1$, and $T_s=\epsilon_s/|z_s|$. Then, in both signs, the conditions read
\begin{equation}\label{eq:polar}
a_i\cdot\tilde u_s=T_s\ (i\in I_s),\qquad a_i\cdot\tilde u_s<T_s\ (i\notin I_s),
\end{equation}
and $\rho:=\tilde u_1\cdot\tilde u_2\ge0$, since both directions are nonnegative.

\emph{The conditioning measure.} For $u=(u_1,u_2)$ with $\rho<1$ and $T\in(\R\setminus\{0\})^2$, let $\mathcal C(u,T)$ be the
product law on $(\R^J)^n$ whose $i$-th factor is $N(0,I_m)$ conditioned first on the equalities in \eqref{eq:polar} that
apply to row $i$ (a nondegenerate Gaussian regression, since $\tilde u_1,\tilde u_2$ are linearly independent when $\rho<1$) and then
on the inequalities that apply to it (events of positive probability). Put $V_s=|\det M_s|/(|T_s|\sqrt k)$,
$c_m=\prod_{d\le m}\E\chi_d$, and $\mathcal R(u,T)=\E_{\mathcal C(u,T)}[V_1V_2]/c_{k-1}^2$.

The next lemma specialises the standard Rice formula for the zeros of a random field \cite{AzaisWschebor2009} to an
affine field with a discontinuous mark $\Theta$; we include the short proof because of the mark.

\begin{lemma}[Rice formula for an affine field]\label{lem:affrice}
Let $F(z)=(M_1z_1-\one,M_2z_2-\one)$ on $\R^{2k}$, with unique zero $z^*$ almost surely, and let $O$ be the set of $z$ with
$z_1,z_2\ne0$ and $\tilde z_1,\tilde z_2$ linearly independent. For $z\in O$ the law of $F(z)$ is nondegenerate Gaussian with
density $p_z$, and the conditional law of $A$ given $F(z)=w$ is the Gaussian regression. Let $h\ge0$ be measurable (it need
not be continuous) and let $\Theta(A,z)\in\{0,1\}$ be measurable with (a) $\Theta(A,\cdot)$ continuous at $z^*$ almost surely, and
(b) for each $z\in O$, $w\mapsto\E[|\det M_1||\det M_2|\Theta(A,z)\mid F(z)=w]$ continuous and locally bounded, uniformly for $z$ in
compact subsets of $O$. Then
\[
\E[h(z^*)\Theta(A,z^*);z^*\in O]=\int_Oh(z)\,p_z(0)\,\E\big[|\det M_1||\det M_2|\,\Theta(A,z)\,\big|\,F(z)=0\big]\,dz,
\]
the conditional expectation being the Gaussian regression, which is continuous in the conditioning value.
\end{lemma}
\begin{proof}
Rows are independent. For $i\in I_1\cap I_2$ the pair $(a_i\cdot\tilde z_1,a_i\cdot\tilde z_2)$ has covariance
$\mathrm{Gram}(\tilde z_1,\tilde z_2)$, invertible on $O$; other rows give $N(\cdot,|z_s|^2)$. Let $h$ be continuous with compact
support in $O$ and $\delta_\varepsilon$ an approximate identity. Since $F$ is affine and invertible with linear part
$D=\mathrm{diag}(M_1,M_2)$, the substitution $w=F(z)$ gives
$\int\delta_\varepsilon(F(z))|\det D|h(z)\Theta(A,z)\,dz=\int\delta_\varepsilon(w)\,(h\Theta)(A,F^{-1}(w))\,dw$, which tends to
$h(z^*)\Theta(A,z^*)$ whenever $\Theta(A,\cdot)$ is continuous at $z^*$, almost surely the case, and is bounded by
$\sup h$. Taking expectations, bounded convergence and Fubini give
$\E[h\Theta(z^*)]=\lim_\varepsilon\int h(z)\int\delta_\varepsilon(w)p_z(w)\E[|\det D|\Theta\mid F(z)=w]\,dw\,dz$. Given $F(z)=w$
the rows are Gaussian with mean affine in $w$ and fixed covariance. Hence $p_z(w)$ is continuous in $(z,w)$ on
$O\times\R^{2k}$, and by (b) so is the product $p_z(w)\E[|\det D|\Theta\mid F(z)=w]$ in $w$, with a bound uniform over
$z\in\operatorname{supp}h$ and $|w|\le1$ (a compact set of $z$ in $O$, on which the covariance of $F(z)$ has eigenvalues bounded
away from $0$). For $\varepsilon\le1$ the inner integral therefore converges, for each $z$, to its value at $w=0$ and is
bounded uniformly in $z\in\operatorname{supp}h$; dominated convergence in $z$ gives the formula for continuous $h$ with
compact support in $O$. Both sides are Borel measures in $h$ on the open set $O$ (the right side by Tonelli), the left
one finite, and they agree on continuous $h$ with compact support; so they are the same measure, and the formula holds for
all measurable $h\ge0$.
\end{proof}
For the indicators $\Theta$ of the strict inequalities in \eqref{eq:polar}, (a) holds because $z^*$ is almost surely not on
the boundary of any of them. For (b), fix a compact set $O_c\subset O$. Given $F(z)=w$, the rows $a_i\in\R^J$ are independent,
and $A_{\cdot J}=m_z(w)+Y_z$, where the conditional mean $m_z(w)$ is affine in $w$ with coefficients continuous in $z\in O$
(the regression formulas involve only $\mathrm{Gram}(\tilde z_1,\tilde z_2)^{-1}$ and $|z_s|^{-2}$), and $Y_z$ is a centred Gaussian
matrix whose law does not depend on $w$ and whose rows have covariances that are orthogonal projections. So $|m_z(w)|\le C$
for $z\in O_c$ and $|w|\le1$, and $|Y_z|$ is stochastically dominated by the norm of a standard Gaussian $n\times m$ matrix.
By Hadamard's inequality $|\det M_1\det M_2|\le|A_{\cdot J}|^{2k}\le(C+|Y_z|)^{2k}$, whose expectation is bounded uniformly for
$z\in O_c$ and $|w|\le1$; this is the local bound in (b). For continuity at $w_0$, with $z\in O$ fixed: as $w\to w_0$,
$m_z(w)+Y_z\to m_z(w_0)+Y_z$ surely, the determinants are continuous, and $\Theta(\cdot,z)$ is continuous off the hyperplanes
$\{a_i\cdot\tilde z_s=1\}$, $i\notin I_s$, that bound the inequalities. Each of these is null for the law of
$m_z(w_0)+Y_z$: for $i\notin I_1\cup I_2$ the variable $a_i\cdot\tilde z_s$ is unconstrained, with variance $|z_s|^2>0$, and for
$i\in I_1\setminus I_2$ the conditional variance of $a_i\cdot\tilde z_2$ given $a_i\cdot\tilde z_1$ is
$|z_2|^2-(\tilde z_1\cdot\tilde z_2)^2/|z_1|^2>0$ on $O$ (symmetrically for $I_2\setminus I_1$). Dominated convergence, with the
dominating function $(C+|Y_z|)^{2k}$, gives the continuity in (b).
The marks $\Theta$ may share entries with $M_1,M_2$ (for $i\in I_1\setminus I_2$ the inequality of support 2 uses
entries of $M_1$): $\Theta$ enters inside the conditional expectation, jointly with the determinants. Finally, for distinct support pairs (the only case used: $a=b<k$ in Section~\ref{sec:second} and $(a,b)\ne(k,k)$ in
Section~\ref{sec:fixedd}),
$\{z^*\notin O\}$ is null on the event that $z^*$ is one-signed: dependence forces $J_1=J_2$ and $z_2^*=cz_1^*$, and a row
of $I_1\triangle I_2$, independent of the other support's matrix, would satisfy an equality with probability $0$.

\begin{proposition}[Kac--Rice pair identity]\label{prop:pair}
Let $u_1,u_2$ be independent and uniform on $S^{k-1}_+$ and $T_1,T_2$ iid $N(0,1/k)$, independent of $u$. Then
\[
q(a,b)=2^{2-2k}\,\E\big[\mathcal W(\rho,T_1,T_2)\,\mathcal R(u,T)\big],
\]
\[
\mathcal W=L^{a}\,\Phi\!\Big(\tfrac{T_2-\rho T_1}{\sqrt{1-\rho^2}}\Big)^{k-a}\Phi\!\Big(\tfrac{T_1-\rho T_2}{\sqrt{1-\rho^2}}\Big)^{k-a}
\Phi_2(T_1,T_2;\rho)^{\,n-2k+a},\quad L=\frac{\varphi_2(T_1,T_2;\rho)}{\varphi(T_1)\varphi(T_2)},
\]
where $\Phi_2(\cdot,\cdot;\rho)$ and $\varphi_2$ are the bivariate normal distribution function and density.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:affrice} with $h=\one\{z\text{ one-signed}\}$ and $\Theta$ the product of the inequality indicators
in \eqref{eq:polar}. (i) The density of $a_i\cdot\tilde z_s$ at $1$ is $|T_s|$ times that of $a_i\cdot\tilde u_s$ at $T_s$, so
$p_z(0)=|T_1|^k|T_2|^k\varphi(T_1)^k\varphi(T_2)^kL^a$. (ii) Given $F(z)=0$ the rows are independent and $\Theta$ is a product
over rows, so $\E[|\det D|\Theta\mid F=0]=\P(\Theta=1\mid F=0)\,\E_{\mathcal C}[|\det M_1||\det M_2|]$. A row outside
$I_1\cup I_2$ contributes $\Phi_2(T_1,T_2;\rho)$; a row in $I_1\setminus I_2$ has $a_i\cdot\tilde u_2\sim N(\rho T_1,1-\rho^2)$ given
$a_i\cdot\tilde u_1=T_1$, so it contributes $\Phi((T_2-\rho T_1)/\sqrt{1-\rho^2})$, and symmetrically; the product is $\mathcal W/L^a$.
(iii) $\E_{\mathcal C}[|\det M_1||\det M_2|]=k|T_1||T_2|c_{k-1}^2\mathcal R$. (iv) $dz_s=|T_s|^{-k-1}dT_s\,d\sigma(u_s)$. The
powers of $|T_s|$ cancel, leaving $q=\iint d\sigma(u_1)d\sigma(u_2)\iint dT_1dT_2\,k\,\varphi(T_1)^k\varphi(T_2)^k\mathcal W c_{k-1}^2\mathcal R$.
(v) With $\varphi(T)^k=(2\pi)^{-(k-1)/2}k^{-1/2}n_k(T)$, $n_k$ the $N(0,1/k)$ density, and
$\int_{S^{k-1}_+}f\,d\sigma=|S^{k-1}|2^{-k}\E_uf$, the constant is $(2^{-k}c_{k-1}|S^{k-1}|(2\pi)^{-(k-1)/2})^2=2^{2-2k}$, by
$c_{k-1}=2^{(k-1)/2}\Gamma(k/2)/\Gamma(1/2)$ and $|S^{k-1}|=2\pi^{k/2}/\Gamma(k/2)$.
\end{proof}

The four factors of $\mathcal W$ correspond to the four kinds of rows. With $b=0$, $\rho=0$ and $\mathcal R$ factorises into two
one-support factors equal to $1$ (as in the proof of Lemma~\ref{lem:one}, $\E|\det[\one,H]|=\sqrt k\,c_{k-1}$ for an iid Gaussian
$k\times(k-1)$ matrix $H$), so $q=p_k^2$. The identity was checked against direct
simulation in six small configurations with $n=3,4$: $2\cdot10^5$ games for the direct estimate and $4\cdot10^4$ samples of
the right side (one configuration pairs a pure equilibrium with a $2\times2$ one, so the two supports have different sizes; this is outside Proposition~\ref{prop:pair} as stated, and the script uses the same
formula with $k$ replaced by the size $k_s$ of support $s$ wherever it refers to that support), which agree within two
combined standard errors in every case (for instance $0.02235\pm0.00033$ against
$0.02245\pm0.00032$; \texttt{code/kr\_exact.py}).

Positivity is the source of correlation: $\rho>0$ whenever the column supports overlap, and by Slepian's inequality
$\Phi_2(t,t;\rho)>\Phi(t)^2$. Lemma~\ref{lem:firstorder} below shows that, at the McLennan--Berg saddle and at the
overlap $x=\alpha^2$ of independent supports, the expansion of the pair exponent at $\rho=0$ has no first-order term. This
is a statement about the pair functional near orthogonal directions, not about typical pairs: for independent uniform
directions $\rho$ is not small (by the law of large numbers used in the proof of Theorem~\ref{thm:A}, with no tilt,
$\rho\to2x/(\pi\alpha)$, which is about $0.21$ when $x=\alpha^2$ and $\alpha\approx0.33$). Lemma~\ref{lem:firstorder} is not used in
the proofs.

\subsection{The determinant factor}

\begin{lemma}[Determinants, lower bound]\label{lem:D1}
Fix $t_0>0$. Let $u_2^\cap\in\R^{J_1}$ equal $u_2$ on $J_1\cap J_2$ and $0$ on $J_1\setminus J_2$, and let $\mathcal T$ be the set of
$(u_1,u_2,T_1,T_2)$ with $|T_s|\in[t_0,1/t_0]$, $\rho\le1-t_0$, $\zeta:=|u_2^\cap-\rho u_1|\ge t_0$ and $\varsigma:=(1-|u_2^\cap|^2)^{1/2}\ge t_0$, and the same
two conditions with $1$ and $2$ exchanged ($u_1^\cap\in\R^{J_2}$ equal to $u_1$ on $J_1\cap J_2$ and $0$ elsewhere; these are used for
$s=2$). (The condition $\zeta\ge t_0$ is not needed in the proof.) There are $C,n_0$, depending
only on $t_0$ and on the ratios $k/n$, $a/n$, $b/n$, such that $\mathcal R\ge n^{-C}$ on $\mathcal T$ for $n\ge n_0$.
\end{lemma}

\begin{proof}
It suffices that $\P_{\mathcal C(u,T)}(V_s\ge n^{-C}c_{k-1})\ge 3/4$ for $s=1,2$: then both hold with probability at
least $1/2$, and no independence between $V_1$ and $V_2$ is needed. The sign of $T_s$ plays no role below: $T_1$ cancels
in $V_1$, and the bounds on the conditional laws of the $z_i$ use only $|T_s|\le1/t_0$ and $\rho\le1-t_0$. Take $s=1$ and write $u_2^\cap=\rho u_1+\zeta f_1$
with $f_1\perp u_1$; complete $(u_1,f_1)$ to an orthonormal basis $(f_0=u_1,f_1,\dots,f_{k-1})$ of $\R^{J_1}$. The
constraints on a row $i\in I_1$ involve $a_{iJ_1}$ only through $a_{iJ_1}\cdot u_1$ and $a_{iJ_1}\cdot u_2^\cap$: indeed
$a_i\cdot\tilde u_2=a_{iJ_1}\cdot u_2^\cap+\varsigma w_i$, where $w_i$ is the standard Gaussian $\varsigma^{-1}\sum_{j\in J_2\setminus J_1}a_{ij}u_{2j}$, which
involves only entries outside $J_1$. So $G=(a_{iJ_1}\cdot f_j)_{i\in I_1,\,j\ge2}$ is an iid Gaussian $k\times(k-2)$ matrix,
independent of $z=(a_{iJ_1}\cdot f_1)_{i\in I_1}$ and of the $w_i$, and $a_{iJ_1}\cdot u_1=T_1$. Since $\det M_1=T_1\det[\one,z,G]$ in this
basis, $V_1=|\det[\one,z,G]|/\sqrt k$ and
\[
|\det[\one,z,G]|=\operatorname{vol}_{k-2}(G)\;|P\one\wedge Pz|,
\]
with $P$ the projection onto the uniformly distributed plane $\operatorname{span}(G)^\perp$, independent of $z$.

(i) $\operatorname{vol}(G)=\prod_{d=3}^k\chi_d$ with independent factors. Since $\E\log\chi_d=\frac12(\psi(\frac d2)+\log2)$ and
$\operatorname{Var}\log\chi_d=\frac14\psi'(\frac d2)$, the bounds $\psi(y)\ge\log y-1/y$, $\psi'(y)\le1/y+1/y^2$ and $\log\E\chi_d\le\frac12\log d$
give $\E\log\chi_d\ge\log\E\chi_d-1/d$ and $\operatorname{Var}\log\chi_d\le 1/d$ for $d\ge2$. As $\sum_{d=3}^k1/d\le\log k$, $\E\log\operatorname{vol}(G)\ge\log\E\operatorname{vol}(G)-\log k$ and $\operatorname{Var}\log\operatorname{vol}(G)\le\log k$, so Chebyshev's
inequality at four standard deviations gives $\operatorname{vol}(G)\ge k^{-1}e^{-4\sqrt{\log k}}\E\operatorname{vol}(G)\ge k^{-2}e^{-4\sqrt{\log k}}c_{k-1}$ with
probability $\ge 15/16$ (using $\E\operatorname{vol}(G)=c_{k-1}\E\chi_k/(\E\chi_1\E\chi_2)\ge c_{k-1}$, and the weaker power $k^{-2}$ only for
uniformity in what follows).
(ii) For fixed $a,b$ and a uniform plane, $\P(|Pa\wedge Pb|\le\eta|a\wedge b|/(2k))\le\eta+2e^{-k/16}$: the relevant
$2\times2$ Gaussian determinant $g_1g_4-g_2g_3$ has the Laplace density $\frac12e^{-|x|}$, and the norms of the two
Gaussian vectors spanning the plane exceed $\sqrt{2k}$ with probability at most $e^{-k/16}$ each.
(iii) $|\one\wedge z|^2=k|z|^2-(\one\cdot z)^2=k\,\|z-\bar z\one\|^2$. Under $\mathcal C$ the $z_i$ are independent, with
$\rho T_1+\zeta z_i+\varsigma w_i=T_2$ for $i\in I_1\cap I_2$ and $<T_2$ for $i\in I_1\setminus I_2$. In the first case $z_i$ is Gaussian
with variance $\varsigma^2/(\zeta^2+\varsigma^2)\ge t_0^2$, since $\zeta^2+\varsigma^2=1-\rho^2\le1$, and with a mean that is bounded on $\mathcal T$. In the second, $z_i$ is a standard normal conditioned on the event
$\{\zeta z_i+\varsigma w_i<T_2-\rho T_1\}$, whose probability $p_i=\Phi((T_2-\rho T_1)/\sqrt{\zeta^2+\varsigma^2})$ is at least some $p_0(t_0)>0$ on $\mathcal T$;
its density is at most $1/(\sqrt{2\pi}p_0)$, so every interval of length $h=\sqrt{2\pi}p_0/2$ has conditional mass at most
$\frac12$, which gives $\operatorname{Var}z_i\ge h^2/8$; and $\E z_i^4\le3/p_0$. So in both cases $\E z_i^4\le c_4$ for a constant
$c_4=c_4(t_0)$. With $\sigma_0^2=\min(t_0^2,h^2/8)$,
$\E\|z-\bar z\one\|^2=(1-\frac1k)\sum_i\operatorname{Var}z_i+\sum_i(\E z_i-\overline{\E z})^2\ge(k-1)\sigma_0^2$. For the variance, write
$\|z-\bar z\one\|^2=S-Y^2/k$ with $S=\sum_iz_i^2$ and $Y=\sum_iz_i=\E Y+Y_0$, where $|\E Y|\le c_4^{1/4}k$ and $Y_0=\sum_iy_i$
with independent centred $y_i$, $\E y_i^4\le8(\E z_i^4+(\E z_i)^4)\le16c_4$ and $\E y_i^2\le4c_4^{1/2}$. By independence
$\operatorname{Var}S\le\sum_i\E z_i^4\le c_4k$, $\E Y_0^2\le4c_4^{1/2}k$ and $\E Y_0^4\le\sum_i\E y_i^4+3(\sum_i\E y_i^2)^2\le16c_4k+48c_4k^2$. Since
$Y^2-(\E Y)^2=2(\E Y)Y_0+Y_0^2$, $\operatorname{Var}(Y^2/k)\le\E(2(\E Y)Y_0+Y_0^2)^2/k^2\le(8(\E Y)^2\E Y_0^2+2\E Y_0^4)/k^2\le32c_4k+O(1)$. Hence
$\operatorname{Var}\|z-\bar z\one\|^2\le2\operatorname{Var}S+2\operatorname{Var}(Y^2/k)=O(k)$, and Chebyshev gives $\|z-\bar z\one\|^2\ge(k-1)\sigma_0^2/2$ with
probability $1-O(1/k)$. Combining (i)--(iii) with $\eta=1/8$ gives $V_1\ge n^{-C}c_{k-1}$ with probability at least $3/4$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A}}
Fix $0<x<\alpha<\frac12$, $k=\lfloor\alpha n\rfloor$, $a=b=\lfloor xn\rfloor$. Restricting $\E N_n^2$ to pairs with these sizes
and overlaps, each summand equals $q(a,a)^2$, and their number is $e^{2nc(\alpha,x)+O(\log n)}$ with
$c(\alpha,x)=H(\alpha)+\alpha H(x/\alpha)+(1-\alpha)H(\tfrac{\alpha-x}{1-\alpha})$. Since $2^{2-2k}=e^{-2\alpha n\log2+O(1)}$, it
suffices to bound $\frac1n\log\E[\mathcal W\mathcal R]$ from below.

\emph{Directions as Gaussians and a tilt.} Let $g\in\R^{J_1}$, $h\in\R^{J_2}$ be independent standard Gaussian, $u_1=|g|/\|g\|$,
$u_2=|h|/\|h\|$ (coordinatewise absolute values); these are uniform on $S^{k-1}_+$. Then
$\rho=\sum_{j\in J_1\cap J_2}|g_jh_j|/(\|g\|\|h\|)$. Let $Q$ be the law under which all coordinates are independent, on a shared
column $dQ/dP=\exp(\theta|g_jh_j|-\kappa_1g_j^2/2-\kappa_2h_j^2/2-\Xi)$, and on unshared columns $g_j\sim N(0,1/\omega_1)$,
$h_j\sim N(0,1/\omega_2)$. With $A_1=1+\kappa_1$, $A_2=1+\kappa_2$, $D=A_1A_2-\theta^2>0$, $r_0=\theta/\sqrt{A_1A_2}$ and
$q_0=1+\frac2\pi\arcsin r_0$, splitting $\R^2$ into quadrants and using Sheppard's formula gives
\[
\Xi=-\tfrac12\log D+\log q_0,\quad M:=E_Q|gh|=\tfrac\theta D+\tfrac{2/\pi}{q_0\sqrt{1-r_0^2}\sqrt{A_1A_2}},\quad
Q_1:=E_Qg^2=\tfrac{A_2}D+\tfrac{(2/\pi)r_0}{q_0\sqrt{1-r_0^2}A_1},
\]
and $Q_2$ symmetrically, and put $N_s=xQ_s+(\alpha-x)/\omega_s$ for $s=1,2$. From now on $\kappa_1=\kappa_2$ and
$\omega_1=\omega_2$ (the certified point below is of this form), so that
$Q_1=Q_2$, $N_1=N_2$ and the two supports play symmetric roles. By the weak law of large numbers, in $Q$-probability
$\rho\to\rho^*=xM/\sqrt{N_1N_2}$, $|u_s^\cap|^2\to v_s^*=xQ_s/N_s$ for $s=1,2$ (with $u_s^\cap$ as in Lemma~\ref{lem:D1}); under the symmetric choice $v_1^*=v_2^*$, and we write $v^*$ for this common value;
$\zeta^2=|u_2^\cap-\rho u_1|^2=|u_2^\cap|^2-\rho^2\to v^*-\rho^{*2}$, $\varsigma^2=1-|u_2^\cap|^2\to1-v^*$, and
$\frac1n\log\frac{dQ}{dP}\to\gamma:=x[\theta M-\kappa_1Q_1/2-\kappa_2Q_2/2-\Xi]+(\alpha-x)[\mathrm{kl}(\omega_1)+\mathrm{kl}(\omega_2)]$,
$\mathrm{kl}(\omega)=\frac{1-\omega}{2\omega}+\frac12\log\omega$.

\emph{Lower bound.} Let $N_\varepsilon$ be the set where $|\rho-\rho^*|<\varepsilon$, $||u_s^\cap|^2-v^*|<\varepsilon$ ($s=1,2$; $u_1^\cap$ is defined symmetrically) and
$|T_s-t|<\varepsilon$, with $t>0$. If $t$, $\rho^*$, $\zeta^*=(v^*-\rho^{*2})^{1/2}$ and $\varsigma^*=(1-v^*)^{1/2}$ satisfy the
inequalities defining $\mathcal T(t_0)$ in Lemma~\ref{lem:D1} strictly, then for
small $\varepsilon$,
$\E[\mathcal W\mathcal R]\ge n^{-C}\E[\mathcal W;N_\varepsilon]\ge n^{-C}e^{n\inf_{N_\varepsilon}\hat G_n}\,\P(u\in U_\varepsilon)\,\P(|T_s-t|<\varepsilon,\ s=1,2)$, where
$U_\varepsilon$ is the $u$-part of $N_\varepsilon$ and $\hat G_n=\frac1n\log\mathcal W$ converges uniformly on $N_\varepsilon$ to the continuous
function $G_{\mathcal W}=x\log L+(\alpha-x)[\log\Phi(\frac{T_2-\rho T_1}{\sqrt{1-\rho^2}})+\log\Phi(\frac{T_1-\rho T_2}{\sqrt{1-\rho^2}})]+(1-2\alpha+x)\log\Phi_2$.
Next, $\P(|T_s-t|<\varepsilon)\ge\varepsilon\sqrt{k/2\pi}\,e^{-k(t+\varepsilon)^2/2}$. Finally, with
$\mathcal G=\{\frac1n\log\frac{dQ}{dP}\le\gamma+\varepsilon\}$,
$\P(u\in U_\varepsilon)\ge E_Q[\one_{\{u\in U_\varepsilon\}\cap\mathcal G}\frac{dP}{dQ}]\ge e^{-n(\gamma+\varepsilon)}Q(\{u\in U_\varepsilon\}\cap\mathcal G)\ge\frac12e^{-n(\gamma+\varepsilon)}$
for large $n$. Letting $\varepsilon\downarrow0$,
\[
\liminf\tfrac1n\log\E N_n^2\ge 2c(\alpha,x)+2\big[-2\alpha\log2+G(\rho^*,t,t)-\gamma\big],
\]
\[
G(\rho,t,t)=-\alpha t^2+x\Big[-\tfrac12\log(1-\rho^2)+\tfrac{\rho t^2}{1+\rho}\Big]+2(\alpha-x)\log\Phi\Big(t\sqrt{\tfrac{1-\rho}{1+\rho}}\Big)
+(1-2\alpha+x)\log\Phi_2(t,t;\rho).
\]
Let $\beta_2^{\rm sym}$ be the supremum of $2c(\alpha,x)+2[-2\alpha\log2+G(\rho^*,t,t)-\gamma]$ over
$0<x<\alpha<\tfrac12$, $t>0$, $\kappa_1=\kappa_2>-1$, $\omega_1=\omega_2>0$ and $\theta$ with $D>0$
(the symmetric tilt problem). The bound above holds at every such point at which the inequalities defining $\mathcal T(t_0)$
hold strictly for some $t_0>0$; the proof of Theorem~\ref{thm:A} uses one point.

\emph{The certified point.} Take $\alpha=0.32751149$, $x=0.13121408$, $t=0.7679491$, $1+\kappa_s=\omega_s=e^{0.0429258}$,
$\theta=\tanh(0.1491469)e^{0.0429258}$. Then $D=1.06576>0$, $\gamma=0.00074438$, $\rho^*=0.2838051$, $v^*=0.4258233$,
$\zeta^*=0.5876$, $\varsigma^*=0.7577$, and these values satisfy the inequalities defining $\mathcal T(0.25)$ strictly. Ball arithmetic, with $\Phi_2$ enclosed
from below by a truncated rigorous integral, gives the lower bound $0.571578008274653$ (\texttt{code/cert.py}); an
independent 30-digit evaluation that computes the tilt moments by two-dimensional quadrature instead of closed
forms agrees to 15 digits (\texttt{code/cert\_check.py}, \texttt{code/pair\_values.py}). With Lemma~\ref{lem:betacert},
$0.5715780-2(0.28164439)=0.0082892>0.00828$. \qed

\begin{lemma}[First-order cancellation]\label{lem:firstorder}
With $m=\varphi(t)/\Phi(t)$, $\partial_\rho G(\rho,t,t)|_{\rho=0}=xt^2-2(\alpha-x)tm+(1-2\alpha+x)m^2$. If $t$ solves the one-support
saddle equation $\alpha t=(1-\alpha)m$, this equals $t^2(x-\alpha^2)/(1-\alpha)^2$, which vanishes at $x=\alpha^2$.
\end{lemma}
\begin{proof}
At $\rho=0$, $\partial_\rho\log L=t^2$, $\partial_\rho\log\Phi((t-\rho t)/\sqrt{1-\rho^2})=-tm$, and by Plackett's identity
$\partial_\rho\Phi_2=\varphi_2$, so $\partial_\rho\log\Phi_2|_0=m^2$. Substituting $m=\alpha t/(1-\alpha)$ and multiplying by
$(1-\alpha)^2/t^2$ gives $x(1-\alpha)^2-2\alpha(\alpha-x)(1-\alpha)+(1-2\alpha+x)\alpha^2=x-\alpha^2$.
\end{proof}

\begin{remark}[Numerical]\label{rem:pairnum}
Numerically (optimising the pair lower bound of this section over $(\alpha,x,t)$ and the tilt parameters), the optimiser is $\alpha=0.327511$ and overlap $x=0.131214=0.4006\,\alpha$, above the
overlap $\alpha^2$ of independent supports: pairs of equilibria that share more strategies than chance dominate the
second moment. Even with the overlap fixed at $x=\alpha^2$, that of independent supports, the pair lower bound at
$\alpha=0.3275$, which is $4G(0.3275)+0.0018090=0.5644534$, exceeds $2\beta=0.5632888$ by about $0.0012$
(\texttt{code/pair\_small\_alpha.py}, which prints the excess over $4G(\alpha)$).
\end{remark}

\subsection{The exact exponent}\label{sec:exact}

We now show that the limit in Conjecture~\ref{conj:sharp} exists and is the value of an explicit finite-dimensional
variational problem, of which the symmetric tilt problem in the proof of Theorem~\ref{thm:A} is a restriction. The
conjecture is thereby reduced to locating the maximiser of that problem. Throughout, $k,a,b$ are as in the pair formula
(supports of size $k$, $a$ shared rows, $b$ shared columns), and we use Proposition~\ref{prop:pair} for every
$(a,b)\ne(k,k)$: its proof applies to all distinct support pairs, since distinctness enters only through the null-set
statement after Lemma~\ref{lem:affrice}, which is proved there for all distinct pairs. For $0\le a\le k\le n$ let
$\mathcal N_k(a)=\binom nk\binom ka\binom{n-k}{k-a}$ be the number of ordered pairs of $k$-sets with intersection $a$; by
Stirling's formula $\frac1n\log\mathcal N_k(a)=c(k/n,a/n)+O(\frac{\log n}n)$ uniformly in $a,k$, with $c$ as in the proof of
Theorem~\ref{thm:A}, which is continuous on $\{0<\alpha<1,\ \max(0,2\alpha-1)\le x\le\alpha\}$ (and extends continuously to
$\alpha\in\{0,1\}$ with $c=0$; only $0<\alpha<1$ is used).

\emph{Directions as Gaussians.} As in the proof of Theorem~\ref{thm:A}, let $u_1=|g|/\|g\|$ and $u_2=|h|/\|h\|$ with
$g\in\R^{J_1}$, $h\in\R^{J_2}$ independent standard Gaussian vectors, and put
\[
\hat\varpi_n=\frac1n\Big(\sum_{j\in J_1\cap J_2}|g_jh_j|,\ \sum_{j\in J_1\cap J_2}g_j^2,\ \sum_{j\in J_1\cap J_2}h_j^2,\
\sum_{j\in J_1\setminus J_2}g_j^2,\ \sum_{j\in J_2\setminus J_1}h_j^2\Big)\in\R^5 .
\]
For $\varpi\in[0,\infty)^5$ with $\varpi_2+\varpi_4>0$ and $\varpi_3+\varpi_5>0$ let
$\bar\rho(\varpi)=\varpi_1/\sqrt{(\varpi_2+\varpi_4)(\varpi_3+\varpi_5)}$. Then $\rho=\bar\rho(\hat\varpi_n)$,
$|u_1^\cap|^2=\hat\varpi_{n,2}/(\hat\varpi_{n,2}+\hat\varpi_{n,4})$ and $|u_2^\cap|^2=\hat\varpi_{n,3}/(\hat\varpi_{n,3}+\hat\varpi_{n,5})$, and by
the Cauchy--Schwarz inequality $\hat\varpi_n$ lies in the closed convex cone
\[
\mathcal O=\{\varpi\in[0,\infty)^5:\ \varpi_1\le\sqrt{\varpi_2\varpi_3}\}=\mathcal O_3\times[0,\infty)^2,\qquad
\mathcal O_3=\{(\sigma,\pi_1,\pi_2)\in[0,\infty)^3:\sigma\le\sqrt{\pi_1\pi_2}\}.
\]
Let $\mathcal O^+$ be the set of $\varpi\in\mathcal O$ with $\varpi_2+\varpi_4>0$, $\varpi_3+\varpi_5>0$ and $\bar\rho(\varpi)<1$.

\emph{Cumulants and the rate function.} For $\vartheta\in\R^3$ and $g,h$ independent $N(0,1)$ let
$\mathcal P_\cap(\vartheta)=\log\E\exp(\vartheta_1|gh|+\vartheta_2g^2+\vartheta_3h^2)$, and let
$\mathcal P_\chi(s)=\log\E e^{sg^2}=-\frac12\log(1-2s)$ for $s<\frac12$. The function $\mathcal P_\cap$ is finite exactly on
\[
\operatorname{dom}\mathcal P_\cap=\{\vartheta:\ \vartheta_2<\tfrac12,\ \vartheta_3<\tfrac12,\ \vartheta_1<\sqrt{(1-2\vartheta_2)(1-2\vartheta_3)}\}.
\]
Indeed, if $\vartheta_2\ge\frac12$ then for fixed $h\ne0$ the integral over $g$ is at least
$\int e^{-|\vartheta_1h||g|}dg=2/|\vartheta_1h|$ (infinite if $\vartheta_1=0$), which is not integrable against
$e^{(\vartheta_3-1/2)h^2}dh$ near $h=0$; symmetrically for $\vartheta_3$. If $\vartheta_2,\vartheta_3<\frac12$, the substitution
$g=a/\sqrt{m_1}$, $h=b/\sqrt{m_2}$ with $m_1=1-2\vartheta_2$, $m_2=1-2\vartheta_3$ turns the integrand into
$\exp(-\frac12(a^2+b^2)+r|ab|)$ with $r=\vartheta_1/\sqrt{m_1m_2}$, which is integrable if and only if $r<1$. There is no lower
bound on $\vartheta_1$. Let $\mathcal U=\operatorname{dom}\mathcal P_\cap\times(-\infty,\frac12)^2$ and, for $0\le y\le\alpha$,
\[
\mathcal P_{\alpha,y}(\vartheta)=y\,\mathcal P_\cap(\vartheta_1,\vartheta_2,\vartheta_3)+(\alpha-y)\big[\mathcal P_\chi(\vartheta_4)+\mathcal P_\chi(\vartheta_5)\big]
\quad(\vartheta\in\mathcal U),\qquad \mathcal P_{\alpha,y}=+\infty\ \text{off}\ \mathcal U,
\]
\[
\mathcal I_{\alpha,y}(\varpi)=\sup_{\vartheta\in\mathcal U}\big[\langle\vartheta,\varpi\rangle-\mathcal P_{\alpha,y}(\vartheta)\big]\quad(\varpi\in\mathcal O),
\qquad\mathcal I_{\alpha,y}=+\infty\ \text{off}\ \mathcal O.
\]
The domain $\mathcal U$ does not depend on $y$, so at $y=0$ and $y=\alpha$ a term with coefficient zero still restricts $\vartheta$.
This is the correct convention: with $b=o(n)$ shared columns, a total of order $n$ in $\sum_{J_1\cap J_2}g_j^2$ is a sum of
few $\chi^2$ variables and costs about one half per unit, which is what the constraint $\vartheta_2<\frac12$ produces. By
independence of the coordinates, for every $\vartheta\in\mathcal U$,
\begin{equation}\label{eq:cumn}
\tfrac1n\log\E e^{n\langle\vartheta,\hat\varpi_n\rangle}=\tfrac bn\,\mathcal P_\cap(\vartheta_1,\vartheta_2,\vartheta_3)+\tfrac{k-b}n\big[\mathcal P_\chi(\vartheta_4)+\mathcal P_\chi(\vartheta_5)\big],
\end{equation}
the first term being absent when $b=0$.

\emph{The variational problem.} For $0\le\rho<1$ and $t\in\R^2$ let $\hat t_1=(t_1-\rho t_2)/\sqrt{1-\rho^2}$,
$\hat t_2=(t_2-\rho t_1)/\sqrt{1-\rho^2}$, and
\[
G^{\alpha,x}(\rho,t)=x\log L(\rho,t)+(\alpha-x)\big[\log\Phi(\hat t_2)+\log\Phi(\hat t_1)\big]+(1-2\alpha+x)\log\Phi_2(t_1,t_2;\rho),
\]
with $L=\varphi_2(t_1,t_2;\rho)/(\varphi(t_1)\varphi(t_2))$ as in Proposition~\ref{prop:pair}. This is the function $G_{\mathcal W}$ of the proof of
Theorem~\ref{thm:A}, with its dependence on $(\alpha,x)$ displayed; it is continuous on $[0,1)\times\R^2$ and affine in $x$. For
$0<\alpha<1$ let $\mathcal S_\alpha=[\max(0,2\alpha-1),\alpha]^2$ and, for $(x,y)\in\mathcal S_\alpha$,
\[
\mathcal Q_\alpha(x,y)=-2\alpha\log2+\sup_{\varpi\in\mathcal O^+,\ t\in\R^2}\Big[G^{\alpha,x}(\bar\rho(\varpi),t)-\tfrac\alpha2|t|^2-\mathcal I_{\alpha,y}(\varpi)\Big],
\]
\[
\mathcal F_\alpha(x,y)=c(\alpha,x)+c(\alpha,y)+\mathcal Q_\alpha(x,y)+\mathcal Q_\alpha(y,x).
\]
In $\mathcal Q_\alpha(x,y)$ the row overlap $x$ enters through $\mathcal W$ and the column overlap $y$ through the law of $\rho$, as in
$q(a,b)$. The value $\mathcal Q_\alpha(x,y)$ is finite from below: at
$\varpi^0=(\frac2\pi y,y,y,\alpha-y,\alpha-y)=\nabla\mathcal P_{\alpha,y}(0)$ Jensen's inequality gives $\mathcal I_{\alpha,y}(\varpi^0)=0$, and
$\bar\rho(\varpi^0)=2y/(\pi\alpha)<1$.

\begin{theorem}[Exact second-moment exponent]\label{thm:Aexact}
The limit $\beta_2:=\lim_{n\to\infty}\frac1n\log\E N_n^2$ exists, and
\[
\beta_2=\sup_{0<\alpha<1}\ \sup_{(x,y)\in\mathcal S_\alpha}\mathcal F_\alpha(x,y)=\sup_{0<\alpha<1}\ \sup_{(x,y)\in\operatorname{int}\mathcal S_\alpha}\mathcal F_\alpha(x,y).
\]
In particular $\beta_2\ge0.5715780$ by Theorem~\ref{thm:A}, and Conjecture~\ref{conj:sharp} is the statement that this supremum
equals $\beta_2^{\rm sym}$, the value of the symmetric tilt problem in the proof of Theorem~\ref{thm:A}.
\end{theorem}

\subsubsection*{The determinant factor from above}

\begin{lemma}[Determinants, upper bound]\label{lem:D3}
For all $u=(u_1,u_2)$ with $\rho<1$ and all $T\in(\R\setminus\{0\})^2$,
\[
\mathcal R(u,T)\le16\sqrt{\pi k/2}\;\frac{(1+|T|^2)^2}{(1-\rho^2)^2}.
\]
\end{lemma}

\begin{proof}
By the Cauchy--Schwarz inequality $\E_{\mathcal C}[V_1V_2]\le(\E_{\mathcal C}V_1^2)^{1/2}(\E_{\mathcal C}V_2^2)^{1/2}$; we bound
$\E_{\mathcal C}V_1^2$, the case $s=2$ being symmetric. As in the proof of Lemma~\ref{lem:D1}, write
$u_2^\cap=\rho u_1+\zeta f_1$ with $f_1\perp u_1$ a unit vector (any unit vector if $\zeta=0$), complete $(f_0=u_1,f_1)$ to an
orthonormal basis $(f_0,\dots,f_{k-1})$ of $\R^{J_1}$, and let $z_i=a_{iJ_1}\cdot f_1$ and $G_i=(a_{iJ_1}\cdot f_j)_{j\ge2}$ for $i\in I_1$.
Then $|\det M_1|=|T_1|\,|\det X|$, where $X$ is the $k\times k$ matrix with rows $X_i=(1,z_i,G_i)$, so
$\E_{\mathcal C}V_1^2=\E_{\mathcal C}[\det X^2]/k$. Under $\mathcal C$ the rows $X_i$ are independent, $G_i\sim N(0,I_{k-2})$ is
independent of $z_i$, and $z_i$ is as described in part (iii) of the proof of Lemma~\ref{lem:D1}. So the second-moment
matrix of $X_i$ is
\[
\Omega_i=\E_{\mathcal C}[X_iX_i^\top]=\begin{pmatrix}1&\E z_i\\ \E z_i&\E z_i^2\end{pmatrix}\oplus I_{k-2}.
\]
Note that the rows have nonzero means; only their second moments enter below.

\emph{A mixed discriminant.} For $k\times k$ matrices $\Omega_1,\dots,\Omega_k$ let
\[
\mathcal M(\Omega_1,\dots,\Omega_k)=\sum_{\sigma,\tau\in S_k}\operatorname{sgn}\sigma\operatorname{sgn}\tau\prod_{i=1}^k(\Omega_i)_{\sigma(i)\tau(i)},
\]
which is $k!$ times the mixed discriminant. Expanding $\det X^2=\sum_{\sigma,\tau}\operatorname{sgn}\sigma\operatorname{sgn}\tau\prod_iX_{i\sigma(i)}X_{i\tau(i)}$ and using
independence of the rows gives $\E[\det X^2]=\mathcal M(\Omega_1,\dots,\Omega_k)$ for any independent rows with finite second
moments $\Omega_i=\E X_iX_i^\top$, whatever their means. The form $\mathcal M$ is linear in each argument, and it is nonnegative
when all arguments are positive semidefinite, since it is then $\E\det Y^2$ for independent rows $Y_i\sim N(0,\Omega_i)$.
Hence it is monotone: if $0\preceq\Omega_i\preceq\Omega_i'$ for all $i$, then
$\mathcal M(\Omega')-\mathcal M(\Omega)=\sum_j\mathcal M(\Omega_1,\dots,\Omega_{j-1},\Omega_j'-\Omega_j,\Omega_{j+1}',\dots,\Omega_k')\ge0$. Finally
$\mathcal M(\Omega,\dots,\Omega)=k!\det\Omega$, by the substitution $i\mapsto\sigma^{-1}(i)$ in each term.

\emph{The bound.} Let $\Pi$ be the orthogonal projection onto the first two coordinates. Since $\Omega_i-I$ vanishes off
those coordinates and equals $\begin{pmatrix}0&\E z_i\\ \E z_i&\E z_i^2-1\end{pmatrix}$ on them, whose largest eigenvalue is at
most $|\E z_i|+(\E z_i^2-1)_+$, we have $\Omega_i\preceq I+\mathfrak d_1\Pi$ with
$\mathfrak d_1=\max_{i\in I_1}\big(|\E z_i|+(\E z_i^2-1)_+\big)$. By monotonicity,
$\E[\det X^2]\le k!\det(I+\mathfrak d_1\Pi)=k!(1+\mathfrak d_1)^2$, so $\E_{\mathcal C}V_1^2\le(k-1)!(1+\mathfrak d_1)^2$ and
\[
\mathcal R\le\frac{(k-1)!}{c_{k-1}^2}(1+\mathfrak d_1)(1+\mathfrak d_2),\qquad
\frac{(k-1)!}{c_{k-1}^2}=\frac{\sqrt\pi\,\Gamma(\frac{k+1}2)}{\Gamma(\frac k2)}\le\sqrt{\pi k/2},
\]
by $c_{k-1}=2^{(k-1)/2}\Gamma(k/2)/\Gamma(1/2)$, Legendre's duplication formula, and
$\Gamma(y+\frac12)^2\le\Gamma(y)\Gamma(y+1)=y\Gamma(y)^2$ (log-convexity of $\Gamma$).

It remains to bound $\mathfrak d_1$. Write $s=(\zeta z+\varsigma w)/\sqrt{1-\rho^2}$, a standard Gaussian (recall
$\zeta^2+\varsigma^2=1-\rho^2$), so that $z=\lambda s+\sqrt{1-\lambda^2}\,w'$ with $\lambda=\zeta/\sqrt{1-\rho^2}\in[0,1]$ and $w'$ an
independent standard Gaussian. For $i\in I_1\cap I_2$ the constraint is $s=\hat T_2$, where
$\hat T_2=(T_2-\rho T_1)/\sqrt{1-\rho^2}$, so $\E z_i=\lambda\hat T_2$ and $\E z_i^2=1-\lambda^2+\lambda^2\hat T_2^2$, whence
$|\E z_i|+(\E z_i^2-1)_+\le|\hat T_2|+\hat T_2^2\le2+2\hat T_2^2$. For $i\in I_1\setminus I_2$ the constraint is $s<\hat T_2$, so with
$h_0=\varphi(\hat T_2)/\Phi(\hat T_2)$ we get $\E z_i=-\lambda h_0$ and $\E z_i^2=1-\lambda^2\hat T_2h_0$, whence
$|\E z_i|+(\E z_i^2-1)_+\le(1+(-\hat T_2)_+)h_0$. If $\hat T_2\ge0$ then $h_0\le\varphi(0)/\Phi(0)<1$. If $\hat T_2<0$ then
$h_0\le1+|\hat T_2|$, by the bound $1-\Phi(v)\ge\varphi(v)/(1+v)$ for $v\ge0$, which holds because the difference of the two
sides vanishes at infinity and has derivative $-v\varphi(v)/(1+v)^2\le0$. In all cases
$\mathfrak d_1\le2+2\hat T_2^2\le2+4|T|^2/(1-\rho^2)$, using $|T_2-\rho T_1|^2\le2|T|^2$, so
$1+\mathfrak d_1\le4(1+|T|^2)/(1-\rho^2)$. The same bound holds for $\mathfrak d_2$, which proves the lemma.
\end{proof}

\subsubsection*{Large deviations of the directions}

\begin{lemma}[The rate function]\label{lem:rate}
Let $\alpha>0$.
\begin{enumerate}
\item[(a)] $\mathcal I_{\alpha,y}$ is convex and lower semicontinuous on $\R^5$, and $y\mapsto\mathcal I_{\alpha,y}(\varpi)$ is convex on $[0,\alpha]$.
\item[(b)] $\mathcal I_{\alpha,y}(\varpi)<\infty$ for every $\varpi\in\operatorname{int}\mathcal O$ and every $y\in[0,\alpha]$.
\item[(c)] For $0<y<\alpha$ and $\varpi\in\mathcal O$,
$\mathcal I_{\alpha,y}(\varpi)=y\,\mathcal P_\cap^*(\varpi_{1:3}/y)+(\alpha-y)\big[\mathcal P_\chi^*(\frac{\varpi_4}{\alpha-y})+\mathcal P_\chi^*(\frac{\varpi_5}{\alpha-y})\big]$,
where $^*$ is the Legendre transform and $\varpi_{1:3}=(\varpi_1,\varpi_2,\varpi_3)$.
\item[(d)] In the definition of $\mathcal Q_\alpha(x,y)$ the supremum may be restricted to $\varpi\in\operatorname{int}\mathcal O$ with $\bar\rho(\varpi)<1$ and to
$t\in(\R\setminus\{0\})^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On the closed convex set $\mathcal O$, $\mathcal I_{\alpha,y}$ is a supremum of affine functions of $\varpi$; off $\mathcal O$ it is $+\infty$.
For fixed $\varpi\in\mathcal O$ and $\vartheta\in\mathcal U$, $\langle\vartheta,\varpi\rangle-\mathcal P_{\alpha,y}(\vartheta)$ is affine in $y$, because $\mathcal U$ does
not depend on $y$; a supremum of affine functions is convex.

(b) By (a) it suffices to take $y=0$ and $y=\alpha$. At $y=0$, the supremum separates into
$\sup_{\vartheta\in\operatorname{dom}\mathcal P_\cap}\langle\vartheta,\varpi_{1:3}\rangle+\alpha\mathcal P_\chi^*(\varpi_4/\alpha)+\alpha\mathcal P_\chi^*(\varpi_5/\alpha)$,
with $\mathcal P_\chi^*(v)=\frac12(v-1-\log v)$ finite for $v>0$. For $\vartheta\in\operatorname{dom}\mathcal P_\cap$, with $m_1,m_2$ as above and
$0\le\varpi_1\le\sqrt{\varpi_2\varpi_3}$, we have $\vartheta_1\varpi_1\le\sqrt{m_1\varpi_2\,m_2\varpi_3}\le\frac12(m_1\varpi_2+m_2\varpi_3)$, so
$\langle\vartheta,\varpi_{1:3}\rangle\le\frac12(m_1\varpi_2+m_2\varpi_3)+\frac12(1-m_1)\varpi_2+\frac12(1-m_2)\varpi_3=\frac12(\varpi_2+\varpi_3)$.
At $y=\alpha$, similarly, $\mathcal I_{\alpha,\alpha}(\varpi)=\alpha\mathcal P_\cap^*(\varpi_{1:3}/\alpha)+\frac12(\varpi_4+\varpi_5)$. The set $\mathcal O_3$ is
the convex hull of the support $\{(|a||b|,a^2,b^2)\}$ of $Y=(|gh|,g^2,h^2)$: the support lies in the convex set $\mathcal O_3$, and
a point $(\sigma,\pi_1,\pi_2)$ of $\mathcal O_3$ with $\sigma=\theta'\sqrt{\pi_1\pi_2}$, $\theta'\in[0,1]$, is $\theta'(\sqrt{\pi_1\pi_2},\pi_1,\pi_2)
+(1-\theta')[\frac12(0,2\pi_1,0)+\frac12(0,0,2\pi_2)]$. Let $v\in\operatorname{int}\mathcal O_3$. For each unit vector $e$,
$\P(\langle e,Y-v\rangle>0)>0$, since otherwise the support, hence $\mathcal O_3$, would lie in a closed half-space with $v$ on its
boundary. By Fatou's lemma this probability is lower semicontinuous in $e$, so it is at least some $p>0$ on the unit
sphere. Then $\E e^{\langle\vartheta,Y\rangle}\ge p\,e^{\langle\vartheta,v\rangle}$ for every $\vartheta$, so $\mathcal P_\cap^*(v)\le\log(1/p)<\infty$. Since
$\varpi\in\operatorname{int}\mathcal O$ means $\varpi_{1:3}\in\operatorname{int}\mathcal O_3$ and $\varpi_4,\varpi_5>0$, both endpoint values are finite.

(c) For $\vartheta\in\mathcal U$ the function $\langle\vartheta,\varpi\rangle-\mathcal P_{\alpha,y}(\vartheta)$ is a sum of a function of $\vartheta_{1:3}$ and functions
of $\vartheta_4$ and of $\vartheta_5$, and $\mathcal U$ is a product; the three suprema are the three terms.

(d) Let $\varpi\in\mathcal O^+$ with $\mathcal I_{\alpha,y}(\varpi)<\infty$, let $\varpi^\circ=(\frac12,1,1,1,1)\in\operatorname{int}\mathcal O$, and
$\varpi_s=(1-s)\varpi+s\varpi^\circ$. For $0<s\le1$, $\varpi_s\in\operatorname{int}\mathcal O$ \cite[Thm.~6.1]{Rockafellar1970}, and by (a) and (b)
$\mathcal I_{\alpha,y}(\varpi_s)\le(1-s)\mathcal I_{\alpha,y}(\varpi)+s\,\mathcal I_{\alpha,y}(\varpi^\circ)$. As $s\downarrow0$, $\bar\rho(\varpi_s)\to\bar\rho(\varpi)<1$, because $\bar\rho$
is continuous where its denominators are positive, so by continuity of $G^{\alpha,x}$ the value at $(\varpi_s,t)$ is
asymptotically at least the value at $(\varpi,t)$. Continuity of $G^{\alpha,x}$ in $t$ allows $t_1t_2\ne0$.
\end{proof}

\begin{lemma}[Upper bound on compact sets]\label{lem:ldpup}
Let $Z_n$ be random vectors in $\R^d$ and $\bar{\mathcal P}:\R^d\to(-\infty,\infty]$ with
$\limsup_n\frac1n\log\E e^{n\langle\vartheta,Z_n\rangle}\le\bar{\mathcal P}(\vartheta)$ for every $\vartheta\in\R^d$. Then for every compact $F\subset\R^d$,
$\limsup_n\frac1n\log\P(Z_n\in F)\le-\inf_F\bar{\mathcal P}^*$, where $\bar{\mathcal P}^*(z)=\sup_\vartheta[\langle\vartheta,z\rangle-\bar{\mathcal P}(\vartheta)]$.
\end{lemma}

\begin{proof}
This is the first step of the proof of the G\"artner--Ellis theorem \cite[Sec.~4.5.1]{DemboZeitouni}; we include it
because only an upper bound on the limiting cumulant is available here. Fix $\delta>0$. For $z\in F$ choose $\vartheta$ with
$\langle\vartheta,z\rangle-\bar{\mathcal P}(\vartheta)\ge\min(\bar{\mathcal P}^*(z),1/\delta)-\delta$ (so $\bar{\mathcal P}(\vartheta)<\infty$) and an open ball $B_z$ around $z$
of radius $r$ with $r|\vartheta|\le\delta$. By Chebyshev's inequality
$\P(Z_n\in B_z)\le\E e^{n\langle\vartheta,Z_n\rangle}e^{-n(\langle\vartheta,z\rangle-\delta)}$, so
$\limsup\frac1n\log\P(Z_n\in B_z)\le-\min(\bar{\mathcal P}^*(z),1/\delta)+2\delta$. Covering $F$ by finitely many such balls gives
$\limsup\frac1n\log\P(Z_n\in F)\le-\min(\inf_F\bar{\mathcal P}^*,1/\delta)+2\delta$, and we let $\delta\downarrow0$.
\end{proof}

\subsubsection*{The upper bound}

\begin{proposition}[Pair exponent, upper bound]\label{prop:upperexact}
Let $k_n,a_n,b_n$ be integers with $a_n,b_n\le k_n\le n$, $k_n/n\to\alpha\in(0,1)$, $a_n/n\to x$, $b_n/n\to y$ and $2\alpha-x-y>0$.
Then $\limsup_n\frac1n\log q(a_n,b_n)\le\mathcal Q_\alpha(x,y)$.
\end{proposition}

\begin{proof}
We drop the index $n$. For large $n$, $2k-a-b\ge\frac12(2\alpha-x-y)n$, in particular $(a,b)\ne(k,k)$, and
$q(a,b)=2^{2-2k}\E[\mathcal W\mathcal R]$ by Proposition~\ref{prop:pair}. Three pointwise bounds are used throughout: every factor
of $\mathcal W$ other than $L^a$ is at most $1$; $\log L\le-\frac12\log(1-\rho^2)+\frac14|T|^2$, because the quadratic form
$\rho^2(t_1^2+t_2^2)-2\rho t_1t_2$ in the exponent of $L$ is at least $-\rho(1-\rho)|t|^2$; and Lemma~\ref{lem:D3}. Hence, with
$1-\rho^2\ge1-\rho$,
\begin{equation}\label{eq:WRbound}
\mathcal W\mathcal R\le16\sqrt{\pi k/2}\,(1+|T|^2)^2e^{a|T|^2/4}(1-\rho)^{-a/2-2}.
\end{equation}
Since $u$ and $T$ are independent and $a\le k$, $\E[(1+|T|^2)^2e^{a|T|^2/4}]\le2\,\E(1+|T'|^2)^2\le C_0$ with
$T'\sim N(0,\frac2kI_2)$ and an absolute constant $C_0$. Since $\mathcal Q_\alpha(x,y)>-\infty$, it suffices to split
$\E[\mathcal W\mathcal R]$ into finitely many parts, each of which has exponential rate either at most $\mathcal Q_\alpha(x,y)+2\alpha\log2+\varepsilon''$
for a given $\varepsilon''>0$, or below any prescribed constant.

\emph{The law of $\rho$ near $1$.} We claim $\P(1-\rho\le\epsilon)\le C_1^k\epsilon^{k-(b+1)/2}$ for $\epsilon\le\frac14$, with an absolute
$C_1$ (if $b=0$ then $\rho=0$ and the probability is $0$). Write $\rho=c\sqrt{B_1B_2}$, where $c=v_1\cdot v_2$ for the
directions $v_1,v_2$ of $(|g_j|)_{J_1\cap J_2}$ and $(|h_j|)_{J_1\cap J_2}$, which are independent and uniform on $S^{b-1}_+$, and
$B_1=\sum_{J_1\cap J_2}g_j^2/\|g\|^2$, $B_2=\sum_{J_1\cap J_2}h_j^2/\|h\|^2$; the variables $c,B_1,B_2$ are independent, and $1-B_s$
has the law $\mathrm{Beta}(\frac{k-b}2,\frac b2)$ (absent if $b=k$). If $1-\rho\le\epsilon$ then $1-c^2\le2\epsilon$ and $1-B_s\le2\epsilon$. For
$p,q\ge\frac12$ and $\delta\le\frac12$, $\P(\mathrm{Beta}(p,q)\le\delta)\le2\delta^p/(pB(p,q))\le8\cdot4^{p+q}\delta^p$, using
$B(p,q)\ge\int_{1/4}^{3/4}s^{p-1}(1-s)^{q-1}ds\ge\frac12 4^{-p-q}$. For $v$ uniform on the whole sphere $S^{b-1}$ and a unit vector
$e$, $1-(v\cdot e)^2\sim\mathrm{Beta}(\frac{b-1}2,\frac12)$; since $v_2$ has the law of $|v|$ and $|v|\cdot v_1=v\cdot(\operatorname{sgn}(v)\odot v_1)$, a
union over the $2^b$ sign patterns gives $\P(1-c^2\le2\epsilon\mid v_1)\le2^b\cdot8\cdot4^{b/2}(2\epsilon)^{(b-1)/2}$ (for $b=1$, $c=1$ and
there is no factor). Multiplying the three bounds proves the claim.

\emph{Near $\rho=1$.} Split $\{1-\rho<\epsilon\}$ into the shells $1-\rho\in[\epsilon2^{-j-1},\epsilon2^{-j})$, $j\ge0$. By
\eqref{eq:WRbound} and the claim, with $e_n=\frac12(2k-a-b-5)\ge1$ for large $n$,
\[
\E[\mathcal W\mathcal R;1-\rho<\epsilon]\le16C_0\sqrt{\pi k/2}\,2^{a/2+2}C_1^k\sum_{j\ge0}(\epsilon2^{-j})^{e_n}\le C_2^n\,\epsilon^{e_n},
\]
so the rate of this part, including the factor $2^{2-2k}$, is at most $\log C_2-\frac12(2\alpha-x-y)\log(1/\epsilon)$, which is below
any prescribed constant for $\epsilon$ small. Fix such an $\epsilon$.

\emph{Large $|T|$.} On $\{1-\rho\ge\epsilon,\ |T|>\bar t\}$, \eqref{eq:WRbound} and the Cauchy--Schwarz inequality give
$\E[\mathcal W\mathcal R;\cdot]\le16\sqrt{\pi k/2}\,\epsilon^{-a/2-2}\cdot2\,(\E(1+|T'|^2)^4)^{1/2}\P(|T'|>\bar t)^{1/2}$ with
$\P(|T'|>\bar t)=e^{-k\bar t^2/4}$. The rate is at most $\frac x2\log(1/\epsilon)-\frac\alpha8\bar t^2$, below any prescribed constant for $\bar t$
large. Fix such a $\bar t$.

\emph{Atypical $\hat\varpi_n$.} Let $K=\{1-\rho\ge\epsilon,\ |T|\le\bar t\}$. On $K$, $\mathcal W\mathcal R\le C(\epsilon,\bar t)\sqrt k\,e^{nC(\epsilon,\bar t)}$
by \eqref{eq:WRbound}. Let $F_0=\{\varpi\in\mathcal O:|\varpi|_\infty\le\bar r,\ \varpi_2+\varpi_4\ge\epsilon',\ \varpi_3+\varpi_5\ge\epsilon'\}$. Each
coordinate of $n\hat\varpi_n$ is a sum of at most $n$ independent variables $Y$ with $\E e^{Y/4}\le2$ (as $|gh|\le\frac12(g^2+h^2)$),
so $\P(|\hat\varpi_n|_\infty>\bar r)\le5\cdot2^ne^{-n\bar r/4}$; and $n(\hat\varpi_{n,2}+\hat\varpi_{n,4})=\|g\|^2\sim\chi^2_k$, so
$\P(\hat\varpi_{n,2}+\hat\varpi_{n,4}<\epsilon')\le(e\epsilon'n/k)^{k/2}$, and the same for $h$. Choosing $\bar r$ large and $\epsilon'$ small makes
the rate of $\E[\mathcal W\mathcal R;K,\ \hat\varpi_n\notin F_0]$ below any prescribed constant.

\emph{The main part.} On $K\cap\{\hat\varpi_n\in F_0\}$, $\hat\varpi_n$ lies in the compact set $F=F_0\cap\{\bar\rho\le1-\epsilon\}$, on which $\bar\rho$
is continuous, and $\mathcal R\le C(\epsilon,\bar t)\sqrt k$. Write $\mathcal W=e^{n\hat G_n(\rho,T)}$; since the coefficients
$a/n$, $(k-a)/n$, $(n-2k+a)/n$ converge and $\log L$, $\log\Phi(\hat t_s)$, $\log\Phi_2$ are bounded and continuous on
$[0,1-\epsilon]\times[-\bar t,\bar t]^2$, $\hat G_n\to G^{\alpha,x}$ uniformly there. Partition $[0,1-\epsilon]$ into finitely many closed
intervals $I_j$ and $[-\bar t,\bar t]^2$ into finitely many closed squares $B_i$ so that $G^{\alpha,x}$ oscillates by less than $\varepsilon''$
on each $I_j\times B_i$ and $|t|^2$ by less than $\varepsilon''$ on each $B_i$, and let $F_j=F\cap\bar\rho^{-1}(I_j)$, a compact set. By
independence of $u$ and $T$, for large $n$,
\[
\E[\mathcal W\mathcal R;K,\ \hat\varpi_n\in F_0]\le C(\epsilon,\bar t)\sqrt k\sum_{i,j}e^{n(\sup_{I_j\times B_i}G^{\alpha,x}+\varepsilon'')}\,
\P(\hat\varpi_n\in F_j)\,\tfrac{k}{2\pi}(2\bar t)^2e^{-\frac k2\inf_{B_i}|t|^2}.
\]
By \eqref{eq:cumn}, $\frac1n\log\E e^{n\langle\vartheta,\hat\varpi_n\rangle}\to\mathcal P_{\alpha,y}(\vartheta)$ for $\vartheta\in\mathcal U$, and
$\mathcal P_{\alpha,y}=+\infty$ off $\mathcal U$. Since $\hat\varpi_n\in\mathcal O$, Lemma~\ref{lem:ldpup} applied to the compact set $F_j\subset\mathcal O$ gives
$\limsup\frac1n\log\P(\hat\varpi_n\in F_j)\le-\inf_{F_j}\mathcal I_{\alpha,y}$, and by Lemma~\ref{lem:rate}(a) the infimum is attained at
some $\varpi_j\in F_j\subset\mathcal O^+$ (if it is infinite the term is negligible). Fix $t_i\in B_i$. Then the rate of the
$(i,j)$ term is at most
\[
G^{\alpha,x}(\bar\rho(\varpi_j),t_i)+2\varepsilon''-\tfrac\alpha2|t_i|^2+\tfrac\alpha2\varepsilon''-\mathcal I_{\alpha,y}(\varpi_j)\le\mathcal Q_\alpha(x,y)+2\alpha\log2+3\varepsilon''.
\]
Summing the finitely many parts, multiplying by $2^{2-2k}$ and letting $\varepsilon''\downarrow0$ proves the proposition.
\end{proof}

\begin{lemma}[Interior approximation]\label{lem:interior}
For $0<\alpha<1$ and $(x_0,y_0)\in\mathcal S_\alpha$, $\mathcal F_\alpha(x_0,y_0)\le\sup_{\operatorname{int}\mathcal S_\alpha}\mathcal F_\alpha$.
\end{lemma}

\begin{proof}
Take $(x_m,y_m)\in\operatorname{int}\mathcal S_\alpha$ converging to $(x_0,y_0)$. Since $c(\alpha,\cdot)$ is continuous, it suffices to show
$\liminf_m\mathcal Q_\alpha(x_m,y_m)\ge\mathcal Q_\alpha(x_0,y_0)$, and the same with the arguments exchanged. Fix $\varpi\in\operatorname{int}\mathcal O$ with
$\bar\rho(\varpi)<1$ and $t\in\R^2$. Then $G^{\alpha,x_m}(\bar\rho(\varpi),t)\to G^{\alpha,x_0}(\bar\rho(\varpi),t)$, as $G^{\alpha,x}$ is affine in $x$. By
Lemma~\ref{lem:rate}(a),(b), $y\mapsto\mathcal I_{\alpha,y}(\varpi)$ is a finite convex function on the closed interval $[0,\alpha]$, hence upper
semicontinuous there, so $\limsup_m\mathcal I_{\alpha,y_m}(\varpi)\le\mathcal I_{\alpha,y_0}(\varpi)$. Hence $\liminf_m\mathcal Q_\alpha(x_m,y_m)$ is at least the
bracket in $\mathcal Q_\alpha(x_0,y_0)$ at $(\varpi,t)$, minus $2\alpha\log2$, and Lemma~\ref{lem:rate}(d) finishes the proof.
\end{proof}

\subsubsection*{The lower bound}

\begin{proposition}[Pair exponent, lower bound]\label{prop:lowerexact}
For $0<\alpha<1$ and $(x,y)\in\operatorname{int}\mathcal S_\alpha$, $\liminf_n\frac1n\log\E N_n^2\ge\mathcal F_\alpha(x,y)$.
\end{proposition}

\begin{proof}
Let $k=\lfloor\alpha n\rfloor$, $a=\lfloor xn\rfloor$, $b=\lfloor yn\rfloor$. For large $n$, $0<a,b<k$ and $n-2k+a,\,n-2k+b>0$. Restricting
$\E N_n^2$ to ordered pairs of support pairs of size $k$ with overlaps $a$ (rows) and $b$ (columns),
$\E N_n^2\ge\mathcal N_k(a)\mathcal N_k(b)\,q(a,b)q(b,a)$, so it suffices to show $\liminf\frac1n\log q(a,b)\ge\mathcal Q_\alpha(x,y)$; the factor
$q(b,a)$ is the same statement with $x,y$ exchanged. By Lemma~\ref{lem:rate}(d) it suffices to show, for fixed
$\varpi\in\operatorname{int}\mathcal O$ with $\bar\rho(\varpi)<1$ and $t$ with $t_1t_2\ne0$, that
$\liminf\frac1n\log\E[\mathcal W\mathcal R]\ge G^{\alpha,x}(\bar\rho(\varpi),t)-\frac\alpha2|t|^2-\mathcal I_{\alpha,y}(\varpi)$.

\emph{The determinant factor.} Let $v_1=\varpi_2/(\varpi_2+\varpi_4)$, $v_2=\varpi_3/(\varpi_3+\varpi_5)$ and $\bar\rho=\bar\rho(\varpi)$, the limits of
$|u_1^\cap|^2$, $|u_2^\cap|^2$ and $\rho$ when $\hat\varpi_n\to\varpi$. Since $\varpi\in\operatorname{int}\mathcal O$, $\bar\rho^2<v_1v_2$, so the limits of the quantities
of Lemma~\ref{lem:D1} are positive: $\zeta^2=|u_2^\cap|^2-\rho^2\to v_2-\bar\rho^2>v_2(1-v_1)>0$, $\varsigma^2\to1-v_2=\varpi_5/(\varpi_3+\varpi_5)>0$,
and symmetrically for $s=2$. Lemma~\ref{lem:D1} is stated for $|T_s|\in[t_0,1/t_0]$, so negative $T_s$ are allowed.
Choose $t_0$ so that these limits and $|t_s|$ lie in the
interior of the corresponding ranges, and let
$N_\varepsilon=\{|\hat\varpi_n-\varpi|_\infty<\varepsilon,\ |T-t|_\infty<\varepsilon\}$. For small $\varepsilon$, $(u,T)$ satisfies the hypotheses of
Lemma~\ref{lem:D1} on $N_\varepsilon$, so $\mathcal R\ge n^{-C}$ there.

\emph{The three factors.} As in the proof of Theorem~\ref{thm:A}, $\frac1n\log\mathcal W=\hat G_n(\rho,T)$ converges to $G^{\alpha,x}$
uniformly on the closure of the set of $(\rho,T)$ allowed by $N_\varepsilon$, and $\P(|T_s-t_s|<\varepsilon)\ge\varepsilon\sqrt{k/2\pi}\,e^{-k(|t_s|+\varepsilon)^2/2}$. For
$\hat\varpi_n$, write $n\hat\varpi_n=(S_\cap,S_1,S_2)$ with $S_\cap$ a sum of $b$ independent copies of $(|gh|,g^2,h^2)$ and $S_1,S_2$
independent $\chi^2_{k-b}$ variables. For large $n$, $|\hat\varpi_n-\varpi|_\infty<\varepsilon$ holds as soon as $|S_\cap/b-\varpi_{1:3}/y|_\infty<\varepsilon/2$,
$|S_1/(k-b)-\varpi_4/(\alpha-y)|<\varepsilon/2$ and $|S_2/(k-b)-\varpi_5/(\alpha-y)|<\varepsilon/2$. The three events are independent, and
Cram\'er's theorem in $\R^3$ and in $\R$ \cite[Cor.~6.1.6]{DemboZeitouni} (the origin is interior to the domains of
$\mathcal P_\cap$ and $\mathcal P_\chi$) bounds their probabilities below by $e^{-b(\mathcal P_\cap^*(\varpi_{1:3}/y)+o(1))}$ and
$e^{-(k-b)(\mathcal P_\chi^*(\varpi_s/(\alpha-y))+o(1))}$, $s=4,5$. By Lemma~\ref{lem:rate}(c),
$\liminf\frac1n\log\P(|\hat\varpi_n-\varpi|_\infty<\varepsilon)\ge-\mathcal I_{\alpha,y}(\varpi)$. Since $u$ and $T$ are independent,
\[
\E[\mathcal W\mathcal R]\ge n^{-C}e^{n\inf_{N_\varepsilon}\hat G_n}\,\P(|\hat\varpi_n-\varpi|_\infty<\varepsilon)\,\P(|T-t|_\infty<\varepsilon),
\]
and letting $n\to\infty$ and then $\varepsilon\downarrow0$, by continuity of $G^{\alpha,x}$, gives the claim.
\end{proof}

\subsubsection*{Proof of Theorem~\ref{thm:Aexact}}

Let $\beta_2^\circ=\sup_{0<\alpha<1}\sup_{\operatorname{int}\mathcal S_\alpha}\mathcal F_\alpha$. By Proposition~\ref{prop:lowerexact},
$\liminf\frac1n\log\E N_n^2\ge\beta_2^\circ$, and by Lemma~\ref{lem:interior} the suprema over $\mathcal S_\alpha$ and over its interior agree. So it
suffices to show $\limsup\frac1n\log\E N_n^2\le\beta_2^\circ$. We first note that $\beta_2^\circ\ge0.5715780$. At the certified point of
the proof of Theorem~\ref{thm:A}, let $\vartheta^*=(\theta,-\kappa_1/2,-\kappa_2/2,(1-\omega_1)/2,(1-\omega_2)/2)\in\mathcal U$ and
$\varpi^*=(xM,xQ_1,xQ_2,(\alpha-x)/\omega_1,(\alpha-x)/\omega_2)=\nabla\mathcal P_{\alpha,x}(\vartheta^*)$. By the gradient inequality for the convex
function $\mathcal P_{\alpha,x}$, $\mathcal I_{\alpha,x}(\varpi^*)=\langle\vartheta^*,\varpi^*\rangle-\mathcal P_{\alpha,x}(\vartheta^*)=\gamma$, and $\bar\rho(\varpi^*)=\rho^*$. So the
certified lower bound $2c(\alpha,x)+2[-2\alpha\log2+G(\rho^*,t,t)-\gamma]$ is the value of the brackets in $\mathcal F_\alpha(x,x)$ at
$(\varpi^*,(t,t))$, hence at most $\mathcal F_\alpha(x,x)$, with $(x,x)\in\operatorname{int}\mathcal S_\alpha$.

Let $N_{n,k}$ be the number of equilibria with support size $k$. By the Cauchy--Schwarz inequality
$N_n^2\le n\sum_kN_{n,k}^2$, so $\E N_n^2\le n^2\max_k\E N_{n,k}^2$, and pairs of equilibria with different support sizes need
no separate treatment. If $k\le0.03n$ or $k\ge0.97n$, then $N_{n,k}\le\binom nk^2$ and
$\E N_{n,k}^2\le\binom nk^2\E N_n\le e^{n(2H(0.03)+\beta+o(1))}$, and $2H(0.03)+\beta<0.2695+0.2817<0.5513<\beta_2^\circ$.

For $0.03n<k<0.97n$, write $\E N_{n,k}^2=\sum_{a,b}\mathcal N_k(a)\mathcal N_k(b)\P(E(I_1,J_1)\cap E(I_2,J_2))$. The pairs with
$2k-a-b\le n/100$ satisfy $k-a,k-b\le n/100$; given $(I_1,J_1)$ there are at most $((n/100+1)\binom n{\lfloor n/100\rfloor}^2)^2$ such
$(I_2,J_2)$, so these pairs, the diagonal $(a,b)=(k,k)$ included, contribute at most
$\E N_n\,e^{n(4H(0.01)+o(1))}\le e^{n(0.506+o(1))}$. The remaining $(a,b)$, at most $(n+1)^2$ of them, have $(a,b)\ne(k,k)$, and each
contributes $\mathcal N_k(a)\mathcal N_k(b)q(a,b)q(b,a)$. Choose, for each $n$, a maximiser $(k_n,a_n,b_n)$ of this quantity over these
ranges, and a subsequence along which $\frac1n\log$ of the maximum converges to its limit superior and
$(k_n,a_n,b_n)/n\to(\alpha,x,y)$. Then $\alpha\in[0.03,0.97]$, $(x,y)\in\mathcal S_\alpha$ and $2\alpha-x-y\ge1/100$, and by the uniform Stirling
estimate, the continuity of $c$ and Proposition~\ref{prop:upperexact} applied to $q(a_n,b_n)$ and to $q(b_n,a_n)$, the limit is at most
$\mathcal F_\alpha(x,y)\le\beta_2^\circ$, by Lemma~\ref{lem:interior}. Together, $\limsup\frac1n\log\E N_n^2\le\beta_2^\circ$. \qed

\begin{remark}[Numerical value of $\beta_2$]\label{rem:numexact}
For $0<y<\alpha$, $\mathcal P_\cap$ and $\mathcal P_\chi$ are steep (their gradients blow up at the boundaries of their domains), so
$\nabla\mathcal P_{\alpha,y}$ maps $\operatorname{int}\mathcal U$ onto the interior of the domain of $\mathcal I_{\alpha,y}$, which contains $\operatorname{int}\mathcal O$
\cite[Thm.~26.5]{Rockafellar1970}, and $\mathcal I_{\alpha,y}(\nabla\mathcal P_{\alpha,y}(\vartheta))=\langle\vartheta,\nabla\mathcal P_{\alpha,y}(\vartheta)\rangle-\mathcal P_{\alpha,y}(\vartheta)$.
With Lemma~\ref{lem:rate}(d), $\mathcal Q_\alpha(x,y)$ is therefore a smooth supremum over $(\vartheta,t)\in\operatorname{int}\mathcal U\times\R^2$. In closed form,
with $m_1=1-2\vartheta_2$, $m_2=1-2\vartheta_3$ and $r=\vartheta_1/\sqrt{m_1m_2}<1$,
\[
\mathcal P_\cap(\vartheta)=\log\tfrac2\pi-\tfrac12\log(m_1m_2)+\log\operatorname{ac}(r),\qquad
\operatorname{ac}(r)=\begin{cases}\arccos(-r)/\sqrt{1-r^2},&|r|<1,\\ 1,&r=-1,\\ \operatorname{arccosh}(-r)/\sqrt{r^2-1},&r<-1;\end{cases}
\]
for $|r|<1$ this is the function $\Xi$ of the proof of Theorem~\ref{thm:A} (with $\theta=\vartheta_1$, $\kappa_s=-2\vartheta_{s+1}$), and the
branch $r\le-1$, where $D\le0$, is needed for the lower tail of $\rho$. On the diagonal $x=y$ with $\vartheta$ symmetric under
exchange of the supports and $t_1=t_2$, the bracket in $\mathcal Q_\alpha(x,x)$ at $\varpi=\nabla\mathcal P_{\alpha,x}(\vartheta)$ is the quantity
$G(\rho^*,t,t)-\gamma$ of the proof of Theorem~\ref{thm:A}. We maximised over $(\vartheta,t)$ from several starting points at each
point of a grid of $20$ values of $\alpha\in[0.03,0.9]$ and $17\times17$ values of $(x/\alpha,y/\alpha)$, at $\alpha\in\{0.93,0.95,0.97\}$, and then
over $(\alpha,x,y)$ by the Nelder--Mead method from six asymmetric starting points. Every search ends at the symmetric point
$\alpha=0.3275115$, $x=y=0.1312141$, with symmetric $\vartheta$ and $t_1=t_2=0.767949$, which is the point of the proof of
Theorem~\ref{thm:A}, with value $0.5715780082746$; on the grid the maximum over $(x,y)$ lies on the diagonal for every $\alpha$, and
values near the boundary of $\mathcal S_\alpha$ are much lower (at $\alpha=0.3275$, for instance, $0.360$ at $y=10^{-4}\alpha$ and $0.287$ at
$x=y=0.99\alpha$). These computations are in floating point and are not certified. They support Conjecture~\ref{conj:sharp}, which by
Theorem~\ref{thm:Aexact} is now the statement that a finite-dimensional supremum is attained at a known point.
\end{remark}

\section{The typical count}\label{sec:typical}

\subsection{Conditioning on qualities}
Let $R_i=\sum_ja_{ij}$, $C_j=\sum_ib_{ij}$, $t_i=R_i/\sqrt n$, $t'_j=C_j/\sqrt n$; these are iid $N(0,1)$, and
$\mu_i=R_i/n$. For a support pair write $k=|I|=|J|$, $\alpha=k/n$, $M=A_{IJ}$ and $\Sigma_J=I_k-\frac1n\one\one^\top$.

\begin{lemma}[Rows given the qualities]\label{lem:C0}
Given $R$, the rows of $A$ are independent and $a_{iJ}=\mu_i\one+\xi_i$ with $\xi_i\sim N(0,\Sigma_J)$. $\Sigma_J$ has
eigenvalue $1-\alpha$ on $\one$ and $1$ on $\one^\perp$.
\end{lemma}

Given $(R,C)$, the $A$-event of $(I,J)$ depends on $J$ only through $|J|$ (the columns of $A$ remain exchangeable)
and the $B$-event on $I$ only through $|I|$. With Lemma~\ref{lem:fact} this gives the exact factorisation
\begin{equation}\label{eq:condfact}
\E\big[N_{n,k}\mid R,C\big]=\Big[\sum_{|I|=k}\P(E_A(I,J_0)\mid R)\Big]\Big[\sum_{|J|=k}\P(E_B(I_0,J)\mid C)\Big],
\qquad I_0=J_0=\{1,\dots,k\},
\end{equation}
for the number $N_{n,k}$ of equilibria with support size $k$: indeed $\E[N_{n,k}\mid R,C]=\sum_{I,J}\P(E_A(I,J)\mid R)\P(E_B(I,J)\mid C)$
because $A$ and $B$ are independent and $E_A$, $E_B$ depend on $A$ and $B$ only, and the two factors equal
$\P(E_A(I,J_0)\mid R)$ and $\P(E_B(I_0,J)\mid C)$ because the law of $A$ given $R$ is invariant under permutations of columns,
and that of $B$ given $C$ under permutations of rows.

\begin{lemma}[Conditional Kac--Rice identity]\label{lem:C1}
Let $z=M^{-1}\one$, $s=\one^\top z$, $x=\Sigma_J^{1/2}z$ and $u_i(z)=(1-\mu_is)/|x|$. Then
\[
\P(E_A(I,J)\mid R)=\int_{z>0}\!\Delta(z)\prod_{i\in I}\frac{\varphi(u_i)}{|x|}\prod_{i\notin I}\Phi(u_i)\,dz
+\int_{z<0}\!\Delta(z)\prod_{i\in I}\frac{\varphi(u_i)}{|x|}\prod_{i\notin I}\Phi(-u_i)\,dz,
\]
with $\Delta(z)=\E\big[|\det M|\,\big|\,Mz=\one,R\big]$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:one}, $E_A$ holds iff $z$ is one-signed and $a_{iJ}\cdot z<1$ (if $s>0$), resp.\ $>1$ (if $s<0$),
for $i\notin I$. Given $R$ these rows are independent of $M$ and $a_{iJ}\cdot z\sim N(\mu_is,|x|^2)$, which gives the
outside factors. The field $F(z)=Mz-\one$ is Gaussian with $F(z)\sim N(\mu_Is-\one,|x|^2I)$ for $z\ne0$ and derivative
$M$, and $\det M\ne0$ almost surely, so $z=M^{-1}\one$ is the unique zero of $F$. The single-field version of the proof
of Lemma~\ref{lem:affrice} applies verbatim (take one block, $h$ supported in $\{z\ne0\}$ and $\Theta$ the indicator that $z$ is
one-signed with the outside inequalities): the substitution $w=F(z)$, whose Jacobian is $|\det M|$, gives
$\int\delta_\varepsilon(F(z))|\det M|h(z)\Theta\,dz\to h(z^*)\Theta(z^*)$, and taking expectations, conditioning on $F(z)=w$ and
letting $\varepsilon\to0$ gives the density $p_z(0)\Delta(z)=\Delta(z)\prod_{i\in I}\varphi(u_i)/|x|$ of the zero on $\{z\ne0\}$, which
carries all its mass.
\end{proof}

\begin{lemma}[Determinant given the constraint]\label{lem:D2}
For $k<n$, $\Delta(z)=(1-\alpha)^{1/2}|x|^{-1}\E|\det(Y+\mu_Iw^\top)|$, where $Y=[\one,H]$ with $H$ an iid Gaussian $k\times(k-1)$
matrix and $w\in\R^k$ is a vector with $w_1=0$ and $|w|\le(k/(1-\alpha))^{1/2}$. Hence
\[
\Delta(z)\le\Big(1+\tfrac{k^{3/2}|\mu_I|}{\sqrt{(1-\alpha)(k-2)}}\Big)\Delta_0(z),\qquad \Delta_0(z)=\frac{(1-\alpha)^{1/2}\sqrt k\,c_{k-1}}{|x|},
\]
with equality when $\mu_I=0$. Here $\mu_I=(\mu_i)_{i\in I}$ and $|\mu_I|^2=\frac1n\sum_{i\in I}t_i^2$, so on the event
$\{\sum_it_i^2\le2n\}$ we have $|\mu_I|\le\sqrt2$ for every $I$, and the prefactor is at most $1+\sqrt2\,k^{3/2}/\sqrt{(1-\alpha)(k-2)}$, which is at most $2n$ for $3\le k\le n/2$ and at most
$4n/\sqrt{1-\alpha_{\max}}$ for $3\le k\le\alpha_{\max}n$, for any $\alpha_{\max}<1$.
\end{lemma}
\begin{proof}
Write the matrix with rows $\xi_i$, $i\in I$, as $G\Sigma_J^{1/2}$ with $G$ iid Gaussian. Then $M=(G+\mu_I\hat\one^\top)\Sigma_J^{1/2}$, $\hat\one=\Sigma_J^{-1/2}\one$, and
$Mz=\one$ iff $Gx=\one-\mu_I(\hat\one^\top x)$. In an orthonormal basis $(x/|x|,e_2,\dots,e_k)$ the first column of
$G+\mu_I\hat\one^\top$ is $(Gx+\mu_I\hat\one^\top x)/|x|=\one/|x|$, and the others are $Ge_j+\mu_I(\hat\one^\top e_j)$, where the $Ge_j$
are iid Gaussian and independent of the constraint. This gives the representation. The rank-one update
$\det(Y+\mu w^\top)=\det Y+w^\top\operatorname{adj}(Y)\mu$, $\E|\det Y|=\sqrt k\,c_{k-1}$, $\E|\operatorname{adj}(Y)_{ji}|=
\sqrt{k-1}\,c_{k-2}$ for $j\ge2$, and $\E\chi_{k-1}\ge\sqrt{k-2}$ give the bound.
\end{proof}

\begin{proposition}[Polar form]\label{prop:C3}
Let $k<n$, $g\sim N(0,I_k)$, $m_1=\frac1k\sum|g_j|$, $m_2=\frac1k\sum g_j^2$, $r=m_2/m_1^2$, $\sigma(r)=(\alpha/(r-\alpha))^{1/2}$ and
$v_i=\tau-\sigma t_i$. Let $K_k=\sqrt k\,c_{k-1}(1-\alpha)^{1/2}|S^{k-1}|2^{-k}$, and let $1+\epsilon_n$ be any bound for the prefactor of
Lemma~\ref{lem:D2} that holds for every $I$ of size $k$ (for instance $1+\epsilon_n=2n$ on $\{\sum_it_i^2\le2n\}$). Then
\[
\P(E_A(I,J)\mid R)\le(1+\epsilon_n)K_k\,\E_g\Big[(1+\sigma^2)^{k/2}\int_\R\prod_{i\in I}\varphi(v_i)\prod_{i\notin I}\Phi(v_i)\,d\tau\Big],
\]
with equality when $t_I=0$ and $1+\epsilon_n$ is replaced by $1$.
\end{proposition}
\begin{proof}
Put $z=\pm\ell\,\omega$ with $\ell>0$ and $\omega$ on the positive orthant of the sphere. Then $s=\pm\ell(k/r)^{1/2}$ with
$r=k/(\one^\top\omega)^2$, $|x|=\ell(1-\alpha/r)^{1/2}$, and $u_i=\pm(\tau\mp\sigma t_i)$ with $\tau=1/|x|$ (positive
orthant) or $\tau=-1/|x|$ (negative orthant). The factors $|x|^{-1}$ (from $\Delta_0$), $|x|^{-k}$ and $\ell^{k-1}d\ell$
combine to $(1+\sigma^2)^{k/2}d\tau$. In the negative orthant $u_i=\tau'+\sigma t_i$ with $\tau'=1/|x|$, the outside factor is
$\Phi(-\tau'-\sigma t_i)$, and $\tau=-\tau'$ gives the same integrand with $\tau<0$. A uniform point of the orthant of the sphere is $|g|/\|g\|$.
\end{proof}
As a check, Monte Carlo of $\P(E_A\mid R=0)$ ($2\times10^6$ games) for $(k,n)=(2,5)$ gives
$0.11927\pm0.00023$ against $0.11965$ for the right side (itself computed by Monte Carlo over $g$, relative error
about $0.1\%$), and for $(3,6)$, $0.06857\pm0.00018$ against $0.06871$. For the two quality vectors $t\ne0$ tested, the
probability exceeds the value with $\epsilon_n=0$ by $10\%$ and $19\%$, as Lemma~\ref{lem:D2} allows (\texttt{code/c3\_check.py},
seeded; its saved output is in the folder \texttt{code/outputs}).

\subsection{The conditional rate}
Summing over $I$ costs nothing beyond an exact Chernoff bound: for every $\lambda$,
\[
\sum_{|I|=k}\prod_{i\in I}\varphi(v_i)\prod_{i\notin I}\Phi(v_i)\le e^{-\lambda k}\prod_{i=1}^n\big(\Phi(v_i)+e^\lambda\varphi(v_i)\big).
\]
Stirling's formula gives $\frac1n\log K_k=\frac\alpha2\log 2\pi-\alpha\log2+o(1)$. Let
$I(r)=\inf\{\Lambda^*(m_1,m_2):m_1>0,\ m_2=rm_1^2\}$, where $\Lambda^*$ is the Legendre transform of the log-moment generating
function $\Lambda$ of $(|g_1|,g_1^2)$ in Lemma~\ref{lem:chernoffr}; by the proof of Proposition~\ref{prop:soft} this is the
large-deviation rate of $r=m_2/m_1^2$. Heuristically, this large-deviation principle and Laplace's method in $\tau$ suggest
that the rate of the $A$-factor of \eqref{eq:condfact} for a quality profile with empirical law $\nu$ is at most
\begin{multline*}
s_1(\alpha;\nu)=-\alpha\log2+\tfrac\alpha2\log2\pi+\sup_{r,\tau}\Big\{-\alpha I(r)+\tfrac\alpha2\log(1+\sigma^2)\\
+\inf_\lambda\Big[\int\log\big(\Phi(\tau-\sigma t)+e^\lambda\varphi(\tau-\sigma t)\big)\nu(dt)-\lambda\alpha\Big]\Big\},
\end{multline*}
and we set $s_c=\sup_\alpha 2s_1(\alpha;N(0,1))$. This is motivation only: $s_1$ and $s_c$ are definitions, and the proof
of Theorem~\ref{thm:B} uses neither the large-deviation principle for $r$ nor Laplace's method, but the exact Chernoff bounds
of Lemma~\ref{lem:chernoffr}, valid for every $k$. The next lemma shows that conditioning can only lower the rate,
and that averaging over the quality profile gives back at most McLennan and Berg's rate.

\begin{lemma}[Jensen bound]\label{lem:jensen}
Let $g(\alpha,u)=H(\alpha)-\alpha\log2+(1-\alpha)\log\Phi(u)-\frac\alpha2u^2$, so that $\beta=2\max_{\alpha,u}g$. For every
$\alpha$, every probability measure $\nu$ on $\R$ and every $(r,\tau)$, with $u=\tau/\sqrt{1+\sigma^2}$,
\[
-\alpha\log2+\tfrac\alpha2\log2\pi+\tfrac\alpha2\log(1+\sigma^2)+\inf_\lambda\Big[\int f_{\tau,\sigma,\lambda}\,d\nu-\lambda\alpha\Big]-\mathrm{KL}(\nu\,|\,N(0,1))\le g(\alpha,u),
\]
where $f_{\tau,\sigma,\lambda}(t)=\log(\Phi(\tau-\sigma t)+e^\lambda\varphi(\tau-\sigma t))$. In particular,
since $I\ge0$, $s_1(\alpha;\nu)-\mathrm{KL}(\nu)\le\max_ug(\alpha,u)$, and $s_c\le\beta$.
\end{lemma}
\begin{proof}
By the Gibbs variational principle, $\int f\,d\nu-\mathrm{KL}(\nu)\le\log\E e^{f(Z)}$, and
$\E\Phi(\tau-\sigma Z)=\Phi(u)$, $\E\varphi(\tau-\sigma Z)=\varphi(u)/\sqrt{1+\sigma^2}$. So for each $\lambda$ the bracket
minus $\mathrm{KL}$ is at most $\log(\Phi(u)+e^{\lambda'}\varphi(u))-\lambda'\alpha-\frac\alpha2\log(1+\sigma^2)$ with
$\lambda'=\lambda-\frac12\log(1+\sigma^2)$; the $\sigma$-terms cancel. Finally
$\inf_{\lambda'}[\log(a+e^{\lambda'}b)-\lambda'\alpha]=H(\alpha)+(1-\alpha)\log a+\alpha\log b$ for $a,b>0$, and
$\alpha\log\varphi(u)+\frac\alpha2\log2\pi=-\frac\alpha2u^2$.
\end{proof}
The inequality $s_1(\alpha;\nu)-\mathrm{KL}(\nu)\le\max_ug(\alpha,u)$ should be an equality after the supremum over $\nu$, by exchanging
$\sup_\nu$ and $\inf_\lambda$ (the bracket is concave in $\nu$ and convex in $\lambda$) and using the Gibbs principle; we do not use
this and do not prove it. As a check, \texttt{code/typical\_bound2.py} evaluates the bound with the infimum over $\lambda$ taken
after the Gaussian average (``annealed'' in the script), which returns $\beta$ to $10^{-10}$, and with the average inside
the logarithm replaced by the Gaussian one (``quenched''), which returns $s_c$.

\begin{lemma}[Chernoff bounds for $r$]\label{lem:chernoffr}
Let $g\sim N(0,I_k)$, $m_1=\frac1k\sum|g_j|$, $m_2=\frac1k\sum g_j^2$, $r=m_2/m_1^2$ and, for $\eta<\frac12$,
$\Lambda(\theta,\eta)=\log\E e^{\theta|g_1|+\eta g_1^2}=-\frac12\log(1-2\eta)+\log2+\log\Phi(\frac{\theta}{\sqrt{1-2\eta}})+\frac{\theta^2}{2(1-2\eta)}$.
For every $k$ and $\theta$,
\begin{align}
\P(r\ge a)&\le\exp\big(-k[-\theta^2/(4\eta a)-\Lambda(\theta,\eta)]\big)\qquad(0<\eta<\tfrac12),\label{eq:chup}\\
\P(r\le b,\ m_1\in[x_0,x_1])&\le\exp\big(-k[\min_{x\in\{x_0,x_1\}}(\theta x+\eta bx^2)-\Lambda(\theta,\eta)]\big)\qquad(\eta\le0).\label{eq:chlow}
\end{align}
\end{lemma}
\begin{proof}
Markov's inequality for $e^{k(\theta m_1+\eta m_2)}$, with $\eta m_2\ge\eta am_1^2$ (resp.\ $\eta bm_1^2$), and
$\min_x(\theta x+\eta ax^2)=-\theta^2/(4\eta a)$ for $\eta>0$, while for $\eta\le0$ the concave function is minimised at an
endpoint.
\end{proof}

\begin{lemma}[Reduction to finitely many checks]\label{lem:reduction}
Let $s_\star>0$, $U=[a_-,a_+]\subset(0,1)$, $W_r=[w_-,w_+]$ with $4a_+<w_-$, $0\le u_-<u_+$ and $I_0\ge0$. Write
$\sigma=\sigma(\alpha,r)=\sqrt{\alpha/(r-\alpha)}$, $c(\sigma)=\frac12\log2\pi-\log2+\frac12\log(1+\sigma^2)$,
$\Psi(\sigma,\tau,\lambda)=\E\log(\Phi(\tau-\sigma Z)+e^\lambda\varphi(\tau-\sigma Z))$ with $Z\sim N(0,1)$, and
$\mathcal J(u)=\sup_\alpha2g(\alpha,u)$, which equals $2\log(\Phi(u)+\frac12e^{-u^2/2})$ by the proof of Lemma~\ref{lem:betacert}.
Suppose that
\begin{enumerate}
\item[(a)] $2\max_ug(\alpha,u)\le s_\star$ for $\alpha\in(0,1)\setminus U$;
\item[(b)] $I(r)\ge I_0$ for $r\notin W_r$, and $2[g(\alpha,u)-I_0\alpha]\le s_\star$ for $\alpha\in U$ and all $u$;
\item[(c)] $\mathcal J(u)\le s_\star$ for $u\notin(u_-,u_+)$;
\item[(d)] $U\times W_r$ is a finite union of closed rectangles $R=[a_0,a_1]\times[r_0,r_1]$, each carrying numbers $\mu_R$ and
$I_R\ge0$ such that $I(r)\ge I_R$ for $r\in[r_0,r_1]$ and
\begin{equation}\label{eq:rectcheck}
2\Psi\big(\sigma,\tau,c(\sigma)+\mu_R\big)-2\alpha(\mu_R+I_R)\le s_\star\quad\text{for }(\alpha,r)\in R,\ u\in[u_-,u_+],\ \tau=u\sqrt{1+\sigma^2}.
\end{equation}
\end{enumerate}
Then $s_c\le s_\star$. Moreover, the hypotheses on $I$ and \eqref{eq:rectcheck} can be checked as follows.
\begin{enumerate}
\item[(e)] \emph{Rates.} If $a>0$, $\theta\in\R$, $0<\eta<\frac12$ and $I_*=-\theta^2/(4\eta a)-\Lambda(\theta,\eta)$, then $I(r)\ge I_*$ for
$r\ge a$, and $\P(r\ge a)\le e^{-kI_*}$ for every $k$. If $I_*$ is at most each of the $42$ exponents of the following bounds
with threshold $b$, namely bound \eqref{eq:chlow} on each of the $40$ cells $[0.60+\frac i{100},0.61+\frac i{100}]$,
$0\le i<40$, of $m_1$ (each with its own $\theta$ and $\eta\le0$), and the bounds $\P(m_1\ge1)\le e^{-k[\theta_+-\Lambda(\theta_+,0)]}$ and
$\P(m_1\le0.6)\le e^{-k[0.6\theta_--\Lambda(\theta_-,0)]}$ with $\theta_+>0>\theta_-$, then $I(r)\ge I_*$ for $r\le b$, and
$\P(r\le b)\le42e^{-kI_*}$ for every $k$.
\item[(f)] \emph{Strips.} Fix $R=[a_0,a_1]\times[r_0,r_1]\subseteq U\times W_r$, a number $\mu$ and $I_R\ge0$. Let
$s_0<s_1<\dots<s_N$ with $s_0\le\sigma(a_0,r_1)$ and $s_N\ge\sigma(a_1,r_0)$, put $w_i=s_i^2/(1+s_i^2)$, and suppose that for
each $i<N$ there are $\varkappa_i\le0$ and $\bar\Psi_i$ with
\[
2\Psi\big(\sigma,\tau,c(\sigma)+\mu\big)-\varkappa_i(\sigma-s_i)\le\bar\Psi_i\quad\text{for }\sigma\in[s_i,s_{i+1}],\
\tau\in\big[u_-\sqrt{1+s_i^2},\,u_+\sqrt{1+s_{i+1}^2}\big].
\]
For each $i$ with $\alpha_i^-:=\max(a_0,r_0w_i)\le\alpha_i^+:=\min(a_1,r_1w_{i+1})$ put
$\Upsilon_i(\alpha)=\bar\Psi_i+\varkappa_i\big(\max(s_i,\sigma(\alpha,r_1))-s_i\big)-2\alpha(\mu+I_R)$. If, for every such $i$,
$\Upsilon_i\le s_\star$ at $\alpha_i^-$, at $\alpha_i^+$ and, when it lies in $[\alpha_i^-,\alpha_i^+]$, at $r_1w_i$, then
\eqref{eq:rectcheck} holds on $R$ with $\mu_R=\mu$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $\mathcal B(\alpha,r,\tau)=\alpha c(\sigma)+\inf_\lambda[\Psi(\sigma,\tau,\lambda)-\lambda\alpha]$; this is also the function
$\mathcal B$ of the proof of Theorem~\ref{thm:B}. Since $\int\log(\Phi(\tau-\sigma t)+e^\lambda\varphi(\tau-\sigma t))\,N(0,1)(dt)=\Psi(\sigma,\tau,\lambda)$
and $\alpha c(\sigma)=-\alpha\log2+\frac\alpha2\log2\pi+\frac\alpha2\log(1+\sigma^2)$, the definition of $s_1$ reads
$s_1(\alpha;N(0,1))=\sup_{r,\tau}[\mathcal B(\alpha,r,\tau)-\alpha I(r)]$. By Lemma~\ref{lem:jensen} with $\nu=N(0,1)$,
$\mathcal B(\alpha,r,\tau)\le g(\alpha,u)$ with $u=\tau/\sqrt{1+\sigma^2}$, and $I\ge0$ because $\Lambda(0,0)=0$. Fix $(\alpha,r,\tau)$. If
$\alpha\notin U$, then $2[\mathcal B-\alpha I(r)]\le2g(\alpha,u)\le s_\star$ by (a). If $\alpha\in U$ and $r\notin W_r$, it is at most
$2[g(\alpha,u)-\alpha I_0]\le s_\star$ by (b). If $\alpha\in U$, $r\in W_r$ and $u\notin(u_-,u_+)$, it is at most $2g(\alpha,u)\le\mathcal J(u)\le s_\star$
by (c). Otherwise take a rectangle $R\ni(\alpha,r)$ as in (d). Weak duality (every $\lambda$ bounds the infimum from above),
with $\lambda=c(\sigma)+\mu_R$, gives
\begin{equation}\label{eq:weakdual}
\mathcal B(\alpha,r,\tau)\le\Psi\big(\sigma,\tau,c(\sigma)+\mu_R\big)-\alpha\mu_R,
\end{equation}
so, as $I(r)\ge I_R$, $2[\mathcal B-\alpha I(r)]$ is at most the left side of \eqref{eq:rectcheck}, hence at most $s_\star$. So
$2s_1(\alpha;N(0,1))\le s_\star$ for every $\alpha$, that is, $s_c\le s_\star$.

(e) For all $(\theta',\eta')$ and $(m_1,m_2)$, $\Lambda^*(m_1,m_2)\ge\theta'm_1+\eta'm_2-\Lambda(\theta',\eta')$. Let $m_1>0$ and $m_2=rm_1^2$. If
$r\ge a$ and $\eta>0$, then $\theta m_1+\eta m_2\ge\theta m_1+\eta am_1^2\ge-\theta^2/(4\eta a)$, so $\Lambda^*(m_1,rm_1^2)\ge I_*$; taking the
infimum over $m_1$ gives $I(r)\ge I_*$. If $r\le b$ and $\eta\le0$, then $\theta m_1+\eta m_2\ge\theta m_1+\eta bm_1^2$, which for $m_1$
in a cell $[x_0,x_1]$ is at least its minimum over the two endpoints, by concavity; for $m_1\ge1$, $\theta_+m_1\ge\theta_+$; and
for $m_1\le0.6$, $\theta_-m_1\ge0.6\theta_-$. The $40$ cells and the two tails cover $(0,\infty)$, so $\Lambda^*(m_1,rm_1^2)\ge I_*$ for
every $m_1>0$, and $I(r)\ge I_*$. The probability bounds are Lemma~\ref{lem:chernoffr} and, for the two tails of $m_1$,
Markov's inequality for $e^{k\theta_\pm m_1}$, with a union bound over the $42$ pieces in the second case.

(f) Let $(\alpha,r)\in R$, $u\in[u_-,u_+]$ and $\sigma=\sigma(\alpha,r)$. Since $\sigma$ increases in $\alpha$ and decreases in $r$,
$\sigma\in[s_0,s_N]$; take $i$ with $\sigma\in[s_i,s_{i+1}]$. As $u_-\ge0$, $\tau=u\sqrt{1+\sigma^2}$ lies in
$[u_-\sqrt{1+s_i^2},u_+\sqrt{1+s_{i+1}^2}]$, so the left side of \eqref{eq:rectcheck} is at most
$\bar\Psi_i+\varkappa_i(\sigma-s_i)-2\alpha(\mu+I_R)$. Since $\sigma(\alpha,r)=s$ exactly when $\alpha=rs^2/(1+s^2)$, the condition
$s_i\le\sigma\le s_{i+1}$ means $rw_i\le\alpha\le rw_{i+1}$, so $\alpha\in[\alpha_i^-,\alpha_i^+]$; and $\sigma\ge\max(s_i,\sigma(\alpha,r_1))$.
As $\varkappa_i\le0$, the left side of \eqref{eq:rectcheck} is at most $\Upsilon_i(\alpha)$. On $[\alpha_i^-,\alpha_i^+]$ the function
$\Upsilon_i$ is continuous, affine for $\alpha\le r_1w_i$ (where $\sigma(\alpha,r_1)\le s_i$) and convex for $\alpha\ge r_1w_i$, because
$\varkappa_i\le0$ and $\sigma(\cdot,r_1)$ is concave there: $\sigma''/\sigma=r(4\alpha-r)/(4\alpha^2(r-\alpha)^2)$, which is negative since
$4\alpha\le4a_+<w_-\le r_1$. So the maximum of $\Upsilon_i$ on $[\alpha_i^-,\alpha_i^+]$ is attained at $\alpha_i^-$, at $\alpha_i^+$ or at
$r_1w_i$, and it is at most $s_\star$.
\end{proof}

\begin{lemma}[Certified bound]\label{lem:certcond}
Let $s_\star=0.279088$, $U=[0.282,0.350]$, $W_r=[1.48,1.67]$, $(u_-,u_+)=(0.709,0.891)$ and $I_0=0.006$. Then:
\begin{enumerate}
\item[(i)] $2\max_ug(\alpha,u)\le s_\star$ for $\alpha\notin U$;
\item[(ii)] there are rates $I_*\ge0.006$ as in Lemma~\ref{lem:reduction}(e) for $\{r\ge1.67\}$ and for $\{r\le1.48\}$, so that
$\P(r\ge1.67)\le e^{-0.006k}$ and $\P(r\le1.48)\le42e^{-0.006k}$ for every $k$ and $I(r)\ge0.006$ for $r\notin W_r$; and
$2[g(\alpha,u)-0.006\alpha]\le s_\star$ for $\alpha\in U$;
\item[(iii)] $\mathcal J(u)\le s_\star$ for $u\notin(0.709,0.891)$;
\item[(iv)] $U\times W_r$ is the union of finitely many closed rectangles $R=[a_0,a_1]\times[r_0,r_1]$ with disjoint interiors,
obtained from a grid by bisections. Each $R$ carries a multiplier $\mu_R\in2^{-10}\mathbb Z$ and a rate $I_R\ge0$ defined
with the grid points $r_0^-=\lfloor2^{14}r_0\rfloor2^{-14}\le r_0$ and $r_1^+=\lceil2^{14}r_1\rceil2^{-14}\ge r_1$: $I_R$ is a rate as in
Lemma~\ref{lem:reduction}(e) for $\{r\ge r_0^-\}$ if $r_0^-\ge\pi/2$, for $\{r\le r_1^+\}$ if $r_1^+\le\pi/2$, and $I_R=0$ otherwise. In
particular $I(r)\ge I_R$ on $[r_0,r_1]$, $\P(r\ge r_0)\le e^{-kI_R}$ for every $k$ if $r_0\ge\pi/2$, and $\P(r\le r_1)\le42e^{-kI_R}$
for every $k$ if $r_1\le\pi/2$. Finally, \eqref{eq:rectcheck} holds on every $R$ with $0.2790879$ in place of $s_\star$, through
Lemma~\ref{lem:reduction}(f) with $\sigma$-strips of width $2^{-12}$ and dyadic slopes $\varkappa_i$.
\end{enumerate}
Hence, by Lemma~\ref{lem:reduction}, $s_c\le0.279088$. Numerically (not certified) $s_c=0.2790861353$, and the certified lower
bound of Remark~\ref{rem:sclower} gives $s_c\ge0.27908613$, so the certified constant exceeds $s_c$ by less than $2\cdot10^{-6}$.
\end{lemma}
\begin{proof}
Each statement is checked by \texttt{code/certcond\_sharp.py} (with \texttt{code/certlib.py}) in ball arithmetic, under the
conventions of Appendix~\ref{app:cert}: a box is discarded, or a bound accepted, only when the comparison of Arb
enclosures is certainly true, a non-finite enclosure is never accepted, and floating-point numbers only choose tilts,
multipliers, slopes and splits, which then enter the bounds as exact dyadic or rational numbers. Parts (i) and (ii) are
branch and bound for the natural interval extension of $g$ on $[10^{-4},0.999]\times[-4,12]$; outside that rectangle
$2g\le0.0021$ by the elementary bounds of Appendix~\ref{app:cert}. The rates in (ii) and (iv) are evaluated at exact tilts.
For (iii), $\mathcal J$ increases on $(-\infty,\sqrt{2/\pi}]$ and decreases on $[\sqrt{2/\pi},\infty)$, since $\mathcal J'(u)$ is a positive
multiple of $1/\sqrt{2\pi}-u/2$ (Appendix~\ref{app:cert}). As $0.709<\sqrt{2/\pi}<0.891$, part (iii) follows from the two ball
evaluations $\mathcal J(0.709)=0.2790308\ldots$ and $\mathcal J(0.891)=0.2790411\ldots$; the script also checks (iii) by a branch
and bound on $[-6,0.709]\cup[0.891,10]$, which is not needed. For (iv), the strip bounds of Lemma~\ref{lem:reduction}(f) are
second-order Taylor bounds on boxes: the function and its gradient at the centre are computed by rigorous quadrature on
$|Z|\le10$ plus the explicit tails of Appendix~\ref{app:cert}, and the Hessian is bounded as there; the values of $\Upsilon_i$
are then evaluated with outward-rounded endpoints. The command line, run statistics, software versions and checksums
are in Appendix~\ref{app:cert}. The final claim is Lemma~\ref{lem:reduction}.
\end{proof}

\emph{A simpler fallback.} The script \texttt{code/certcond\_tight.py} checks the hypotheses of Lemma~\ref{lem:reduction} for
the weaker constant $s_\star=0.2797$, with $U=[0.287,0.345]$, $W_r=[1.50,1.65]$, $(u_-,u_+)=(0.7205,0.8785)$ and $I_0=0.0039$, all
multipliers $\mu_R=0$ (that is, $\lambda=c(\sigma)$), all slopes $\varkappa_i=0$, $44$ strips, and rates taken at the cell endpoints
themselves. It is much shorter, does not use the multiplier search of \texttt{code/certcond\_sharp.py} (the two scripts share
only the routines of \texttt{code/certlib.py}), and runs in a few minutes in a single process. The proof of Theorem~\ref{thm:B} below goes
through with these constants in place of those of Lemma~\ref{lem:certcond} (the $\tau$-tail estimate of Appendix~\ref{app:cert}
covers the smaller window), and gives $\P(N_n>e^{(0.2797+\varepsilon)n})\le e^{-c(\varepsilon)n}$. Since $\beta-0.2797>0.0019$, this simpler
fallback already gives $N_n\le e^{-0.0019n}\E N_n$ with probability at least $1-e^{-cn}$. The coarser scripts \texttt{code/certcond.py}
and \texttt{code/certcond\_v2.py} give $0.2805$.

\begin{lemma}[One-sided uniform law of large numbers]\label{lem:ulln}
Let $f_{\tau,\sigma,\lambda}(t)=\log\big(\Phi(\tau-\sigma t)+e^\lambda\varphi(\tau-\sigma t)\big)$ and
$\Psi_\alpha(\tau,\sigma)=\inf_\lambda\big[\E f_{\tau,\sigma,\lambda}(Z)-\lambda\alpha\big]$, $Z\sim N(0,1)$. For every $L$, $\varepsilon>0$ and
compact window $\mathcal A\subset(0,1)$ of $\alpha$, there are $c>0$, a finite family $(\tau_m,\sigma_m,\alpha_m,\lambda_m)$ and events $\mathcal L_n$ with
$\P(\mathcal L_n^c)\le e^{-cn}$ for large $n$, such that on $\mathcal L_n$, for all $|\tau|\le L$, $\sigma\in[0,(\alpha/(1-\alpha))^{1/2}]$ and $\alpha\in\mathcal A$, with
$m$ the nearest net point,
$\frac1n\sum_if_{\tau,\sigma,\lambda_m}(t_i)-\lambda_m\alpha\le\Psi_\alpha(\tau,\sigma)+\varepsilon$.
\end{lemma}
\begin{proof}
Let $F(u,\lambda)=\log(\Phi(u)+e^\lambda\varphi(u))$. Then $\partial_\lambda F\in(0,1)$, $|F(u,\lambda)|\le C_0(1+u^2)$ for
$|\lambda|\le\lambda_{\max}$, and $\partial_uF=(\varphi-e^\lambda u\varphi)/(\Phi+e^\lambda\varphi)$, so
$|\partial_uF|\le\varphi/\Phi+|u|\le3+2|u|$, by $\Phi(u)\ge\varphi(u)|u|/(1+u^2)$ for $u\le-1$ and $\varphi/\Phi\le2.6$ on $[-1,\infty)$.
Hence, for $|\tau|\le L$ and $\sigma\le S=(\max\mathcal A/(1-\max\mathcal A))^{1/2}$, $f_{\tau,\sigma,\lambda}(t)$ is Lipschitz in $(\tau,\sigma)$ with
constant $C(1+t^2)$, $C=C(L,S)$. The function $\lambda\mapsto\E f_{\tau,\sigma,\lambda}(Z)-\lambda\alpha$ is convex with slope
tending to $1-\alpha>0$ as $\lambda\to\infty$ and to $-\alpha<0$ as $\lambda\to-\infty$, uniformly on the compact set of
$(\tau,\sigma,\alpha)$, so its minimum is attained at $|\lambda|\le\lambda_{\max}=\lambda_{\max}(L,\mathcal A)$. Restricted to $|\lambda|\le\lambda_{\max}$,
$\Psi_\alpha(\tau,\sigma)$ is an infimum of functions that are Lipschitz in $(\tau,\sigma,\alpha)$ with a common constant
$C'=3C+\lambda_{\max}$ (using $\E(1+Z^2)=2$), so $\Psi$ is Lipschitz with constant $C'$.

Take a net of mesh $\eta$ in $(\tau,\sigma,\alpha)$, let $\lambda_m$ be a minimiser at the net point $m$, and let
$\mathcal L_n$ be the event that $\frac1n\sum_it_i^2\le2$ and $\frac1n\sum_if_{\tau_m,\sigma_m,\lambda_m}(t_i)\le
\E f_{\tau_m,\sigma_m,\lambda_m}(Z)+\varepsilon/3$ for every $m$. Each of these finitely many events fails with probability
at most $e^{-cn}$ by the Chernoff bound: $t_1^2$ has a finite exponential moment of order $\frac14$, and each
$X=f_{\tau_m,\sigma_m,\lambda_m}(t_1)$ is bounded above by $\log(1+e^{\lambda_m})$ and has $\E X^2<\infty$, so
$\log\E e^{\theta X}=\theta\E X+O(\theta^2)$ as $\theta\downarrow0$ and $\sup_{\theta>0}[\theta(\E X+\varepsilon/3)-\log\E e^{\theta X}]>0$. On
$\mathcal L_n$, for $(\tau,\sigma,\alpha)$ within $\eta$ of $m$,
$\frac1n\sum_if_{\tau,\sigma,\lambda_m}(t_i)-\lambda_m\alpha\le\Psi_{\alpha_m}(\tau_m,\sigma_m)+\varepsilon/3+3C\eta+\lambda_{\max}\eta
\le\Psi_\alpha(\tau,\sigma)+\varepsilon/3+(3C+\lambda_{\max}+C')\eta$, which is at most $\Psi_\alpha(\tau,\sigma)+\varepsilon$ for $\eta$ small.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
\emph{Small and large supports.} By Lemma~\ref{lem:one}, $\E N_{n,k}=\binom nk^2p_k^2$ and
$p_k=2^{1-k}\int\Phi(t)^{n-k}\sqrt{k/2\pi}\,e^{-kt^2/2}dt$. With $\binom nk\le e^{nH(\alpha)}$ and
$h(t)=(1-\alpha)\log\Phi(t)-\frac\alpha2t^2\le0$, one has
\[
\int e^{nh}dt\le e^{(n-1)\max h}\int e^{-\alpha t^2/2}dt,\qquad -\max h\le-h(0)\le\log2,
\]
so $p_k\le4\sqrt n\,2^{-k}e^{n\max h}$ and $\E N_{n,k}\le16n\,e^{2n\max_ug(\alpha,u)}$ for every $1\le k\le n$. For $\alpha=k/n$ outside
$U=[0.282,0.350]$, part (i) of Lemma~\ref{lem:certcond} gives $2\max_ug\le0.27909$, so Markov's inequality without
conditioning gives $\P(N_{n,k}>e^{(0.27909+\varepsilon)n}/n)\le16n^2e^{-\varepsilon n}$.

\emph{Supports in the window.} Fix $\alpha=k/n\in U$. Let $\mathcal E_n$ be the intersection of the events of
Lemma~\ref{lem:ulln} for $t$ and for $t'$, with window $U$, accuracy $\varepsilon$ and $L=8$; then
$\P(\mathcal E_n^c)\le2e^{-cn}$. Work on $\mathcal E_n$. There $\sum_it_i^2\le2n$, so by Lemma~\ref{lem:D2} we may take
$1+\epsilon_n=2n$ in Proposition~\ref{prop:C3}, uniformly in $I$. Write $S(\tau,\sigma)=\sum_{|I|=k}\prod_{i\in I}\varphi(\tau-\sigma t_i)
\prod_{i\notin I}\Phi(\tau-\sigma t_i)$ for the integrand of Proposition~\ref{prop:C3} summed over $I$.

For $|\tau|>L$ we use $(\tau-\sigma t)^2\ge\tau^2/2-\sigma^2t^2$: each of the at most $2^n$ terms of $S$ is at most
$\prod_{i\in I}\varphi(\tau-\sigma t_i)\le\exp(-k\tau^2/4+\sigma^2\sum_it_i^2/2)$. With $\sigma^2\le\alpha/(1-\alpha)$ and $\sum t_i^2\le2n$,
$\int_{|\tau|>L}S\,d\tau\le e^{n(\log2+\alpha/(1-\alpha)-\alpha L^2/4)}$. With the bound on $K_k(1+\sigma^2)^{k/2}$ in Appendix~\ref{app:cert},
the contribution of $|\tau|>L$ to the right side of Proposition~\ref{prop:C3} is at most $e^{n\,e(\alpha)+o(n)}$ with $e(\alpha)<-3.3$ on
$U$ for $L=8$ (Appendix~\ref{app:cert}), hence at most $e^{-n}$ for large $n$. For
$|\tau|\le L$ the Chernoff bound for the sum over $I$ with $\lambda=\lambda_m$ and Lemma~\ref{lem:ulln} give
$S(\tau,\sigma)\le e^{n[\Psi_\alpha(\tau,\sigma)+\varepsilon]}$. Put
\[
\mathcal B(\alpha,r,\tau)=-\alpha\log2+\tfrac\alpha2\log2\pi+\tfrac\alpha2\log(1+\sigma^2)+\Psi_\alpha(\tau,\sigma),\qquad\sigma=\sigma(\alpha,r).
\]
Since $\frac1n\log K_k=\frac\alpha2\log2\pi-\alpha\log2+o(1)$ uniformly in $\alpha\in U$, we get
\begin{equation}\label{eq:Afactor}
\sum_{|I|=k}\P(E_A(I,J_0)\mid R)\le 2n\,\E_g\Big[2L\,e^{n[\sup_{|\tau|\le L}\mathcal B(\alpha,r,\tau)+\varepsilon+o(1)]}\Big]+2ne^{-n}.
\end{equation}
The exponent depends on $g$ only through $r=m_2/m_1^2\in[1,k]$. Since the rectangles of Lemma~\ref{lem:certcond}(iv) arise
from a grid by bisections, their $\alpha$-intervals, taken half-open $[a_0,a_1)$ except for the last, which is closed,
partition $U$; and the rectangles whose $\alpha$-interval contains our $\alpha$ have $r$-intervals $[r_j,r_{j+1}]$ that cover $W_r$
and meet only at endpoints. We split $[1,\infty)$ into $[1,1.48)$, these finitely many intervals, and $(1.67,\infty)$, and use
exact bounds valid for every $k$. With $I_j=I_R$ the rate of the rectangle, Lemma~\ref{lem:certcond}(iv), which rests on
Lemma~\ref{lem:reduction}(e) and Lemma~\ref{lem:chernoffr}, gives $\P(r\ge r_j)\le e^{-kI_j}$ if $r_j\ge\pi/2$ and
$\P(r\le r_{j+1})\le42e^{-kI_j}$ if $r_{j+1}\le\pi/2$; otherwise $I_j=0$. By part (ii), $\P(r\notin W_r)\le43e^{-0.006k}$. Summing
\eqref{eq:Afactor} over these finitely many pieces, whose number does not depend on $n$,
\[
\tfrac1n\log\sum_{|I|=k}\P(E_A(I,J_0)\mid R)\le\max\Big\{\max_j\sup_{r\in[r_j,r_{j+1}],|\tau|\le L}\big[\mathcal B-\alpha I_j\big],\
\sup_{r\notin W_r,\tau}\big[\mathcal B-0.006\,\alpha\big]\Big\}+\varepsilon+o(1).
\]
By Lemma~\ref{lem:jensen} with $\nu=N(0,1)$, $\mathcal B(\alpha,r,\tau)\le g(\alpha,u)$ with $u=\tau/\sqrt{1+\sigma^2}$, so twice the second
term is at most $0.279088$ by part~(ii) of Lemma~\ref{lem:certcond}, and twice the first is at most $2g(\alpha,u)\le\mathcal J(u)\le0.279088$
by part~(iii) when $u\notin(0.709,0.891)$. For the remaining $\tau$, \eqref{eq:weakdual} with $\mu=\mu_R$, $R$ the rectangle of the piece, gives
$\mathcal B(\alpha,r,\tau)-\alpha I_j\le\Psi(\sigma,\tau,c(\sigma)+\mu_R)-\alpha(\mu_R+I_j)$, and part~(iv) bounds twice this by $0.2790879$.
The $B$-factor of \eqref{eq:condfact} is bounded in the same way with $t'$ in place of $t$. By \eqref{eq:condfact}, on $\mathcal E_n$,
\[
\E[N_{n,k}\mid R,C]\le e^{(0.27909+2\varepsilon+o(1))n}.
\]

\emph{Conclusion.} The event $\mathcal E_n$ does not depend on $k$. Markov's inequality given $(R,C)$ on $\mathcal E_n$, the unconditional bound off the window, and a
union bound over the at most $n$ values of $k$ give, for large $n$,
\[
\P\big(N_n>e^{(0.27909+4\varepsilon)n}\big)\le\P(\mathcal E_n^c)+n^2e^{-\varepsilon n}+16n^3e^{-3\varepsilon n}\le e^{-c(\varepsilon)n}.
\]
As $\varepsilon$ is arbitrary, this is the claim.
\end{proof}

\begin{proposition}[Soft version]\label{prop:soft}
Without any numerical input: $s_c<\beta$, and there is $\bar s<\beta$ such that for every $\varepsilon>0$,
$\P(N_n>e^{(\bar s+\varepsilon)n})\le e^{-c(\varepsilon)n}$ for large $n$.
\end{proposition}
\begin{proof}
Let $G(\alpha)=\max_ug(\alpha,u)$. It is continuous on $(0,1)$, with $G(\alpha)\to0$ as $\alpha\to0$ and $G(\alpha)\to-\log2$ as $\alpha\to1$,
and $\beta=2\max G>0$. So $A=\{\alpha:G(\alpha)\ge\beta/4\}$ is a compact subset of $(0,1)$, say of $[a,b]$, and for each
$\alpha\in[a,b]$ there is $L_u$ with $g(\alpha,u)<\beta/4$ for $|u|>L_u$, uniformly in $\alpha\in[a,b]$.

The key point is a strict Jensen inequality. The Gibbs variational principle $\int f\,d\nu-\mathrm{KL}(\nu)\le\log\E e^{f(Z)}$ is
an equality only when $\nu$ has density proportional to $e^f$ with respect to $N(0,1)$; for $\nu=N(0,1)$ this needs $f$
constant. For $\sigma>0$ the function $f_{\tau,\sigma,\lambda}$ is not constant, since $f_{\tau,\sigma,\lambda}(t)\to-\infty$ as $t\to+\infty$. In the
proof of Lemma~\ref{lem:jensen} the infimum over $\lambda'$ is attained at a finite point when $0<\alpha<1$, so taking that
$\lambda'$ gives $\mathcal B(\alpha,r,\tau)<g(\alpha,u)$ for every $\alpha\in(0,1)$, $r\ge1$ and $\tau$, because $\sigma(\alpha,r)>0$. The function $\mathcal B$ is upper
semicontinuous, as an infimum over $\lambda$ of continuous functions of $(\alpha,r,\tau)$.

Fix $r_+>\pi/2$. On the compact set $\mathcal K=\{\alpha\in[a,b],\ 1\le r\le r_+,\ |\tau/\sqrt{1+\sigma^2}|\le L_u\}$ the upper semicontinuous
function $\mathcal B$ attains its maximum, which is therefore strictly below $\max_{\mathcal K}g\le\beta/2$: $\max_{\mathcal K}\mathcal B\le\beta/2-\delta$ for some
$\delta>0$. Bound \eqref{eq:chup} of Lemma~\ref{lem:chernoffr} with small $\eta>0$ and $\theta=-2r_+\eta\,\E|g_1|$ gives
$-\theta^2/(4\eta r_+)-\Lambda=\eta(r_+(\E|g_1|)^2-\E g_1^2)+O(\eta^2)$, which is positive for small $\eta$ because $r_+>\pi/2=\E g_1^2/(\E|g_1|)^2$;
so $\P(r\ge r_+)\le e^{-\varrho k}$ for some $\varrho>0$. Running the proof of Theorem~\ref{thm:B} with the window $[a,b]$ and the two
pieces $r<r_+$ and $r\ge r_+$ in place of the pieces of the certificate, and with $L$ so large that $e(\alpha)<-1$ on $[a,b]$ in
the $\tau$-tail estimate of Appendix~\ref{app:cert} (possible since $\alpha\ge a>0$ there), the conditional exponent of each factor is at most
$\max\{\beta/2-\delta,\ \beta/4,\ \beta/2-a\varrho\}+\varepsilon+o(1)$, and off the window the unconditional bound gives $2G(\alpha)<\beta/2$. This proves the
second claim with $\bar s=\max\{\beta-2\delta,\beta-2a\varrho,\beta/2\}$.

For $s_c<\beta$, suppose $s_c=\beta$. Then there are $(\alpha_m,r_m,\tau_m)$ with $\mathcal B(\alpha_m,r_m,\tau_m)-\alpha_mI(r_m)\to\beta/2$. As
$\mathcal B\le g\le\beta/2$, also $g(\alpha_m,u_m)\to\beta/2$ and $\alpha_mI(r_m)\to0$, so eventually $\alpha_m\in[a,b]$, $|u_m|\le L_u$ and $I(r_m)\to0$. Here
$I(r)=\inf\{\Lambda^*(m_1,m_2):m_1>0,\ m_2=rm_1^2\}$, with $\Lambda^*$ the Legendre transform of $\Lambda$ of Lemma~\ref{lem:chernoffr}, is
the rate function of $r$, by Cram\'er's theorem for $(m_1,m_2)$ \cite[Thm.~2.2.30]{DemboZeitouni} and the contraction principle
\cite[Thm.~4.2.1]{DemboZeitouni}. The map $(m_1,m_2)\mapsto m_2/m_1^2$ is not continuous at $m_1=0$, but this does not matter:
$\P(m_1\le\delta)\le e^{k}\big(\E e^{-|g_1|/\delta}\big)^k\le(e\,\delta\sqrt{2/\pi})^k$ by Markov's inequality for $e^{-km_1/\delta}$ and Mills' ratio, so
$\Lambda^*(m_1,m_2)\ge\log\frac1{m_1}-1$, the level sets
of $\Lambda^*$ (compact, since $\Lambda$ is finite near $0$) lie in some $\{m_1\ge\delta\}$, where the map is continuous, and the
contraction principle applies there. Hence $I$ is a good rate function, and it vanishes only at $\pi/2=\E g_1^2/(\E|g_1|)^2$,
the image of the unique zero of $\Lambda^*$. So $r_m\to\pi/2$. Along a subsequence $(\alpha_m,r_m,\tau_m)\to(\bar\alpha,\pi/2,\bar\tau)$, and upper semicontinuity gives
$\beta/2\le \mathcal B(\bar\alpha,\pi/2,\bar\tau)<g(\bar\alpha,\bar u)\le\beta/2$, a contradiction.
\end{proof}
The certificate of Lemma~\ref{lem:certcond} is needed only for the value $0.27909$ of the constant.

\begin{corollary}[The second moment fails at every support size]\label{cor:everyalpha}
For every fixed $\alpha\in(0,1)$ there is $c(\alpha)>0$ such that, with $k=\lfloor\alpha n\rfloor$,
$\E N_{n,k}^2\ge e^{c(\alpha)n}(\E N_{n,k})^2$ for all large $n$.
\end{corollary}
\begin{proof}
Let $k=\lfloor\alpha n\rfloor$, so $k/n\to\alpha$. By Lemma~\ref{lem:one} and Laplace's method, $\E N_{n,k}=e^{2G(\alpha)n+o(n)}$, using the
continuity of $G$. Run the proof of Proposition~\ref{prop:soft} with the window $[\alpha-\eta,\alpha+\eta]\subset(0,1)$ in place of $[a,b]$,
and with $L_u$ chosen so that $g(\alpha',u)<G(\alpha)-1$ for $|u|>L_u$ and $|\alpha'-\alpha|\le\eta_0$, for a fixed $\eta_0>0$; we take
$\eta\le\eta_0$. Let $\mathcal K_\eta=\{|\alpha'-\alpha|\le\eta,\ 1\le r\le r_+,\ |u|\le L_u\}$. On the compact set $\mathcal K_0$, where
$\alpha'=\alpha$, the strict inequality $\mathcal B<g$ and upper semicontinuity give $\max_{\mathcal K_0}\mathcal B<\max_{\mathcal K_0}g\le G(\alpha)$, so
$\delta:=G(\alpha)-\max_{\mathcal K_0}\mathcal B>0$, and $\delta$ does not depend on $\eta$. The compact sets $\mathcal K_\eta$ decrease to $\mathcal K_0$
as $\eta\downarrow0$ and $\mathcal B$ is upper semicontinuous, so $\limsup_{\eta\downarrow0}\max_{\mathcal K_\eta}\mathcal B\le\max_{\mathcal K_0}\mathcal B=G(\alpha)-\delta$,
and hence $\max_{\mathcal K_\eta}\mathcal B\le G(\alpha)-\delta/2$ for all small $\eta$. The conditional exponent of each factor
is then at most $\max\{G(\alpha)-\delta/2,\ G(\alpha)-1,\ G(\alpha)+\eta'-(\alpha-\eta)\varrho\}+\varepsilon+o(1)$, where $\eta'\to0$ as $\eta\to0$, so for
small $\eta$ and $\varepsilon$ it is at most $G(\alpha)-\delta'$ with $\delta'>0$. This gives $\P(N_{n,k}>e^{(2G(\alpha)-\delta')n})\le e^{-cn}$, with no
condition on the sign of $G(\alpha)$. By the Paley--Zygmund inequality,
$\frac{(\E N_{n,k})^2}{4\,\E N_{n,k}^2}\le\P(N_{n,k}\ge\frac12\E N_{n,k})\le e^{-cn}$ for large $n$.
\end{proof}
So no restriction to a single support size can make the plain second-moment method work. Numerically, the pair lower bound of
Section~\ref{sec:second} at support fraction $\alpha$ exceeds twice the one-support exponent by about $8.9\cdot10^{-3}$ at
$\alpha=0.3275$, $6.6\cdot10^{-5}$ at $\alpha=0.1$ and $7.9\cdot10^{-8}$ at $\alpha=0.02$, roughly like $\alpha^{4.2}$
(\texttt{code/pair\_small\_alpha.py}, floating point).

Numerically $s_c=0.2790861353$ at $\alpha=0.30907$, $r=1.5749$ (just above $\pi/2$, which is why the binding
rectangles of the certificate are thin ones with $r$ just above $\pi/2$, where $I_R\approx2\cdot10^{-5}$) and $\tau=0.9105$. A replica-style derivation (conditioning the replica-symmetric
functional at overlap $q_0=1$; this computation is not among the published programs) gives the same value to ten digits.

\begin{remark}[Heuristic]\label{rem:sanov}
Let $\nu^*$ be the empirical law of qualities at which the maximum in Lemma~\ref{lem:jensen} is attained.
Then $\E N_n$ is carried by games with $\nu_t,\nu_{t'}$ near $\nu^*\neq N(0,1)$, an event of probability
$e^{-2n\,\mathrm{KL}(\nu^*)+o(n)}$, and $\E N_n^2/(\E N_n)^2\ge e^{2n\,\mathrm{KL}(\nu^*)+o(n)}$.
We do not prove this. Proposition~\ref{prop:condlower} gives the matching lower bound only for profiles near $N(0,1)$;
the statement would also need it near $\nu^*$, together with the identification of $\nu^*$ as the maximiser.
Numerically (replica-symmetric evaluation of the annealed saddle) $\nu^*$ has mean $0$, variance $0.936$ and
$\mathrm{KL}(\nu^*\,|\,N(0,1))=0.001265$ per player, so $2\,\mathrm{KL}=0.00253$, close to $\beta-s_c=0.00256$.
Under $\nu^*$ the density ratio to $N(0,1)$ is $0.92$ at $t=-2$, $1.03$ at $0$, $0.88$ at $+2$ and $0.64$ at $+3$:
the games that carry the mean have strategies of more similar quality, with fewer near-dominant strategies. A clear
best strategy eliminates many candidate supports, so such games have far fewer equilibria. At the same saddle a strategy
of quality $t$ lies in the support of an equilibrium with probability $P(t)$, rising from $0.09$ at $t=-2$ to $0.63$ at $t=3$;
weighting by $P$ and by $1-P$ under $\nu^*$, strategies in the support have mean quality $+0.36$ and unused ones $-0.17$
(all numbers in this remark from \texttt{code/tilt\_profile.py}).
\end{remark}

\subsection{A matching lower bound for the conditional mean}

We now show that $s_c$ is exactly the exponential rate of $\E[N_n\mid R,C]$. Throughout, $\gamma=N(0,1)$,
$\nu_n=\frac1n\sum_i\delta_{t_i}$ and $\nu'_n=\frac1n\sum_j\delta_{t'_j}$ are the empirical laws of the qualities, $W_2$ is the
quadratic Wasserstein distance, and $m(\nu)=(\int t^2\,\nu(dt))^{1/2}=W_2(\nu,\delta_0)$. For a probability measure $\nu$ on $\R$ with
$m(\nu)<\infty$ we put
\[
\Psi^\nu_\alpha(\tau,\sigma)=\inf_\lambda\Big[\int f_{\tau,\sigma,\lambda}\,d\nu-\lambda\alpha\Big],
\]
with $f_{\tau,\sigma,\lambda}$ as in Lemma~\ref{lem:jensen}, so that $\Psi^\gamma=\Psi$ is the function of Lemma~\ref{lem:ulln} and
$\mathcal B(\alpha,r,\tau)=-\alpha\log2+\frac\alpha2\log2\pi+\frac\alpha2\log(1+\sigma^2)+\Psi_\alpha(\tau,\sigma)$ with $\sigma=\sigma(\alpha,r)$, as in the
proof of Theorem~\ref{thm:B}. Then $s_1(\alpha;\gamma)=\sup_{r\ge1,\,\tau\in\R}[\mathcal B(\alpha,r,\tau)-\alpha I(r)]$. Write
$S_k(\tau,\sigma)=\sum_{|I|=k}\prod_{i\in I}\varphi(\tau-\sigma t_i)\prod_{i\notin I}\Phi(\tau-\sigma t_i)$ and
\[
\mathcal L_k(t)=K_k\,\E_g\Big[(1+\sigma^2)^{k/2}\int_\R S_k(\tau,\sigma)\,d\tau\Big],\qquad\sigma=\sigma(k/n,r),
\]
with $K_k$, $g$ and $r$ as in Proposition~\ref{prop:C3}.

\begin{lemma}[Determinant given the constraint, lower bound]\label{lem:detlower}
For $k<n$, every $z\ne0$, every $I$ and every $R$, $\Delta(z)\ge\Delta_0(z)$, with $\Delta_0$ as in Lemma~\ref{lem:D2}. Consequently, for every quality
vector $t$,
\begin{equation}\label{eq:sandwich}
\mathcal L_k(t)\le\sum_{|I|=k}\P(E_A(I,J_0)\mid R)\le(1+\epsilon_n)\,\mathcal L_k(t),
\end{equation}
with $1+\epsilon_n$ as in Proposition~\ref{prop:C3}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:D2}, $\Delta(z)/\Delta_0(z)=\E|\det(Y+\mu_Iw^\top)|/\E|\det Y|$, where $Y=[\one,H]$ and $w=(0,w')$. If $w'=0$ there is nothing
to prove. Otherwise let $O$ be an orthogonal $(k-1)\times(k-1)$ matrix with $O^\top w'=|w'|e_1$. Then
$[\one,H+\mu_Iw'^\top]\operatorname{diag}(1,O)=[\one,\tilde H+|w'|\mu_Ie_1^\top]$ with $\tilde H=HO$ again an iid Gaussian matrix, so
$|\det(Y+\mu_Iw^\top)|$ has the law of $|\det[\one,\tilde h_1+|w'|\mu_I,\tilde h_2,\dots,\tilde h_{k-1}]|$. This determinant is linear in its
second column, equal to $\langle\tilde h_1+|w'|\mu_I,\xi\rangle$ for a cofactor vector $\xi$ that depends only on
$\tilde h_2,\dots,\tilde h_{k-1}$ and is therefore independent of $\tilde h_1$. Given $\xi$ it is $N(|w'|\langle\mu_I,\xi\rangle,|\xi|^2)$. For a
symmetric random variable $X$ the function $m\mapsto\E|X+m|$ is convex and even, hence minimal at $m=0$; so
$\E[|\det(Y+\mu_Iw^\top)|\mid\xi]\ge\E[|\langle\tilde h_1,\xi\rangle|\mid\xi]$, and taking expectations,
$\E|\det(Y+\mu_Iw^\top)|\ge\E|\det[\one,\tilde H]|=\E|\det Y|$.

For \eqref{eq:sandwich}: the computation in the proof of Proposition~\ref{prop:C3} shows that the right side of Lemma~\ref{lem:C1}
with $\Delta$ replaced by $\Delta_0$ equals $K_k\E_g[(1+\sigma^2)^{k/2}\int\prod_{i\in I}\varphi(\tau-\sigma t_i)\prod_{i\notin I}\Phi(\tau-\sigma t_i)\,d\tau]$; this uses
$\Delta=\Delta_0$ and not $t_I=0$. The integrands of Lemma~\ref{lem:C1} are nonnegative and $\Delta\ge\Delta_0$, which gives the left
inequality after summing over $I$. The right inequality is Proposition~\ref{prop:C3}.
\end{proof}

\begin{lemma}[The sum over supports]\label{lem:logconc}
Let $a_i,b_i>0$ for $1\le i\le n$, $P(x)=\prod_{i=1}^n(a_i+b_ix)=\sum_{j=0}^nS_jx^j$ and $0\le k\le n$. Then
\[
\frac1{n+1}\inf_{x>0}x^{-k}P(x)\le S_k\le\inf_{x>0}x^{-k}P(x).
\]
In particular, for every quality vector $t$, every $\tau$ and every $\sigma\ge0$,
\begin{equation}\label{eq:Ssandwich}
\Psi^{\nu_n}_{k/n}(\tau,\sigma)-\frac{\log(n+1)}n\le\frac1n\log S_k(\tau,\sigma)\le\Psi^{\nu_n}_{k/n}(\tau,\sigma).
\end{equation}
\end{lemma}
\begin{proof}
The upper bound is $S_kx^k\le P(x)$. For the lower bound we first show that the $S_j$ are log-concave. Let
$s_0,\dots,s_m>0$ satisfy $s_j^2\ge s_{j-1}s_{j+1}$, put $s_{-2}=s_{-1}=s_{m+1}=0$ and $c_j=as_j+bs_{j-1}$ for $0\le j\le m+1$, with $a,b>0$. Then
\[
c_j^2-c_{j-1}c_{j+1}=a^2(s_j^2-s_{j-1}s_{j+1})+b^2(s_{j-1}^2-s_{j-2}s_j)+ab\,(s_js_{j-1}-s_{j-2}s_{j+1}),
\]
and each bracket is nonnegative; for the last, $s_{j+1}/s_j\le s_j/s_{j-1}\le s_{j-1}/s_{j-2}$ when the four terms are positive, and
the subtracted product vanishes otherwise. By induction on $n$, $S_{j+1}/S_j$ is nonincreasing in $j$. For $1\le k\le n-1$ put
$x_0=S_k/S_{k+1}$. For $j\ge k$, $x_0S_{j+1}/S_j\le x_0S_{k+1}/S_k=1$, and for $j\le k$, $x_0S_j/S_{j-1}\ge x_0S_k/S_{k-1}=S_k^2/(S_{k+1}S_{k-1})\ge1$.
So $j\mapsto x_0^jS_j$ is maximal at $j=k$ and $P(x_0)\le(n+1)x_0^kS_k$. For $k=0$ (resp.\ $k=n$), $x^{-k}P(x)$ is increasing
(resp.\ decreasing) with limit $S_k$ at $0$ (resp.\ $\infty$). For \eqref{eq:Ssandwich} take $a_i=\Phi(\tau-\sigma t_i)$, $b_i=\varphi(\tau-\sigma t_i)$
and $x=e^\lambda$, so that $\frac1n\log(x^{-k}P(x))=\int f_{\tau,\sigma,\lambda}\,d\nu_n-\lambda k/n$.
\end{proof}

So the Chernoff bound over $I$ in the proof of Theorem~\ref{thm:B} loses at most a factor $n+1$, for every quality vector; no
local limit theorem is needed at the exponential scale.

\begin{lemma}[Stability in $W_2$]\label{lem:w2}
Let $\nu,\nu'$ be probability measures on $\R$ with finite second moments, $\alpha\in(0,1)$, $\tau\in\R$ and $\sigma\ge0$.
\begin{enumerate}
\item[(i)] $\Psi^\nu_\alpha(\tau,\sigma)$ is finite.
\item[(ii)] $|\Psi^\nu_\alpha(\tau,\sigma)-\Psi^{\nu'}_\alpha(\tau,\sigma)|\le\sigma\big(3+2|\tau|+2\sigma(m(\nu)+m(\nu'))\big)W_2(\nu,\nu')$.
\item[(iii)] $(\alpha,\tau,\sigma)\mapsto\Psi_\alpha(\tau,\sigma)$ is continuous on $(0,1)\times\R\times[0,\infty)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $F(u,\lambda)=\log(\Phi(u)+e^\lambda\varphi(u))$, $v=\tau-\sigma t$ and $h_\nu(\lambda)=\int f_{\tau,\sigma,\lambda}\,d\nu-\lambda\alpha$.
(i) $F(u,\lambda)\le\log(1+e^\lambda)$, $F(u,\lambda)\ge\lambda+\log\varphi(u)$ and $F(u,\lambda)\ge\log\Phi(u)\ge-C(1+u^2)$ (by Mills' ratio for $u<-1$).
So $f_{\tau,\sigma,\lambda}$ is $\nu$-integrable, $h_\nu$ is continuous, $h_\nu(\lambda)\ge\lambda(1-\alpha)+\int\log\varphi(v)\,d\nu$ and
$h_\nu(\lambda)\ge-\lambda\alpha+\int\log\Phi(v)\,d\nu$; hence $h_\nu\to\infty$ at $\pm\infty$ and its infimum is finite.
(ii) By the proof of Lemma~\ref{lem:ulln}, $|\partial_uF(u,\lambda)|\le3+2|u|$ for all $\lambda$. Hence
$|f_{\tau,\sigma,\lambda}(s)-f_{\tau,\sigma,\lambda}(t)|\le\sigma|s-t|\big(3+2|\tau|+2\sigma(|s|+|t|)\big)$. Integrating against an optimal coupling of
$\nu$ and $\nu'$ and using the Cauchy--Schwarz and Minkowski inequalities gives $|h_\nu(\lambda)-h_{\nu'}(\lambda)|$ at most the right side
of (ii), for every $\lambda$; take the infimum over $\lambda$.
(iii) In the same way $|\partial_\tau f|\le3+2|\tau|+2\sigma|t|$ and $|\partial_\sigma f|\le|t|(3+2|\tau|+2\sigma|t|)$, so $h_\gamma$, and hence $\Psi_\alpha$, is
Lipschitz in $(\tau,\sigma)$ on compact sets, uniformly in $\lambda$ and $\alpha$. For fixed $(\tau,\sigma)$, $\alpha\mapsto\Psi_\alpha(\tau,\sigma)$ is a finite
infimum of affine functions on $(0,1)$, hence concave and continuous. Together these give joint continuity.
\end{proof}

\begin{lemma}[The good event]\label{lem:w2conc}
For every $\eta>0$ there is $n_0$ such that $\P(W_2(\nu_n,\gamma)>\eta)\le e^{-n\eta^2/8}$ for $n\ge n_0$.
\end{lemma}
\begin{proof}
Since $W_2(\nu_n(t),\nu_n(t'))\le(\frac1n\sum_i|t_i-t'_i|^2)^{1/2}$, the map $t\mapsto W_2(\nu_n(t),\gamma)$ is $n^{-1/2}$-Lipschitz on $\R^n$, so
Gaussian concentration \cite{Ledoux2001} gives $\P(W_2(\nu_n,\gamma)>\E W_2(\nu_n,\gamma)+x)\le e^{-nx^2/2}$. Almost surely $\nu_n\to\gamma$
weakly and $m(\nu_n)\to1$, so $W_2(\nu_n,\gamma)\to0$ \cite[Thm.~6.9]{Villani2009}; since $W_2(\nu_n,\gamma)^2\le2m(\nu_n)^2+2$ is uniformly
integrable, $\E W_2(\nu_n,\gamma)\to0$. Take $n_0$ with $\E W_2(\nu_n,\gamma)\le\eta/2$ for $n\ge n_0$, and $x=\eta/2$.
\end{proof}

\begin{proposition}[Lower bound for the conditional mean]\label{prop:condlower}
\begin{enumerate}
\item[(i)] For every $\alpha\in(0,1)$ and $\varepsilon>0$ there are $\eta>0$ and $n_0$ such that, for every $n\ge n_0$ and every
quality vector $t\in\R^n$ with $W_2(\nu_n,\gamma)\le\eta$, with $k=\lfloor\alpha n\rfloor$,
\[
\frac1n\log\sum_{|I|=k}\P(E_A(I,J_0)\mid R)\ge s_1(\alpha;\gamma)-\varepsilon.
\]
\item[(ii)] For every $\varepsilon>0$ there are $c>0$ and $n_0$ such that for $n\ge n_0$, with probability at least $1-2e^{-cn}$,
\[
\frac1n\log\E[N_n\mid R,C]\ge s_c-\varepsilon.
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Choose $r_0\ge1$ and $\tau_0$ with $\mathcal B(\alpha,r_0,\tau_0)-\alpha I(r_0)\ge s_1(\alpha;\gamma)-\varepsilon$; in particular $I(r_0)<\infty$. Put
$\sigma_0=\sigma(\alpha,r_0)$. By Lemma~\ref{lem:w2}(iii) and the continuity of $\sigma(\alpha',r)=(\alpha'/(r-\alpha'))^{1/2}$ on
$(0,1)\times[1,\infty)$, there is $\delta\in(0,\frac12\min(\alpha,1-\alpha))$ such that
\begin{equation}\label{eq:boxcont}
\tfrac{\alpha'}2\log\big(1+\sigma(\alpha',r)^2\big)+\Psi_{\alpha'}\big(\tau,\sigma(\alpha',r)\big)\ge\tfrac\alpha2\log(1+\sigma_0^2)+\Psi_\alpha(\tau_0,\sigma_0)-\varepsilon
\end{equation}
whenever $|\alpha'-\alpha|\le\delta$, $r\ge1$, $|r-r_0|<\delta$ and $|\tau-\tau_0|<\delta$. Let $\bar S=((\alpha+\delta)/(1-\alpha-\delta))^{1/2}$, which bounds $\sigma(\alpha',r)$
on this set, $C_1=\bar S(5+2|\tau_0|+6\bar S)$ and $\eta=\min(1,\varepsilon/C_1)$. Let $W_2(\nu_n,\gamma)\le\eta$, so that $m(\nu_n)\le1+\eta\le2$, and let $n$ be so
large that $\alpha_n=k/n$ satisfies $|\alpha_n-\alpha|\le\delta$. For $(r,\tau)$ in the box above and $\sigma=\sigma(\alpha_n,r)$,
\eqref{eq:Ssandwich} and Lemma~\ref{lem:w2}(ii) give $\frac1n\log S_k(\tau,\sigma)\ge\Psi_{\alpha_n}(\tau,\sigma)-\varepsilon-\frac{\log(n+1)}n$. Restricting the
expectation in $\mathcal L_k$ to $\{|r-r_0|<\delta\}$ and the integral to $|\tau-\tau_0|<\delta$, \eqref{eq:sandwich} and \eqref{eq:boxcont} give
\[
\sum_{|I|=k}\P(E_A(I,J_0)\mid R)\ge\mathcal L_k(t)\ge\frac{2\delta K_k}{n+1}\,\P_g(|r-r_0|<\delta)\,
\exp\Big\{n\Big[\tfrac\alpha2\log(1+\sigma_0^2)+\Psi_\alpha(\tau_0,\sigma_0)-2\varepsilon\Big]\Big\}.
\]
The set $\{(m_1,m_2):m_1>0,\ |m_2/m_1^2-r_0|<\delta\}$ is open in $\R^2$, and the log-moment generating function $\Lambda$ of $(|g_1|,g_1^2)$ is finite
near the origin, so Cram\'er's theorem \cite[Cor.~6.1.6]{DemboZeitouni} gives
$\liminf_k\frac1k\log\P_g(|r-r_0|<\delta)\ge-\inf_{a>0}\Lambda^*(a,r_0a^2)=-I(r_0)$. Hence $\P_g(|r-r_0|<\delta)\ge e^{-k(I(r_0)+\varepsilon)}\ge e^{-n(\alpha I(r_0)+\varepsilon)}$
for large $n$. With $\frac1n\log K_k=\alpha_n(\frac12\log2\pi-\log2)+O(\frac{\log n}n)$ we obtain, for $n\ge n_0$ with $n_0$ not depending on $t$,
\[
\frac1n\log\sum_{|I|=k}\P(E_A(I,J_0)\mid R)\ge\mathcal B(\alpha,r_0,\tau_0)-\alpha I(r_0)-4\varepsilon\ge s_1(\alpha;\gamma)-5\varepsilon.
\]
Replacing $\varepsilon$ by $\varepsilon/5$ gives (i).

(ii) Choose $\alpha$ with $2s_1(\alpha;\gamma)\ge s_c-\varepsilon/2$, and let $\eta,n_0$ be given by (i) for $\alpha$ and $\varepsilon/4$. The $B$-factor of
\eqref{eq:condfact} is the $A$-factor of the game with payoff matrix $B^\top$ and qualities $t'$, so (i) applies to it on
$\{W_2(\nu'_n,\gamma)\le\eta\}$. By \eqref{eq:condfact}, $\E[N_n\mid R,C]\ge\E[N_{n,k}\mid R,C]\ge e^{n(s_c-\varepsilon)}$ on
$\{W_2(\nu_n,\gamma)\le\eta\}\cap\{W_2(\nu'_n,\gamma)\le\eta\}$, whose complement has probability at most $2e^{-n\eta^2/8}$ by Lemma~\ref{lem:w2conc}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cond}]
The lower half is Proposition~\ref{prop:condlower}(ii). For the upper half we rerun the proof of Theorem~\ref{thm:B} without the
certificate.

\emph{$s_c>0$.} By concavity of the logarithm, $\log(a+e^\lambda b)\ge(1-\alpha)\log\frac a{1-\alpha}+\alpha\log\frac{e^\lambda b}\alpha$, in which $\lambda$ cancels; so
$\Psi_\alpha(\tau,\sigma)\ge H(\alpha)+(1-\alpha)\E\log\Phi(\tau-\sigma Z)+\alpha\E\log\varphi(\tau-\sigma Z)$. Since $-1<(\log\Phi)''<0$ \cite{Sampford1953}, Taylor's formula
gives $\E\log\Phi(\tau-\sigma Z)\ge\log\Phi(\tau)-\sigma^2/2$, and $\alpha\E\log\varphi(\tau-\sigma Z)+\frac\alpha2\log2\pi=-\frac\alpha2(\tau^2+\sigma^2)$. Hence
$\mathcal B(\alpha,r,\tau)\ge g(\alpha,\tau)-\sigma^2/2$. At $r=\pi/2$, where $I(\pi/2)=0$ because $\Lambda^*$ vanishes at $(\E|g_1|,\E g_1^2)$, and at
$(\alpha^*,s^*)$ of Lemma~\ref{lem:betacert}, this gives $s_c\ge\beta-\alpha^*/(\pi/2-\alpha^*)>0.029$.

\emph{Supports outside a window.} $G(\alpha)=\max_ug(\alpha,u)$ is continuous with $G(0+)=0$ and $G(1-)=-\log2$ (proof of
Proposition~\ref{prop:soft}), so there is $[a,b]\subset(0,1)$ with $2G(\alpha)<s_c$ for $\alpha\notin[a,b]$. For $k/n\notin[a,b]$, Markov's inequality over $(R,C)$
and $\E N_{n,k}\le16n\,e^{2nG(k/n)}$ (proof of Theorem~\ref{thm:B}) give $\P(\E[N_{n,k}\mid R,C]>e^{(s_c+\varepsilon)n})\le16ne^{-\varepsilon n}$.

\emph{Supports in the window.} Fix $\eta\le1/3$ and work on $\{W_2(\nu_n,\gamma)\le\eta\}$, where $\sum_it_i^2\le2n$. By \eqref{eq:sandwich} and
Lemma~\ref{lem:D2}, $\sum_{|I|=k}\P(E_A(I,J_0)\mid R)\le4n(1-b)^{-1/2}\mathcal L_k(t)$ for $an\le k\le bn$. As in the proof of Theorem~\ref{thm:B}, the
part of $\mathcal L_k(t)$ with $|\tau|>L$ is at most $e^{-n}$ once $L$ is large. For $|\tau|\le L$, \eqref{eq:Ssandwich} and Lemma~\ref{lem:w2}(ii)
give $S_k\le e^{n(\Psi_{\alpha_n}(\tau,\sigma)+C_L\eta)}$ with $C_L=\bar S(3+2L+6\bar S)$, $\bar S=(b/(1-b))^{1/2}$. So
\[
\mathcal L_k(t)\le e^{-n}+e^{O(\log n)}\,\E_g\big[e^{n(\phi(\alpha_n,r)+C_L\eta)}\big],\qquad\phi(\alpha,r)=\sup_{|\tau|\le L}\mathcal B(\alpha,r,\tau).
\]
By Lemma~\ref{lem:jensen} with $\nu=\gamma$, $\phi\le G\le\beta/2$. Bound \eqref{eq:chup}, with $\theta=-\varrho^{1/2}$ and with $\frac14$ in place of its parameter $\eta$, together with
$\Phi(-x)\le\varphi(x)/x$, gives $\P(r\ge\varrho)\le(2e^2/(\pi\varrho))^{k/2}$; we fix $\varrho$ with $\frac a2\log\frac{\pi\varrho}{2e^2}\ge\frac\beta2+1$, so that
$r\ge\varrho$ contributes at most $e^{-n(1-C_L\eta)}$ to the expectation. By Lemma~\ref{lem:w2}(iii), $\phi$ is uniformly continuous on $[a,b]\times[1,\varrho]$; cut
$[1,\varrho]$ into closed intervals $F_1,\dots,F_m$ on which $\phi(\alpha,\cdot)$ oscillates by at most $\varepsilon$ for every $\alpha\in[a,b]$. Since $r$ satisfies a large
deviation principle with the good rate function $I$ (proof of Proposition~\ref{prop:soft}), with $M=(\beta/2+1)/a$ there is $k_0$ such that
$\P(r\in F_j)\le e^{-k(\min(\inf_{F_j}I,M)-\varepsilon)}$ for all $j$ and $k\ge k_0$. Let $\xi_j\in F_j$ attain $\inf_{F_j}I$, which exists because $I$ is lower
semicontinuous. The contribution of $F_j$ has exponent at most $\phi(\alpha_n,\xi_j)-\alpha_n\min(I(\xi_j),M)+2\varepsilon+C_L\eta$, which is at most
$s_1(\alpha_n;\gamma)+2\varepsilon+C_L\eta$ if $I(\xi_j)\le M$ and at most $-1+2\varepsilon+C_L\eta$ otherwise. Therefore, uniformly in $an\le k\le bn$,
\[
\tfrac1n\log\sum_{|I|=k}\P(E_A(I,J_0)\mid R)\le\max\{s_1(k/n;\gamma),-1\}+3\varepsilon+C_L\eta+o(1),
\]
and the same holds for the $B$-factor on $\{W_2(\nu'_n,\gamma)\le\eta\}$. Since $2s_1(k/n;\gamma)\le s_c$ and $s_c>0>-2$, \eqref{eq:condfact} gives
$\E[N_{n,k}\mid R,C]\le e^{n(s_c+6\varepsilon+2C_L\eta+o(1))}$.

Taking $\eta$ small, summing over the at most $n+1$ values of $k$ and using Lemma~\ref{lem:w2conc}, we get
$\frac1n\log\E[N_n\mid R,C]\le s_c+7\varepsilon$ outside an event of probability at most $2e^{-n\eta^2/8}+16n^2e^{-\varepsilon n}$.
\end{proof}

\begin{remark}
The proof of Proposition~\ref{prop:condlower}(i) uses only Lemma~\ref{lem:w2}, so it holds with $\gamma$ replaced by any $\nu$ with
$m(\nu)<\infty$ (Lemma~\ref{lem:w2}(iii) holds for $\Psi^\nu$ with the same proof, and the constant $C_1$ uses $m(\nu)+1$ in
place of $2$): if $W_2(\nu_n,\nu)\to0$ then $\liminf_n\frac1n\log\sum_{|I|=\lfloor\alpha n\rfloor}\P(E_A(I,J_0)\mid R)\ge s_1(\alpha;\nu)$. Numerically the
maximum of $2[\mathcal B-\alpha I(r)]$ is $0.2790861353$, attained near $(\alpha,r,\tau)=(0.309068,1.574886,0.910534)$, and at $r=\pi/2$, where only the law
of large numbers for $r$ is needed, $2\sup_{\alpha,\tau}\mathcal B(\alpha,\pi/2,\tau)=0.2790788$.
\end{remark}

\begin{remark}[A certified lower bound for $s_c$]\label{rem:sclower}
For every $\alpha$, $r>\alpha$ and $\tau$, $s_c\ge2[\mathcal B(\alpha,r,\tau)-\alpha I(r)]$. The function $h(\lambda)$ whose infimum enters
$\mathcal B$ is convex, so if $h'(\lambda_a)<0<h'(\lambda_b)$ then $\inf h\ge\min\{h(\lambda_a),h(\lambda_b),h(\lambda_a)+h'(\lambda_a)(\lambda_b-\lambda_a)\}$;
and $I(r)\le\theta m_1+\eta m_2-\Lambda(\theta,\eta)$ whenever $(m_1,m_2)=\nabla\Lambda(\theta,\eta)$ and $r=m_2/m_1^2$, by the equality case of the
Fenchel--Young inequality. Evaluating these bounds in ball arithmetic (\texttt{code/sc\_lower.py}) at $r=\pi/2$, where $I(\pi/2)=0$, gives
$s_c\ge0.27907870$, and at $r=1.5748856$, where $I(r)\le1.19\cdot10^{-5}$, gives $s_c\ge0.27908613$. With Lemma~\ref{lem:certcond},
$0.27908613\le s_c\le0.279088$. A separately written program for the point $r=\pi/2$ (\texttt{code/sc\_cert.py}), which bounds
the infimum over $\lambda$ through a lower bound on $h''$ near a trial point instead of a sign change of $h'$, gives
$s_c\ge0.27907877$. The bound $s_c\ge0.27908613$ used above is the one of \texttt{code/sc\_lower.py}.
\end{remark}

\section{Replica prediction and numerics}\label{sec:replica}
The replica-symmetric computation at $m$ replicas, in the formulation of \cite{Berg1999}, gives
$\frac1n\log\E N_n^m\approx L(m)$ with $L(1)=\beta$ and $L(2)=0.5715780083$, the exponent of Theorem~\ref{thm:A}.
The resulting prediction of the typical rate is $\lim_{m\to0}L(m)/m=0.2772491158$, at support fraction $0.3035$
(\texttt{code/rs\_quenched.py}); the replicon eigenvalue is
$0.5758<1$, so, numerically, the replica-symmetric solution is locally stable (\texttt{code/at\_stability.py}). The function
$L(m)/m$ is almost linear on $(0,3)$: \texttt{code/rs\_general\_m.py} prints $L(m)/m$ for $m$ between $10^{-6}$ and $3$, and
writing $L(m)/m\approx\beta^*+\frac v2m$, the slope between $m=10^{-6}$ and $m=0.25$ gives $v\approx0.0090$, while the secants
to $m=1$ (where $L(1)=\beta$) and to $m=2$ give $v\approx0.0088$ and $0.0085$.
Under a cumulant expansion of $\log\E N_n^m$, which we do not claim, this would correspond to $\operatorname{Var}\log N_n\approx vn$.

\begin{table}[h]\centering
\begin{tabular}{lll}\toprule
quantity & value & status\\\midrule
$\beta$ (mean) & 0.2816443825 & formula and $0.281644$ \cite{McLennanBerg2005};\\
 & & further digits and bounds ours\\
$s_c$ (conditional on qualities) & 0.2790861353 & numerical; $[0.27908613,0.279088]$ certified\\
$\beta^*$ replica-symmetric & 0.2772491158 & heuristic\\
$\liminf\frac1n\log\E N_n^2-2\beta$ & $\ge0.0082892$ & Theorem~\ref{thm:A}; RS value $0.0082892433$\\\bottomrule
\end{tabular}
\caption{Rates per strategy.}
\end{table}

Exact enumeration of all equilibria for $n\le18$ ($2\,000$--$100\,000$ games per $n$, Appendix~\ref{app:num})
reproduces $\E N_n$ from Lemma~\ref{lem:one} within sampling error. Exact enumeration at $n=18$ (100 games) was already used
by Berg and Weigt \cite{BergWeigt1999} and by Berg \cite{Berg1999}, who also plotted the finite-$n$ values at $\kappa=0$ against $1/n$ next to his
replica value (inset of his Fig.~2). For $5\le n\le18$ the ratio $\E N_n^2/(\E N_n)^2$ is about
$1.33$--$1.45$, and the factor $e^{0.0083n}$ of Theorem~\ref{thm:A} is not yet visible; the gap between
$\frac1n\log\E N_n$ and $\frac1n\E\log N_n$ is dominated by $O(\log n/n)$ terms. In the samples, games whose qualities are
more spread out have fewer equilibria: regressing $\log N_n$ on $\sum_i(t_i-\bar t)^2+\sum_j(t'_j-\bar t')^2$ gives a slope between $-0.040$ and
$-0.033$, with standard error at most $0.0016$, at every $n$ from $4$ to $18$, as the mechanism predicts.

\section{Equilibria with a fixed support size}\label{sec:fixedd}

Fix $d\ge2$ and let $Z_d=N_{n,d}$ be the number of equilibria whose supports have size $d\times d$. In this section
$\bar n=n-d$, $\mathsf y=\sqrt{2\log\bar n}$, $x_-=\max(-x,0)$, and $C,c$ denote positive constants that depend only on $d$
and may change from line to line. All statements are for $n$ large enough.

\begin{theorem}[Fixed support size]\label{thm:C}
Fix $d\ge2$. As $n\to\infty$,
(a) $\E Z_d=(1+o(1))\,(\pi\log n)^{d-1}/d$, and (b) $\E Z_d^2=(1+o(1))(\E Z_d)^2$.
Hence $\operatorname{Var}Z_d=o((\E Z_d)^2)$, and $Z_d/\E Z_d\to1$ in probability.
\end{theorem}

\begin{corollary}\label{cor:polylog}
For every fixed $d\ge2$ and $\varepsilon>0$, $\P\big(N_n\ge(1-\varepsilon)(\pi\log n)^{d-1}/d\big)\to1$. Consequently
$N_n/(\log n)^K\to\infty$ in probability for every $K>0$.
\end{corollary}

\begin{proof}
Since $N_n\ge Z_d$, the first claim follows from Theorem~\ref{thm:C}: by (a), (b) and Chebyshev's inequality,
$\P(Z_d<(1-\varepsilon)(\pi\log n)^{d-1}/d)\le\P(Z_d<(1-\varepsilon/2)\E Z_d)\to0$. Given $K>0$, take
$d=\lceil K\rceil+2$. Then $\frac12(\pi\log n)^{d-1}/d\ge(\log n)^{K+1/2}$ for large $n$, so $N_n/(\log n)^K\ge(\log n)^{1/2}$ with
probability tending to $1$.
\end{proof}

\begin{remark}\label{rem:fixedd}
(1) For $d=1$ the conclusion fails: $Z_1$ is the number of pure equilibria, $\E Z_1=1$, and $Z_1$ converges to a
Poisson law \cite{Powers1990,RinottScarsini2000}. (2) For fixed $d$, part (b) follows from the work of
B\'ar\'any, Vempala and Vetta \cite{BaranyVempalaVetta2007}. Their Lemma~8 (Lemma~7 of the conference version
\cite{BaranyVempalaVettaFOCS}) bounds, for fixed $d$ and Gaussian or uniform payoffs, the sum $\Delta$ of the probabilities of pairs of distinct $d\times d$ support pairs that share a row or a column by a
constant depending on $d$, times $(\E Z_d)^2$, times $1/n+1/(N_1^+)^2$, where $N_1^+\to\infty$; their inequality~(1) (inequality~(2) of the conference version) is
$\P(Z_d=0)\le\operatorname{Var}Z_d/(\E Z_d)^2\le(\E Z_d+\Delta)/(\E Z_d)^2$. Since pairs that share no row and no column are
independent, this gives $\operatorname{Var}Z_d=o((\E Z_d)^2)$, although they state only the consequence $\P(Z_d=0)\to0$ (for
$d=2$, and more generally for supports of size at most $d$); Leroux and Rademacher \cite{LerouxRademacher2025} describe this part
of their work as concentration bounds for the number of equilibria. With Remark~\ref{rem:polytope}, both parts of
Theorem~\ref{thm:C} are therefore known for fixed $d$. The proof below is independent of theirs and self-contained: it uses only
Lemma~\ref{lem:one} and Proposition~\ref{prop:pair}, and its estimates extend to growing $d$ in Section~\ref{sec:growingd}.
(3) The convergence in (a) is slow. Evaluating \eqref{eq:fdpd} below by numerical quadrature (\texttt{code/fixed\_d\_mean.py};
not certified), $\E Z_2/(\frac\pi2\log n)$ is $0.68$ at $n=10^2$, $0.81$ at $n=10^4$ and $0.88$ at $n=10^8$, and
$\E Z_3/(\frac13(\pi\log n)^2)$ is $0.35$, $0.57$ and $0.74$. The term $(a,b)=(d,d)$ of \eqref{eq:fddecomp} below equals
$1/\E Z_d$, so for $d=2$ the relative variance $\operatorname{Var}Z_2/(\E Z_2)^2$ tends to $0$ no faster than $1/\log n$.
\end{remark}

\subsection{Laplace bounds}
For real $\ell>1$ and $\vartheta>0$ put $\mathsf y_\ell=\sqrt{2\log\ell}$,
$\mathcal Z_\vartheta(\ell)=\int_\R\varphi(t)^\vartheta\Phi(t)^\ell\,dt$ and $\mathcal P_\vartheta(\ell)=\sup_t\varphi(t)^\vartheta\Phi(t)^\ell$.

\begin{lemma}[Laplace bounds]\label{lem:laplace}
There is $\ell_0=\ell_0(d)$ such that for $\ell\ge\ell_0$, all $\vartheta\in[1,d]$ and all integers $0\le j\le d$:
\begin{enumerate}
\item[(i)] $\int(1+t^2)^j\varphi(t)^\vartheta\Phi(t)^\ell\,dt\le C\mathsf y_\ell^{2j+\vartheta-1}\ell^{-\vartheta}$;
\item[(ii)] $\mathcal Z_\vartheta(\ell)\ge c\mathsf y_\ell^{\vartheta-1}\ell^{-\vartheta}$ and $c(\mathsf y_\ell/\ell)^\vartheta\le\mathcal P_\vartheta(\ell)\le C(\mathsf y_\ell/\ell)^\vartheta$; in
particular $\mathcal Z_\vartheta(\ell)\le C\mathcal P_\vartheta(\ell)/\mathsf y_\ell$;
\item[(iii)] $\mathcal Z_d(\ell)=(1+o(1))\,\Gamma(d)\,\mathsf y_\ell^{d-1}\ell^{-d}$ as $\ell\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
On $\{t\le1\}$ the integrands are at most $(1+t^2)^j\varphi(t)^\vartheta\Phi(1)^\ell$, so this region contributes $O(e^{-c\ell})$, which is
negligible in every claim. On $\{t>1\}$ substitute $s=\ell\,\bar\Phi(t)$, $\bar\Phi=1-\Phi$, so that $ds=-\ell\varphi(t)\,dt$ and
$\Phi(t)^\ell=(1-s/\ell)^\ell\le e^{-s}$. The Mills bounds $t\varphi(t)/(1+t^2)\le\bar\Phi(t)\le\varphi(t)/t$
give, for $t>1$,
\begin{equation}\label{eq:fdmills}
ts/\ell\le\varphi(t)\le2ts/\ell,\qquad t^2\le2\log(\ell/s)\le\mathsf y_\ell^2\,(1+\log_+(1/s)),
\end{equation}
the second because $s/\ell=\bar\Phi(t)\le\varphi(t)<e^{-t^2/2}$. (i) Since $\vartheta\ge1$ and $1+t^2\le2t^2$,
\[
\int_{t>1}(1+t^2)^j\varphi^\vartheta\Phi^\ell\,dt=\frac1\ell\int(1+t^2)^j\varphi^{\vartheta-1}(1-s/\ell)^\ell\,ds
\le\frac{2^{j+\vartheta}}{\ell^\vartheta}\int_0^\infty t^{2j+\vartheta-1}s^{\vartheta-1}e^{-s}\,ds\le\frac{C\mathsf y_\ell^{2j+\vartheta-1}}{\ell^\vartheta},
\]
because $\int_0^\infty(1+\log_+(1/s))^{2d}\max(1,s^{d})e^{-s}\,ds<\infty$. (ii) For $s\in[1,2]$, \eqref{eq:fdmills} gives
$t\le\mathsf y_\ell$ and $\varphi(t)\le4\mathsf y_\ell/\ell$, hence $t^2\ge2\log\ell-2\log(4\sqrt{2\pi}\mathsf y_\ell)\ge\mathsf y_\ell^2/4$; so
$\varphi(t)\ge\mathsf y_\ell/(2\ell)$, and $(1-s/\ell)^\ell\ge e^{-3}$. Integrating over $s\in[1,2]$ gives the lower bound on
$\mathcal Z_\vartheta$, and the point $s=1$ gives the lower bound on $\mathcal P_\vartheta$. For the upper bound, on $\{t>1\}$,
$\varphi^\vartheta\Phi^\ell\le(2ts/\ell)^\vartheta e^{-s}\le(2\mathsf y_\ell/\ell)^\vartheta\sup_{s>0}s^\vartheta(1+\log_+(1/s))^{\vartheta/2}e^{-s}$. With (i) at $j=0$ this gives
$\mathcal Z_\vartheta\le C\mathcal P_\vartheta/\mathsf y_\ell$. (iii) We have
$\ell^d\mathsf y_\ell^{1-d}\int_{t>1}\varphi^d\Phi^\ell\,dt=\int_0^{\ell\bar\Phi(1)}(\ell\varphi(t)/\mathsf y_\ell)^{d-1}(1-s/\ell)^\ell\,ds$.
For fixed $s$, as $\ell\to\infty$, $t=t(s)\to\infty$ and $t/\mathsf y_\ell\to1$ (by \eqref{eq:fdmills} and the lower Mills bound), and
$\ell\varphi(t)/(ts)=\varphi(t)/(t\bar\Phi(t))\to1$, so the integrand tends to $s^{d-1}e^{-s}$. By \eqref{eq:fdmills} it is at most
$2^{d-1}s^{d-1}(1+\log_+(1/s))^{(d-1)/2}e^{-s}$, which is integrable, and dominated convergence gives the limit $\Gamma(d)$.
\end{proof}

\subsection{The first moment}
By Lemma~\ref{lem:one} with $k=d$, and since the $N(0,1/d)$ density is $\sqrt d\,(2\pi)^{(d-1)/2}\varphi(t)^d$,
\begin{equation}\label{eq:fdpd}
p_d=2^{1-d}\E\big[\Phi(T)^{\bar n}\big]=2^{1-d}\sqrt d\,(2\pi)^{(d-1)/2}\,\mathcal Z_d(\bar n),\qquad \E Z_d=\tbinom nd^2p_d^2 .
\end{equation}
By Lemma~\ref{lem:laplace}(iii), $\binom nd=(1+o(1))n^d/d!$, $\bar n/n\to1$ and $\mathsf y^2=2\log\bar n=(1+o(1))2\log n$,
\[
\E Z_d=(1+o(1))\frac{n^{2d}}{d!^2}\,4^{1-d}d\,(2\pi)^{d-1}\Gamma(d)^2\frac{\mathsf y^{2d-2}}{\bar n^{2d}}
=(1+o(1))\frac{(\pi\mathsf y^2/2)^{d-1}}d=(1+o(1))\frac{(\pi\log n)^{d-1}}d .
\]
This proves part (a).

\subsection{The second moment: reduction}
Let $\varpi(a)=\binom da\binom{n-d}{d-a}/\binom nd$, so that $\sum_a\varpi(a)=1$, $\varpi(0)\to1$ and $\varpi(a)\le Cn^{-a}$. An ordered pair of
$d\times d$ support pairs with row overlap $a$ and column overlap $b$ is chosen in $\binom nd^4\varpi(a)\varpi(b)$ ways, and by the pair
formula of Section~\ref{sec:second} each such pair carries two equilibria with probability $q(a,b)q(b,a)$. With
$\mathcal Q(a,b)=q(a,b)/p_d^2$,
\begin{equation}\label{eq:fddecomp}
\frac{\E Z_d^2}{(\E Z_d)^2}=\sum_{a,b=0}^d\varpi(a)\varpi(b)\,\mathcal Q(a,b)\,\mathcal Q(b,a).
\end{equation}
Two terms are explicit. If $b=0$, the column sets are disjoint, and by Lemma~\ref{lem:fact} the two $A$-events are functions of
disjoint sets of columns of $A$, hence independent: $\mathcal Q(a,0)=1$ for every $a$. In particular the term $(0,0)$ is
$\varpi(0)^2\to1$. If $(a,b)=(d,d)$ the two support pairs coincide, $q(d,d)=p_d$, and the term is
$\varpi(d)^2/p_d^2=1/\E Z_d\to0$ by (a). So part (b) follows once we show that
\begin{equation}\label{eq:fdgoal}
\varpi(a)\varpi(b)\,\mathcal Q(a,b)\,\mathcal Q(b,a)\to0\qquad\text{for every }(a,b)\notin\{(0,0),(d,d)\}.
\end{equation}
For $a\ge1$ the terms $(a,0)$ and $(0,a)$ both equal $\varpi(a)\varpi(0)\mathcal Q(0,a)\le Cn^{-a}\mathcal Q(0,a)$, so for them
\eqref{eq:fdgoal} follows from Lemma~\ref{lem:ratio}(i) below. It remains to treat $a,b\ge1$.

\emph{The integrand.} For $(a,b)\ne(d,d)$ the support pairs are distinct, so Proposition~\ref{prop:pair} applies with $k=d$
(see the paragraph before it). Divide it by $p_d^2$ from \eqref{eq:fdpd}. Then $\mathcal Q(a,b)=\E^\star[\widehat{\mathcal W}\mathcal R]$, where under
$\E^\star$ the vectors $u_1,u_2$ are independent and uniform on $S^{d-1}_+$, the variables $T_1,T_2$ are iid with density
$\varphi(t)^d\Phi(t)^{\bar n}/\mathcal Z_d(\bar n)$ and independent of $u$, and $\widehat{\mathcal W}=\mathcal W/(\Phi(T_1)\Phi(T_2))^{\bar n}$. Put
$\bar\rho=\sqrt{1-\rho^2}$, $\hat t_1=(T_2-\rho T_1)/\bar\rho$ and $\hat t_2=(T_1-\rho T_2)/\bar\rho$, the arguments of the two middle factors
of $\mathcal W$. Then
\[
\widehat{\mathcal W}=L^a\Big(\frac{\Phi(\hat t_1)}{\Phi(T_2)}\Big)^{d-a}\Big(\frac{\Phi(\hat t_2)}{\Phi(T_1)}\Big)^{d-a}
\Big(\frac{\Phi_2(T_1,T_2;\rho)}{\Phi(T_1)\Phi(T_2)}\Big)^{n-2d+a}.
\]
Writing out the bivariate density gives two expressions for $L$:
\begin{equation}\label{eq:fdLid}
L=\frac{\varphi(\hat t_1)}{\bar\rho\,\varphi(T_2)}=\frac{\varphi(\hat t_2)}{\bar\rho\,\varphi(T_1)},\qquad
L=\frac1{\bar\rho}\exp\Big(-\frac{\rho(T_1-T_2)^2}{2\bar\rho^2}\Big)\exp\Big(\frac{\rho(T_1^2+T_2^2)}{2(1+\rho)}\Big).
\end{equation}
The linear map $(T_1,T_2)\mapsto(\hat t_1,\hat t_2)$ has determinant $-1$, and for fixed $T_1$, $dT_2=\bar\rho\,d\hat t_1$.

\begin{lemma}[Determinant factor, upper bound]\label{lem:detup}
For $\rho<1$ and $T\in(\R\setminus\{0\})^2$,
$\mathcal R(u,T)\le C(1+\hat t_1^2+\hat t_2^2)^a\,(1+(\hat t_1)_-^2)^{(d-a)/2}(1+(\hat t_2)_-^2)^{(d-a)/2}$.
\end{lemma}

\begin{proof}
Let $e=(\tilde u_2-\rho\tilde u_1)/\bar\rho$ and $f=(\tilde u_1-\rho\tilde u_2)/\bar\rho$, unit vectors in $\R^J$ with $e\perp\tilde u_1$ and
$f\perp\tilde u_2$, and let $\Pi$ be the orthogonal projection onto $\operatorname{span}(\tilde u_1,\tilde u_2)^\perp$. Under $\mathcal C(u,T)$ the
rows are independent, and since the constraints on row $i$ involve only $(a_i\cdot\tilde u_1,a_i\cdot\tilde u_2)$, $\Pi a_i$ is a standard
Gaussian vector in a space of dimension $|J|-2\le2d$. For $i\in I_1$ we have $a_i=T_1\tilde u_1+(a_i\cdot e)e+\Pi a_i$ and
$a_i\cdot\tilde u_2=\rho T_1+\bar\rho\,(a_i\cdot e)$. Hence $a_i\cdot e=\hat t_1$ for $i\in I_1\cap I_2$, while for $i\in I_1\setminus I_2$,
$a_i\cdot e$ is a standard normal variable conditioned to be below $\hat t_1$. In the same way $a_i=T_2\tilde u_2+(a_i\cdot f)f+\Pi a_i$
for $i\in I_2$, with $a_i\cdot f=\hat t_2$ on $I_1\cap I_2$.

By \eqref{eq:polar}, $M_1u_1=T_1\one$. In an orthonormal basis $(u_1,q_2,\dots,q_d)$ of $\R^{J_1}$ this gives
$|\det M_1|=|T_1|\,|\det[\one,(A_{iJ_1}\cdot q_j)_{i,j}]|$, and row $i$ of the last matrix has norm
$(1+|P_1A_{iJ_1}|^2)^{1/2}$, with $P_1$ the projection onto $u_1^\perp$ in $\R^{J_1}$. Since $A_{iJ_1}-T_1u_1$ is the restriction to $J_1$ of
$(a_i\cdot e)e+\Pi a_i$, we get $|P_1A_{iJ_1}|\le|a_i\cdot e|+|\Pi a_i|$. Hadamard's inequality gives
$V_1\le d^{-1/2}\prod_{i\in I_1}(1+(|a_i\cdot e|+|\Pi a_i|)^2)^{1/2}$, and likewise
$V_2\le d^{-1/2}\prod_{i\in I_2}(1+(|a_i\cdot f|+|\Pi a_i|)^2)^{1/2}$. The product of these two bounds is a product of functions of single
rows, so $\E_{\mathcal C}[V_1V_2]$ is at most the product of the row expectations. For $i\in I_1\cap I_2$, using
$(1+(x+z)^2)^{1/2}(1+(y+z)^2)^{1/2}\le1+x^2+y^2+2z^2$, the row expectation is at most $1+\hat t_1^2+\hat t_2^2+4d$. For
$i\in I_1\setminus I_2$, Jensen's inequality bounds it by $(1+2\E[w^2\mid w<\hat t_1]+4d)^{1/2}$, $w\sim N(0,1)$, and
$\E[w^2\mid w<x]=1-x\varphi(x)/\Phi(x)\le2+x_-^2$ by the Mills bound $\varphi(y)/\bar\Phi(y)\le y+1/y$ ($y>0$). The rows of
$I_2\setminus I_1$ are handled in the same way with $\hat t_2$. Dividing by $c_{d-1}^2$ proves the lemma.
\end{proof}

Since $\Phi(x)(1+x_-^2)^{1/2}\le C$, $\Phi_2(T_1,T_2;\rho)\le\Phi(T_1\wedge T_2)$ and $n-2d+a\le\bar n$, Lemma~\ref{lem:detup} gives
$\widehat{\mathcal W}\mathcal R\le CL^a(1+\hat t_1^2+\hat t_2^2)^a(\Phi(T_1)\Phi(T_2))^{-d}\Phi(T_1\vee T_2)^{-\bar n}$. Multiplied by the density of
$(T_1,T_2)$, the $\Phi$-factors become $\Phi(T_1\wedge T_2)^{\bar n-d}\Phi(T_1\vee T_2)^{-d}\le\Phi(T_1\wedge T_2)^{\bar n-2d}\le(\Phi(T_1)\Phi(T_2))^{\hat n}$,
with $\hat n=(\bar n-2d)/2$. Hence, for every $u$,
\begin{equation}\label{eq:fdcond}
\E^\star[\widehat{\mathcal W}\mathcal R\mid u]\le\frac C{\mathcal Z_d(\bar n)^2}\iint\varphi(t_1)^d\varphi(t_2)^d\big(\Phi(t_1)\Phi(t_2)\big)^{\hat n}
L^a(1+\hat t_1^2+\hat t_2^2)^a\,dt_1\,dt_2 .
\end{equation}
Since $\hat n/n\to\frac12$ and $\mathsf y_{\hat n}/\mathsf y\to1$, Lemma~\ref{lem:laplace} gives $\mathcal Z_d(\bar n)^{-1}\le C\mathsf y^{1-d}n^d$,
$\mathcal P_\vartheta(\hat n)\le C(\mathsf y/n)^\vartheta$ and $\mathcal Z_\vartheta(\hat n)\le C\mathcal P_\vartheta(\hat n)/\mathsf y$ for $\vartheta\in[1,d]$.

\begin{lemma}[Overlaps near $1$]\label{lem:rhotail}
Let $b\ge1$. Then $\P(1-\rho\le x)\le Cx^{(2d-b-1)/2}$ for $x>0$, so $\E[(1-\rho)^{-p}]<\infty$ for $p<(2d-b-1)/2$.
\end{lemma}

\begin{proof}
Since $\tilde u_1,\tilde u_2$ are unit vectors, $1-\rho=\frac12|\tilde u_1-\tilde u_2|^2$. It suffices to take $x\le\frac14$. If $1-\rho\le x$, then (1) the restriction of
$u_1$ to the $d-b$ coordinates of $J_1\setminus J_2$ has norm at most $\sqrt{2x}$, and (2) $u_2$ lies within $\sqrt{2x}$ of the vector
of $\R^{J_2}$ that equals $u_1$ on $J_1\cap J_2$ and $0$ on $J_2\setminus J_1$. If $b<d$, the projection of the uniform law on
$S^{d-1}$ to $d-b\le d-1$ coordinates has density proportional to $(1-|y|^2)^{(b-2)/2}$, which is bounded for $|y|\le2^{-1/2}$, so
(1) has probability at most $Cx^{(d-b)/2}$; if $b=d$, (1) is empty. Given $u_1$, (2) confines $u_2$ to a cap of radius
at most $2\sqrt{2x}$, of probability at most $Cx^{(d-1)/2}$. Multiplying gives the bound, and the moment bound follows by
integrating the tail.
\end{proof}

\begin{lemma}[Bounds on $\mathcal Q$]\label{lem:ratio}
(i) $\mathcal Q(0,b)\le C$ for $1\le b\le d$. (ii) Let $a,b\ge1$, $(a,b)\ne(d,d)$ and $0<\varepsilon\le\frac12$. Then
$\E^\star[\bar\rho^{\,1-a}]<\infty$ and
\[
\mathcal Q(a,b)\le Cn^a\Big[\mathsf y^{1-a}\,\E^\star\big[\bar\rho^{\,1-a};\rho>1-\varepsilon\big]+\varepsilon^{-3a/2}\mathsf y^{4a}n^{-a\varepsilon/2}\Big].
\]
\end{lemma}

\begin{proof}
(i) With $a=0$ the right side of \eqref{eq:fdcond} is $C\mathcal Z_d(\hat n)^2/\mathcal Z_d(\bar n)^2\le C$ by Lemma~\ref{lem:laplace}.

(ii) \emph{Region $\rho>1-\varepsilon$.} By the first identity in \eqref{eq:fdLid},
$L^a=\bar\rho^{-a}[\varphi(\hat t_1)\varphi(\hat t_2)]^{a/2}(\varphi(t_1)\varphi(t_2))^{-a/2}$, and
$(1+x^2+y^2)^a(\varphi(x)\varphi(y))^{a/2}\le C\varphi(x)^{a/4}$. With $\vartheta=d-a/2\in[1,d]$, the integrand in \eqref{eq:fdcond} is therefore at most
$C\bar\rho^{-a}\varphi(\hat t_1)^{a/4}\prod_{s=1,2}\varphi(t_s)^\vartheta\Phi(t_s)^{\hat n}$. Bound the factor $s=2$ by $\mathcal P_\vartheta(\hat n)$ and
integrate first in $t_2$, using $dt_2=\bar\rho\,d\hat t_1$; then integrate in $t_1$. The double integral is at most
$C\bar\rho\,\mathcal P_\vartheta(\hat n)\mathcal Z_\vartheta(\hat n)\le C\bar\rho\,\mathcal P_\vartheta(\hat n)^2/\mathsf y$, so
\[
\E^\star[\widehat{\mathcal W}\mathcal R\mid u]\le C\bar\rho^{\,1-a}\mathsf y^{-1}\cdot\mathsf y^{2-2d}n^{2d}\cdot(\mathsf y/n)^{2d-a}=Cn^a\mathsf y^{1-a}\bar\rho^{\,1-a}.
\]
Integrating over $\{\rho>1-\varepsilon\}$ gives the first term. Moreover $\bar\rho^{\,1-a}\le(1-\rho)^{-(a-1)/2}$, and $(a-1)/2<(2d-b-1)/2$
because $a+b<2d$, so $\E^\star[\bar\rho^{\,1-a}]<\infty$ by Lemma~\ref{lem:rhotail}.

\emph{Region $\rho\le1-\varepsilon$.} Drop the first exponential in the second identity of \eqref{eq:fdLid}. With
$\upsilon=a\rho/(1+\rho)\in[0,a/2)$ this gives $L^a\le C\bar\rho^{-a}(\varphi(t_1)\varphi(t_2))^{-\upsilon}$. Also
$1+\hat t_1^2+\hat t_2^2\le4\bar\rho^{-2}(1+t_1^2)(1+t_2^2)$. So the integrand in \eqref{eq:fdcond} is at most
$C\bar\rho^{-3a}\prod_{s=1,2}(1+t_s^2)^a\varphi(t_s)^{d-\upsilon}\Phi(t_s)^{\hat n}$, and Lemma~\ref{lem:laplace}(i) with $\vartheta=d-\upsilon\in(d/2,d]$ gives
\[
\E^\star[\widehat{\mathcal W}\mathcal R\mid u]\le C\bar\rho^{-3a}\mathsf y^{2-2d}n^{2d}\big(\mathsf y^{2a+d-\upsilon-1}n^{-(d-\upsilon)}\big)^2\le C\bar\rho^{-3a}\mathsf y^{4a}n^{2\upsilon}.
\]
On $\{\rho\le1-\varepsilon\}$ we have $\bar\rho^2\ge1-\rho\ge\varepsilon$ and $2\upsilon\le2a(1-\varepsilon)/(2-\varepsilon)\le a-a\varepsilon/2$, which gives the second
term.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Part (a) was proved above. For (b) it remains to prove \eqref{eq:fdgoal} for $a,b\ge1$, $(a,b)\ne(d,d)$. Lemma~\ref{lem:ratio}(ii)
applies to $(a,b)$ and to $(b,a)$; write $\rho'$ for the overlap $\rho$ of the pair $(b,a)$. Since $\varpi(a)\varpi(b)\le Cn^{-a-b}$ and
$\mathsf y^{1-a},\mathsf y^{1-b}\le1$,
\begin{multline*}
\varpi(a)\varpi(b)\mathcal Q(a,b)\mathcal Q(b,a)\le C\Big[\E^\star\big[\bar\rho^{\,1-a};\rho>1-\varepsilon\big]+\frac{\mathsf y^{4a}}{\varepsilon^{3a/2}n^{a\varepsilon/2}}\Big]\\
\times\Big[\E^\star\big[(1-\rho'^2)^{(1-b)/2};\rho'>1-\varepsilon\big]+\frac{\mathsf y^{4b}}{\varepsilon^{3b/2}n^{b\varepsilon/2}}\Big].
\end{multline*}
Take $\varepsilon=\varepsilon_n=(\log\log n)^2/\log n$. The two expectations tend to $0$ by dominated convergence, since $\rho,\rho'<1$
almost surely and both moments are finite by Lemma~\ref{lem:ratio}(ii). The other two terms are
$\exp(-a(\log\log n)^2/2+O(\log\log n))\to0$ and the same with $b$. This proves \eqref{eq:fdgoal}, so by \eqref{eq:fddecomp} $\E Z_d^2/(\E Z_d)^2\to1$, and
Chebyshev's inequality gives $Z_d/\E Z_d\to1$ in probability.
\end{proof}

\subsection{Growing support size}\label{sec:growingd}

We now let the support size grow with $n$. Throughout this subsection $\iota\in(0,\frac12)$ is fixed, $d=\lfloor n^\iota\rfloor$,
and $Z_d$ is, as before, the number of equilibria whose supports both have size $d$.

\begin{theorem}[Growing support size]\label{thm:G}
Fix $\iota\in(0,\frac12)$ and let $d=\lfloor n^\iota\rfloor$. As $n\to\infty$,
(a) $\log\E Z_d=d\log(\pi(1-\iota)\log n)+o(d)$, and (b) $\E Z_d^2=(1+o(1))(\E Z_d)^2$. Hence $Z_d/\E Z_d\to1$ in
probability, and for every $\varepsilon>0$
\[
\P\big(\log N_n\ge(1-\varepsilon)\,n^\iota\log(\pi(1-\iota)\log n)\big)\to1 .
\]
\end{theorem}

The last statement follows from (a) and (b): by Chebyshev's inequality $\P(Z_d<\frac12\E Z_d)\to0$, we have $N_n\ge Z_d$, and
$\log(\frac12\E Z_d)=(1+o(1))\,n^\iota\log(\pi(1-\iota)\log n)$ because $d=(1+o(1))n^\iota$ and $\log(\pi(1-\iota)\log n)\to\infty$.
Part~(a) also follows from Theorem~1.1 of B\"or\"oczky, Lugosi and Reitzner \cite{BoroczkyLugosiReitzner2024} with
Remark~\ref{rem:polytope}; our proof of it is self-contained, and part~(b) is the new statement.
The proof is purely asymptotic: the constants in it (for instance $d/160$ in region~C and $e^{-40}$ in
Lemma~\ref{lem:Gcond} below) give no usable value of $n_0(\iota)$.

\emph{Conventions.} In this subsection $C$ denotes an absolute constant, which may change from line to line, all statements
hold for $n\ge n_0(\iota)$, and terms $o(1)$ depend only on $n$ and $\iota$; in particular they are uniform in $a$, $b$ and $u$.
This replaces the convention of the rest of this section, where constants may depend on $d$. Nothing in the reduction of the
previous subsection uses that $d$ is fixed: for every $d$ with $2d\le n$, \eqref{eq:fdpd} and \eqref{eq:fddecomp} hold,
$\mathcal Q(a,0)=1$, and for $(a,b)\ne(d,d)$ we have $\mathcal Q(a,b)=\E^\star[\widehat{\mathcal W}\mathcal R]$, with the law $\E^\star$
and the identities \eqref{eq:fdLid} described there. Lemma~\ref{lem:D3} holds for every $k$. We put
$\mathsf L=\log\frac{n-2d}d$ and $n_a=n-2d+a$ (the exponent of the last factor of $\widehat{\mathcal W}$), and, as before,
$\upsilon=a\rho/(1+\rho)\le\frac12\min(a,d)$.

\subsubsection*{Laplace bounds uniform in the support size}
For real $D>0$ and $M\ge1$ let $\mathcal V_{D,M}(t)=-\frac D2t^2+M\log\Phi(t)$, $\mathcal H(D,M)=\log\int e^{\mathcal V_{D,M}(t)}\,dt$, and
let $\E_{D,M}$ denote expectation under the density $e^{\mathcal V_{D,M}-\mathcal H(D,M)}$. Since $\log\Phi$ is concave,
$\mathcal V_{D,M}''\le-D$, and since $\mathcal V_{D,M}'(0)>0$, there is a unique maximiser $\mathsf m_{D,M}>0$, the solution of
$Dm=M\varphi(m)/\Phi(m)$. As $\varphi/\Phi$ is decreasing, $\mathsf m_{D,M}$ is increasing in $M$ and decreasing in $D$. We write
$\mathsf m=\mathsf m_{d,\bar n}$. Under $\E^\star$ the variables $T_1,T_2$ are independent with law $\E_{d,\bar n}$, and
$e^{\mathcal H(d,\bar n)}=(2\pi)^{d/2}\mathcal Z_d(\bar n)$.

\begin{lemma}\label{lem:Glap}
Let $D>0$, $M\ge1$ and $m=\mathsf m_{D,M}$.
\begin{enumerate}
\item[(i)] $\frac12m^2=\log\frac MD-\log(\sqrt{2\pi}\,m)+\xi$ with $0\le\xi\le2D/M$, and $\mathsf m_{D',M}^2\le m^2+2\log\frac D{D'}+\frac{4D}M$
for $D/2\le D'\le D$.
\item[(ii)] $\E_{D,M}(t-m)^{2j}\le(2j-1)!!\,D^{-j}$ for $j\ge1$. Hence $\E_{D,M}t^2\le(m+D^{-1/2})^2$, and
$\E_{D,M}(1+t^2)^2\le3(1+2m^2)^2$ if $D\ge5$.
\item[(iii)] If $D\ge1$, $m\ge7$, $D/2\le D_\circ\le D$ and $M/3\le M_\circ\le M$, then
$\int_{-\infty}^{m-1}e^{-D_\circ t^2/2}(1+t^2)^4\Phi(t)^{M_\circ}dt\le e^{\mathcal H(D,M)-De^m/20}$.
\item[(iv)] If $D\ge1$, $M_\circ\le M$ and $m_\circ=\mathsf m_{D,M_\circ}\ge7$, then $\mathcal H(D,M_\circ)-\mathcal H(D,M)\le3D\log\frac M{M_\circ}+2Me^{-De^{m_\circ}/20}$.
\item[(v)] If $D\ge4$, $M\ge D^2$, $m\ge3$ and $0\le\upsilon\le D/2$, then
$\mathcal H(D-\upsilon,M)-\mathcal H(D,M)\le\frac\upsilon2m^2+\frac{2\upsilon^2}D+\frac{3\upsilon(m+1)}{\sqrt D}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\mathcal V=\mathcal V_{D,M}$ and $\E=\E_{D,M}$.
(i) Taking logarithms in $Dm\Phi(m)=M\varphi(m)$ gives the identity with $\xi=-\log\Phi(m)$, and
$0\le-\log\Phi(m)\le2\bar\Phi(m)\le2\varphi(m)/m=2D\Phi(m)/M$ by the Mills bound. For $D'\in[D/2,D]$ we have
$m'=\mathsf m_{D',M}\ge m$, and subtracting the two identities gives $\frac12(m'^2-m^2)\le\log\frac D{D'}+\frac{2D'}M$.

(ii) Integrating by parts, $\E[(t-m)^{2j-1}\mathcal V'(t)]=-(2j-1)\E(t-m)^{2j-2}$; the boundary terms vanish because $e^{\mathcal V}$
decays faster than any power at $\pm\infty$. Since $\mathcal V'(m)=0$ and $\mathcal V''\le-D$, we have $(t-m)\mathcal V'(t)\le-D(t-m)^2$, so
$D\,\E(t-m)^{2j}\le(2j-1)\E(t-m)^{2j-2}$, and induction gives the bound. Then $\E t^2=m^2+2m\E(t-m)+\E(t-m)^2\le m^2+2mD^{-1/2}+D^{-1}$,
and $(1+t^2)^2\le2(1+2m^2)^2+8(t-m)^4$ gives $\E(1+t^2)^2\le2(1+2m^2)^2+24D^{-2}$.

(iii) For $t\le m-1$, $\Phi(t)^{M_\circ}\le\Phi(m-1)^{M/3}\le\exp(-\frac M3\bar\Phi(m-1))$. By the Mills bound
$\bar\Phi(x)\ge x\varphi(x)/(1+x^2)$ with $x=m-1$, and by $\varphi(m-1)=e^{m-1/2}\varphi(m)$ and $M\varphi(m)=Dm\Phi(m)\ge Dm/2$,
\[
\tfrac M3\bar\Phi(m-1)\ge\tfrac M{3m}\varphi(m-1)\ge\tfrac D6e^{m-1/2}\ge\tfrac D{10}e^m .
\]
Since $D_\circ\ge\frac12$ and $\int e^{-t^2/4}(1+t^2)^4dt\le e^9$, the integral in (iii) is at most $\exp(9-De^m/10)$. On the other hand,
restricting the integral that defines $\mathcal H(D,M)$ to $[m,m+D^{-1/2}]$ and using $M\log\Phi(m)\ge-2M\bar\Phi(m)\ge-2D$ as in (i),
\[
\mathcal H(D,M)\ge-\tfrac12\log D-\tfrac D2m^2-m\sqrt D-\tfrac12-2D\ge-D\big(\tfrac12m^2+m+4\big).
\]
Since $e^m/20\ge\frac12m^2+m+13$ for $m\ge7$, (iii) follows.

(iv) We have $\partial_M\mathcal H(D,M)=\E_{D,M}\log\Phi$. For $t>0$, $-\log\Phi(t)\le\bar\Phi(t)/\Phi(t)\le\varphi(t)/(t\Phi(t))$, and
$-\log\Phi(t)\le2+t^2$ for all $t$. Integrating by parts, $\E\mathcal V'=0$, that is, $\E[\varphi/\Phi]=(D/M)\E t\le(D/M)(m+D^{-1/2})$ by (ii).
Splitting at $t=m/2\le m-1$ and using (iii) with $(D_\circ,M_\circ)=(D,M)$,
\[
-\E\log\Phi\le\frac2m\,\E\frac\varphi\Phi+2\E[(1+t^2)^4;t\le m-1]\le\frac{2D}M\Big(1+\frac1{m\sqrt D}\Big)+2e^{-De^m/20}
\le\frac{3D}M+2e^{-De^m/20}.
\]
We apply this at $(D,M'')$ for $M''\in[M_\circ,M]$, where $\mathsf m_{D,M''}\ge m_\circ$, and integrate over $M''$.

(v) We have $\partial_D\mathcal H(D,M)=-\frac12\E_{D,M}t^2$, so $\mathcal H(D-\upsilon,M)-\mathcal H(D,M)=\frac12\int_{D-\upsilon}^D\E_{D',M}t^2\,dD'$. For
$D'\in[D-\upsilon,D]\subset[D/2,D]$, part (i) and $4D/M\le1$ give $\mathsf m_{D',M}^2\le m^2+3$, hence $\mathsf m_{D',M}\le m+1$, and part (ii)
gives
\[
\E_{D',M}t^2\le m^2+2\log\tfrac D{D'}+\tfrac{4D}M+2(m+1)\sqrt{2/D}+\tfrac2D .
\]
We integrate, and use $\int_{D-\upsilon}^D\log\frac D{D'}dD'\le\upsilon\log\frac D{D-\upsilon}\le\frac{2\upsilon^2}D$ (as $\upsilon\le D/2$),
$\frac{2D}M+\frac1D\le\frac3D\le\frac3{2\sqrt D}$ and $\sqrt2(m+1)+\frac32\le3(m+1)$.
\end{proof}

By Lemma~\ref{lem:Glap}(i) with $(D,M)=(d,\bar n)$, $\frac12\mathsf m^2=\log\frac{\bar n}d-\log(\sqrt{2\pi}\,\mathsf m)+O(d/n)$. This forces
$\mathsf m\le\sqrt{2\log n}$, and since $\log(\bar n/d)=(1-\iota)\log n+o(1)$ and $\mathsf L-\log\frac{\bar n}d=\log\frac{n-2d}{n-d}\ge-\frac{2d}n$,
\begin{equation}\label{eq:Gm}
\mathsf m^2=2(1-\iota)\log n\,(1+o(1)),\qquad\mathsf L-\tfrac12\mathsf m^2\ge\log\mathsf m,\qquad\mathsf m^2\le2\mathsf L .
\end{equation}
Moreover, for $\bar n/3\le M\le\bar n$, part (i) and the monotonicity of the mode give $\frac12\mathsf m_{d,M}^2\ge\frac12\mathsf m^2-\log3-\frac{2d}{\bar n}$,
hence $\mathsf m-1\le\mathsf m_{d,M}\le\mathsf m$. In particular $\mathsf m_{d,M}\ge7$ for these $M$.

\subsubsection*{The first moment}
By \eqref{eq:fdpd}, $p_d=2^{1-d}(d/2\pi)^{1/2}e^{\mathcal H(d,\bar n)}$. Let $\mathcal V=\mathcal V_{d,\bar n}$. Since
$\mathcal V(t)\le\mathcal V(\mathsf m)-\frac d2(t-\mathsf m)^2$, we have $\mathcal H(d,\bar n)\le\mathcal V(\mathsf m)+\frac12\log(2\pi/d)$. For
$t\in[\mathsf m,\mathsf m+1/(d\mathsf m)]$, $\mathcal V(t)\ge\mathcal V(\mathsf m)-\frac d2(t^2-\mathsf m^2)\ge\mathcal V(\mathsf m)-2$, so
$\mathcal H(d,\bar n)\ge\mathcal V(\mathsf m)-2-\log(d\mathsf m)$. By the Mills bounds
$\varphi(\mathsf m)(\mathsf m^{-1}-\mathsf m^{-3})\le\bar\Phi(\mathsf m)\le\varphi(\mathsf m)/\mathsf m$ and $\bar n\varphi(\mathsf m)=d\mathsf m\Phi(\mathsf m)$, we have
$\bar n\bar\Phi(\mathsf m)=d(1+O(\mathsf m^{-2}))$, and $\bar\Phi\le-\log\Phi\le\bar\Phi+\bar\Phi^2$ gives
$\bar n\log\Phi(\mathsf m)=-d+O(d\mathsf m^{-2}+d^2/n)$. With Lemma~\ref{lem:Glap}(i),
\[
\mathcal H(d,\bar n)=-\tfrac d2\mathsf m^2-d+o(d)=-d\log\tfrac{\bar n}d+d\log(\sqrt{2\pi}\,\mathsf m)-d+o(d).
\]
Since $\log\binom nd=d\log\frac nd+d+O(\log d+d^2/n)$ and $d\log\frac n{\bar n}=O(d^2/n)$, we get
\[
\log\E Z_d=2\log\tbinom nd+2\log p_d=d\log\big(\tfrac\pi2\mathsf m^2\big)+o(d)=d\log(\pi(1-\iota)\log n)+o(d)
\]
by \eqref{eq:Gm}. This proves part (a).

\subsubsection*{The bivariate factor, the directions and the determinants}

\begin{lemma}\label{lem:Gbiv}
Let $0\le\rho<1$ and $N\ge0$. Then $\Phi_2(x,y;\rho)\le(\Phi(x)\Phi(y))^{1/2}$ for all $x,y$, and for $x,y\ge0$
\[
\Phi_2(x,y;\rho)^N\le(\Phi(x)\Phi(y))^Ne^{\mathcal X(x)+\mathcal X(y)},\qquad\mathcal X(x)=\mathcal X_{\rho,N}(x)=\frac{N\rho}{\pi\bar\rho}\,e^{-x^2/(1+\rho)}.
\]
\end{lemma}

\begin{proof}
The first claim follows from $\Phi_2(x,y;\rho)\le\min(\Phi(x),\Phi(y))$. By Plackett's identity $\partial_r\Phi_2(x,y;r)=\varphi_2(x,y;r)$.
For $x,y\ge0$ and $0\le r\le\rho$ we have $x^2-2rxy+y^2\ge(1-r)(x^2+y^2)$, so
$\varphi_2(x,y;r)\le(2\pi\bar\rho)^{-1}e^{-(x^2+y^2)/(2(1+\rho))}\le(4\pi\bar\rho)^{-1}(e^{-x^2/(1+\rho)}+e^{-y^2/(1+\rho)})$. Integrating over
$r\in[0,\rho]$ and dividing by $\Phi(x)\Phi(y)\ge\frac14$ gives $N(G-1)\le\mathcal X(x)+\mathcal X(y)$ for $G=\Phi_2(x,y;\rho)/(\Phi(x)\Phi(y))$, and
$G^N\le e^{N(G-1)}$.
\end{proof}

Let $b\ge1$ be the column overlap, $J_0=J_1\cap J_2$, and for $s=1,2$ let $\alpha_s=|u_{s,J_0}|$ be the norm of the restriction of
$u_s$ to $J_0$ and $q_s=(1-\alpha_s^2)^{1/2}$. Put $\mathsf h_b=\frac12(2d-b-1)$ and $\mathsf k_y(x)=x-y+y\log(y/x)$.

\begin{lemma}\label{lem:Gdir}
Let $u_1,u_2$ be independent and uniform on $S^{d-1}_+$ and $1\le b\le d$.
\begin{enumerate}
\item[(i)] $\P(1-\rho\le x)\le e^{8d}x^{\mathsf h_b}$ for $0<x\le1$. Hence $\E[(1-\rho)^{-p};1-\rho\le x]\le e^{8d}x^{\mathsf h_b-p}\mathsf h_b/(\mathsf h_b-p)$ for
$0<p<\mathsf h_b$ and $0<x\le1$.
\item[(ii)] If $b<d$, then $\E e^{\lambda\rho}\le(1-\lambda/d)^{-b}$ for $0\le\lambda<d$, and $\P(\rho\ge x)\le e^{-d\mathsf k_{b/d}(x)}$ for $b/d<x\le1$.
\item[(iii)] If $b\le d-3$, then $\E(q_1q_2)^{-2}=\big((d-2)/(d-b-2)\big)^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The claim on the law of $\rho$ near $1$ in the proof of Proposition~\ref{prop:upperexact}, whose constants are explicit
there, gives for $x\le\frac14$
\[
\P(1-\rho\le x)\le\big(8\cdot4^{d/2}(2x)^{(d-b)/2}\big)^2\cdot8\cdot4^b(2x)^{(b-1)/2}\le512\cdot32^d\,x^{\mathsf h_b}\le e^{8d}x^{\mathsf h_b},
\]
where the first factor is absent if $b=d$ and the second if $b=1$. For $x>\frac14$ the right side exceeds $1$. The moment bound
follows from $\E[X^{-p};X\le x]\le x^{-p}\P(X\le x)+\int_{x^{-p}}^\infty\P(X<s^{-1/p})\,ds$ with $X=1-\rho$.

(ii) Termwise $u_{1j}u_{2j}\le\frac12(u_{1j}^2+u_{2j}^2)$, so $\rho\le\frac12(\alpha_1^2+\alpha_2^2)$, and $\alpha_1^2,\alpha_2^2$ are independent with law
$\mathrm{Beta}(\frac b2,\frac{d-b}2)$. For $X\sim\mathrm{Beta}(p,r)$ and $0\le s<p+r$,
$\E e^{sX}=\sum_{j\ge0}\frac{(p)_j}{(p+r)_j}\frac{s^j}{j!}\le\sum_{j\ge0}\frac{(p)_j}{j!}\big(\frac s{p+r}\big)^j=\big(1-\frac s{p+r}\big)^{-p}$, since
$(p+r)_j\ge(p+r)^j$. With $s=\lambda/2$ this gives the first claim, and Markov's inequality with $\lambda=d(1-b/(dx))$ gives the second.

(iii) The variables $q_1^2,q_2^2$ are independent with law $\mathrm{Beta}(\frac{d-b}2,\frac b2)$, and $\E X^{-1}=(p+r-1)/(p-1)$ for
$X\sim\mathrm{Beta}(p,r)$ with $p>1$.
\end{proof}

The prefactor $\sqrt{\pi d/2}$ in Lemma~\ref{lem:D3} is harmless except when both overlaps are small, where the weights
$\varpi(a)\varpi(b)$ are only of order $(d^2/n)^{a+b}$. There we use the following bound.

\begin{lemma}[Determinant factor, growing supports]\label{lem:GD}
If $1\le b\le d-1$, $\rho<1$ and $T\in(\R\setminus\{0\})^2$, then
\[
\mathcal R(u,T)\le\frac d{d-b}\,\frac1{q_1q_2}\,\frac{16(1+|T|^2)^2}{(1-\rho^2)^2}.
\]
\end{lemma}

\begin{proof}
Let $J_s'=J_s\setminus J_0$ and $w_s=u_{s,J_s'}$, so that $|w_s|=q_s$; we may assume $q_1q_2>0$. Let $\mathfrak G_1$ be the $\sigma$-field
generated by all entries of $A_{\cdot J}$ except those of $A_{I_1J_1'}$. Under $\mathcal C(u,T)$ the rows are independent, and since
$\tilde u_2$ vanishes on $J_1'$, the only constraint that involves $x_i=a_{iJ_1'}$, for $i\in I_1$, is $a_i\cdot\tilde u_1=T_1$. Hence, given
$\mathfrak G_1$, the $x_i$ are independent and $x_i$ is a standard Gaussian vector conditioned on $x_i\cdot w_1=s_i:=T_1-a_{iJ_0}\cdot u_{1,J_0}$.
In an orthonormal basis of $\R^{J_1'}$ whose first vector is $w_1/q_1$, the matrix $M_1$ becomes $[A_{I_1J_0},s/q_1,H]$, where $H$ is a
$d\times(d-b-1)$ matrix of independent $N(0,1)$ entries, independent of $\mathfrak G_1$. Since $s=T_1\one-A_{I_1J_0}u_{1,J_0}$, adding
multiples of the first $b$ columns gives $|\det M_1|=q_1^{-1}|T_1|\,|\det[B_1,H]|$ with $B_1=[A_{I_1J_0},\one]\in\R^{d\times(b+1)}$, and
$\E[|\det[B_1,H]|\mid\mathfrak G_1]=c_{d-b-1}\operatorname{vol}_{b+1}(B_1)$, because the projection of $H$ onto the orthogonal complement of
the columns of $B_1$ is a standard Gaussian matrix in a space of dimension $d-b-1$. As $M_2$ is $\mathfrak G_1$-measurable and
$\operatorname{vol}(B_1)$ does not involve $A_{I_2J_2'}$, the same argument applied twice (the second time with the supports exchanged) gives
\[
\E_{\mathcal C}|\det M_1\det M_2|=\frac{|T_1T_2|}{q_1q_2}\,c_{d-b-1}^2\,\E_{\mathcal C}[\operatorname{vol}(B_1)\operatorname{vol}(B_2)],\qquad B_2=[A_{I_2J_0},\one].
\]
We show below that $\E_{\mathcal C}\operatorname{vol}(B_1)^2\le\frac{d!}{(d-b-1)!}(1+\mathfrak d_1)^2$ with $1+\mathfrak d_1\le4(1+|T|^2)/(1-\rho^2)$, and
likewise for $B_2$. By the Cauchy--Schwarz inequality this gives
\[
\mathcal R=\frac{\E_{\mathcal C}|\det M_1\det M_2|}{d\,|T_1T_2|\,c_{d-1}^2}\le\frac1{q_1q_2}\prod_{j=d-b}^{d-1}\frac j{(\E\chi_j)^2}\,(1+\mathfrak d_1)(1+\mathfrak d_2),
\]
and $(\E\chi_j)^2\ge j^2/(j+1)$, because $\E\chi_j\,\E\chi_{j+1}=j$ and $\E\chi_{j+1}\le(j+1)^{1/2}$. So the product is at most
$\prod_{j=d-b}^{d-1}\frac{j+1}j=\frac d{d-b}$, which proves the lemma.

By the Cauchy--Binet formula, $\operatorname{vol}(B_1)^2=\sum_{I'}\det(B_1[I'])^2$, the sum over the $\binom d{b+1}$ sets $I'\subset I_1$ of size
$b+1$, with $B_1[I']$ the rows of $B_1$ indexed by $I'$. Subtracting $T_1u_{1j}$ times the last column from the column $j\in J_0$ does not
change these determinants, and by the decomposition $a_i=T_1\tilde u_1+(a_i\cdot e)e+\Pi a_i$ in the proof of Lemma~\ref{lem:detup} it turns
row $i$ into $\mathsf z_i=(g_ie_{J_0}+\mathsf v_i,1)$. Here $g_i=a_i\cdot e$ and $\mathsf v_i=(\Pi a_i)_{J_0}$ are independent under $\mathcal C$, $\mathsf v_i$ is centred
Gaussian with covariance $\Pi_{J_0J_0}\preceq I-e_{J_0}e_{J_0}^\top$ (as $\Pi=I-\tilde u_1\tilde u_1^\top-ee^\top$), $g_i=\hat t_1$ for
$i\in I_1\cap I_2$, and for $i\in I_1\setminus I_2$, $g_i$ is a standard normal variable conditioned to be below $\hat t_1$. Since
$|e_{J_0}|\le1$,
\[
\E_{\mathcal C}[\mathsf z_i\mathsf z_i^\top]-I\preceq\begin{pmatrix}(\E g_i^2-1)\,e_{J_0}e_{J_0}^\top&\E g_i\,e_{J_0}\\ \E g_i\,e_{J_0}^\top&0\end{pmatrix}\preceq\mathfrak d_1P,
\qquad\mathfrak d_1=\max_{i\in I_1}\big(|\E g_i|+(\E g_i^2-1)_+\big),
\]
with $P$ the orthogonal projection onto the span of $(e_{J_0},0)$ and $(0,1)$. In the last paragraph of the proof of
Lemma~\ref{lem:D3}, the bounds on $|\E z_i|+(\E z_i^2-1)_+$ hold for every $\lambda\in[0,1]$; for $\lambda=1$ the variable $z_i$ has the law
of $g_i$ (with $\hat T_2=\hat t_1$), so they give $1+\mathfrak d_1\le4(1+|T|^2)/(1-\rho^2)$. By the monotonicity of the form $\mathcal M$
shown in the same proof, $\E_{\mathcal C}\det(B_1[I'])^2\le\mathcal M(I+\mathfrak d_1P,\dots,I+\mathfrak d_1P)=(b+1)!\det(I+\mathfrak d_1P)\le(b+1)!(1+\mathfrak d_1)^2$,
and summing over $I'$ gives the claim.
\end{proof}

\subsubsection*{The conditional integral}

Let $\rho_\iota=\frac14(1-2\iota)$ and $\mathsf m_0=\mathsf m_{d,n-2d}\in[\mathsf m-1,\mathsf m]$.

\begin{lemma}\label{lem:Gcond}
Let $(a,b)\ne(d,d)$ with $b\ge1$, fix $u$ with $\rho<1$, and suppose that $\mathcal R(u,T)\le16\,\mathsf p_u(1+|T|^2)^2(1-\rho^2)^{-2}$ for all
$T$, where $\mathsf p_u$ depends only on $u$. Put $\mathsf S_u=\log(16\mathsf p_u)+(\frac a2+2)\log\frac1{1-\rho^2}+\upsilon\mathsf m^2$. Then:
\begin{enumerate}
\item[(i)] $\log\E^\star[\widehat{\mathcal W}\mathcal R\mid u]\le\mathsf S_u+6d$;
\item[(ii)] if $\rho\le1-e^{-40}$, then
$\log\E^\star[\widehat{\mathcal W}\mathcal R\mid u]\le\mathsf S_u+\frac{4\upsilon^2}d+\frac{6\upsilon(\mathsf m+1)}{\sqrt d}+\mathsf e_nd+8\log\mathsf m+C$, where
$\mathsf e_n\to0$ depends only on $n$ and $\iota$;
\item[(iii)] if $\rho\le\rho_\iota$, then (ii) holds with $\mathsf e_nd$ replaced by $2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Every factor $\Phi(\hat t_s)$ of $\widehat{\mathcal W}$ is at most $1$, and by the second identity in \eqref{eq:fdLid}, without its first
exponential, $L^a\le(1-\rho^2)^{-a/2}e^{\upsilon|T|^2/2}$. Under $\E^\star$ the density of $(T_1,T_2)$ is
$e^{\mathcal V_{d,\bar n}(t_1)+\mathcal V_{d,\bar n}(t_2)-2\mathcal H(d,\bar n)}$, and $(\Phi(t_1)\Phi(t_2))^{\bar n-(d-a)}G^{n_a}=\Phi_2(t_1,t_2;\rho)^{n_a}$ with
$G$ as in Lemma~\ref{lem:Gbiv}. With the assumed bound on $\mathcal R$ and $(1+|T|^2)^2\le(1+T_1^2)^2(1+T_2^2)^2$,
\begin{equation}\label{eq:Gcondint}
\E^\star[\widehat{\mathcal W}\mathcal R\mid u]\le e^{\mathsf S_u-\upsilon\mathsf m^2-2\mathcal H(d,\bar n)}\,\mathcal Y,\qquad
\mathcal Y=\iint\prod_{s=1,2}\Big(e^{-(d-\upsilon)t_s^2/2}(1+t_s^2)^2\Big)\Phi_2(t_1,t_2;\rho)^{n_a}\,dt_1\,dt_2 .
\end{equation}
For $M>0$ let $\mathcal D_M=\int e^{-(d-\upsilon)t^2/2}(1+t^2)^2\Phi(t)^Mdt=e^{\mathcal H(d-\upsilon,M)}\E_{d-\upsilon,M}(1+t^2)^2$. We claim that for
$n_a/2\le M\le\bar n$
\begin{equation}\label{eq:GDM}
\log\mathcal D_M-\mathcal H(d,\bar n)\le\frac\upsilon2\mathsf m^2+\frac{2\upsilon^2}d+\frac{3\upsilon(\mathsf m+1)}{\sqrt d}+3d\log\frac{\bar n}M+4\log\mathsf m+C .
\end{equation}
Indeed, $M\ge\bar n/3$, so $\mathsf m_{d,M}\in[\mathsf m-1,\mathsf m]$, and $M\ge d^2$. Since $\mathsf m_{d-\upsilon,M}\le\mathsf m_{d/2,\bar n}\le\mathsf m+1$ by
Lemma~\ref{lem:Glap}(i), part (ii) gives $\log\E_{d-\upsilon,M}(1+t^2)^2\le4\log\mathsf m+C$. Part (v) at $(d,M)$ bounds
$\mathcal H(d-\upsilon,M)-\mathcal H(d,M)$ by the first three terms of \eqref{eq:GDM}, and part (iv) gives
$\mathcal H(d,M)-\mathcal H(d,\bar n)\le3d\log\frac{\bar n}M+2\bar ne^{-de^{\mathsf m-1}/20}\le3d\log\frac{\bar n}M+1$.

(i) By Lemma~\ref{lem:Gbiv}, $\mathcal Y\le\mathcal D_{n_a/2}^2$. In \eqref{eq:GDM} with $M=n_a/2$ we have $\upsilon\le d/2$, so
$2\upsilon^2/d\le d/2$, $3\upsilon(\mathsf m+1)/\sqrt d\le d/10$, and $3d\log(2\bar n/n_a)\le3d\log2.01\le2.1d$. Hence
$\log\mathcal D_{n_a/2}-\mathcal H(d,\bar n)\le\frac\upsilon2\mathsf m^2+3d$, and \eqref{eq:Gcondint} gives (i).

(ii) Let $\mathsf t_0=\mathsf m_0-1\ge0$ and split $\mathcal Y$ over $\mathsf B=[\mathsf t_0,\infty)^2$ and its complement. On $\mathsf B$, Lemma~\ref{lem:Gbiv} with
$N=n_a$, and the fact that $\mathcal X$ is decreasing on $[0,\infty)$, bound the contribution by $e^{2\mathcal X(\mathsf t_0)}\mathcal D_{n_a}^2$. Off $\mathsf B$ we
use $\Phi_2\le(\Phi(t_1)\Phi(t_2))^{1/2}$ and symmetry; Lemma~\ref{lem:Glap}(iii) with $(D,M,D_\circ,M_\circ)=(d,n_a,d-\upsilon,n_a/2)$, where
$\mathsf m_{d,n_a}\ge\mathsf m_0$, and then part (iv), give
\[
\int_{-\infty}^{\mathsf t_0} e^{-(d-\upsilon)t^2/2}(1+t^2)^2\Phi(t)^{n_a/2}dt\le e^{\mathcal H(d,n_a)-de^{\mathsf m_0}/20}\le e^{\mathcal H(d,\bar n)+2-de^{\mathsf m-1}/20},
\]
so, by the bound on $\mathcal D_{n_a/2}$ in (i), the contribution of the complement of $\mathsf B$ is at most
$2e^{2\mathcal H(d,\bar n)}e^{\upsilon\mathsf m^2/2+3d+2-de^{\mathsf m-1}/20}\le e^{2\mathcal H(d,\bar n)}$. Since the integrand of $\mathcal D_{n_a}$ is at least
$e^{\mathcal V_{d,\bar n}}$, we have $\mathcal D_{n_a}\ge e^{\mathcal H(d,\bar n)}$, and therefore $\mathcal Y\le2e^{2\mathcal X(\mathsf t_0)}\mathcal D_{n_a}^2$. In \eqref{eq:GDM} with
$M=n_a$ the term $3d\log(\bar n/n_a)$ is at most $4d^2/n\le1$. With \eqref{eq:Gcondint} this gives (ii) with $\mathsf e_nd$ replaced by
$2\mathcal X(\mathsf t_0)$, and it remains to bound $\mathcal X(\mathsf t_0)=\mathcal X_{\rho,n_a}(\mathsf t_0)$.

By Lemma~\ref{lem:Glap}(i) at $(d,n-2d)$, $e^{-\mathsf m_0^2/2}\le\sqrt{2\pi}\,\mathsf m_0d/(n-2d)$, and $\mathsf t_0^2\ge\mathsf m_0^2-2\mathsf m_0$, so
$e^{-\mathsf t_0^2/2}\le\mathsf r_nd/n$ with $\mathsf r_n=3\mathsf me^{\mathsf m}$. Hence
\[
\mathcal X(\mathsf t_0)\le\frac{n\rho}{\pi\bar\rho}\Big(\frac{\mathsf r_nd}n\Big)^{2/(1+\rho)}\le\frac{\rho\,\mathsf r_n^2}{\pi\bar\rho}\,d\Big(\frac dn\Big)^{(1-\rho)/(1+\rho)} .
\]
If $\rho\le1-e^{-40}$, then $\bar\rho\ge(1-\rho)^{1/2}\ge e^{-20}$ and $(1-\rho)/(1+\rho)\ge e^{-40}/2$, so $2\mathcal X(\mathsf t_0)\le\mathsf e_nd$ with
$\mathsf e_n=e^{20}\mathsf r_n^2n^{-(1-\iota)e^{-40}/2}$, which tends to $0$ because $\mathsf r_n=e^{O(\sqrt{\log n})}$ by \eqref{eq:Gm}. This proves (ii).

(iii) If $\rho\le\rho_\iota\le\frac14$, then $d(d/n)^{(1-\rho)/(1+\rho)}=d^{2/(1+\rho)}n^{-(1-\rho)/(1+\rho)}\le n^{(2\iota-1+\rho)/(1+\rho)}\le n^{-3(1-2\iota)/5}$,
because $2\iota-1+\rho\le-\frac34(1-2\iota)$ and $1+\rho\le\frac54$. So $2\mathcal X(\mathsf t_0)\le\mathsf r_n^2n^{-3(1-2\iota)/5}\le2$.
\end{proof}

\subsubsection*{Proof of Theorem~\ref{thm:G}(b)}
Write $\mathsf F(a,b)=\varpi(a)\mathcal Q(a,b)$, so that $\E Z_d^2/(\E Z_d)^2=\sum_{a,b}\mathsf F(a,b)\mathsf F(b,a)$ by \eqref{eq:fddecomp}. The term
$(0,0)$ is $\varpi(0)^2\ge(1-d/(n-d))^{2d}\to1$, so it suffices to show that the other terms have sum $o(1)$. Since
$\binom{n-d}{d-a}/\binom nd\le\binom n{d-a}/\binom nd=\prod_{j<a}\frac{d-j}{n-d+a-j}$,
\begin{equation}\label{eq:Gw}
\varpi(a)\le\tbinom da\big(\tfrac d{n-2d}\big)^a=\tbinom dae^{-a\mathsf L},\qquad\varpi(a)\le\tbinom dan^{d-a}\big/\tbinom nd .
\end{equation}

\emph{The corner $a+b\ge2d-5$.} Since $q(a,b)q(b,a)$ is the probability that both support pairs carry an equilibrium, it is at
most $p_d^2$; so $\mathsf F(a,b)\mathsf F(b,a)\le\varpi(a)\varpi(b)/p_d^2\le4^dn^5/(\binom nd^2p_d^2)=4^dn^5/\E Z_d$ by \eqref{eq:Gw} and
\eqref{eq:fdpd}. There are at most $21$ such pairs, and $4^dn^5/\E Z_d\to0$ by part (a).

\emph{Region C: $a+b\le2d-6$ and $\max(a,b)\ge d/160$.} Let $b\ge1$. We use Lemma~\ref{lem:Gcond}(i) with $\mathsf p_u=\sqrt{\pi d/2}$,
which is allowed by Lemma~\ref{lem:D3}, together with $\upsilon\le a/2$, $1-\rho^2\ge1-\rho$, and Lemma~\ref{lem:Gdir}(i) with $x=1$ and
$p=\frac a2+2$; here $\mathsf h_b-p=\frac12(2d-5-a-b)\ge\frac12$, so $\E(1-\rho)^{-p}\le2d\,e^{8d}$. Hence
$\mathcal Q(a,b)\le e^{15d+a\mathsf m^2/2}$, and by \eqref{eq:Gw} and \eqref{eq:Gm}
\[
\mathsf F(a,b)\le\tbinom dae^{-a(\mathsf L-\mathsf m^2/2)+15d}\le e^{16d}\mathsf m^{-a}.
\]
This also holds for $b=0$, where $\mathsf F(a,0)=\varpi(a)$. So each of the at most $(d+1)^2$ terms of region C is at most
$e^{32d}\mathsf m^{-d/160}$, and their sum tends to $0$ because $\mathsf m\to\infty$.

\emph{Small overlaps.} We show that for $a,b<d/160$,
\begin{equation}\label{eq:Gsmall}
\mathsf F(a,b)\le\tbinom dae^{-a\mathsf L/4+o(d)}+2e^{-d/4}.
\end{equation}
For $b=0$ this follows from \eqref{eq:Gw}. For $b\ge1$ we split $\E^\star$ according to the value of $\rho$ and use
Lemma~\ref{lem:Gcond} with $\mathsf p_u=\sqrt{\pi d/2}$. On $\{\rho\le\frac12\}$ we have $\upsilon\le a/3$, so $\upsilon\mathsf m^2\le\frac23a\mathsf L$
by \eqref{eq:Gm}, and part (ii) bounds the contribution to $\mathcal Q(a,b)$ by $\exp(\frac23a\mathsf L+3a+\mathsf e_nd+2\log d)$;
multiplied by $\varpi(a)\le\binom dae^{-a\mathsf L}$, this gives the first term of \eqref{eq:Gsmall}, as $\mathsf L\to\infty$. On
$\{\frac12<\rho\le1-e^{-40}\}$, part (ii) with $\upsilon\mathsf m^2\le a(\mathsf L-\log\mathsf m)$, $(1-\rho^2)^{-a/2-2}\le e^{20a+80}$,
$4\upsilon^2/d\le a$ and $6\upsilon(\mathsf m+1)/\sqrt d\le a$ bounds $\varpi(a)$ times the conditional expectation by
$\binom dae^{22a+o(d)}\le e^{0.18d+o(d)}$, using $\log\binom da\le\frac d{160}\log(160e)\le0.04d$. By Lemma~\ref{lem:Gdir}(ii),
$\P(\rho>\frac12)\le e^{-d\mathsf k_{b/d}(1/2)}\le e^{-0.46d}$, since $\mathsf k_y(x)$ is decreasing in $y\in(0,x)$ and $\mathsf k_{1/160}(\frac12)>0.46$.
On $\{\rho>1-e^{-40}\}$, part (i), $\varpi(a)e^{\upsilon\mathsf m^2}\le\binom da$, and Lemma~\ref{lem:Gdir}(i) with $x=e^{-40}$, $p=\frac a2+2$ and
$\mathsf h_b-p\ge0.99d$ bound the contribution to $\mathsf F(a,b)$ by $\binom dae^{14d+o(d)}e^{-39.6d}\le e^{-d}$. This proves
\eqref{eq:Gsmall}.

Let $\varepsilon_\iota=\rho_\iota/12$.

\emph{Region B: $\varepsilon_\iota d/\mathsf L\le\max(a,b)<d/160$.} The terms are symmetric in $(a,b)$, so we may assume $a\ge b$. Then
$a\ge\varepsilon_\iota d/\mathsf L$ and $\binom da\le(ed/a)^a\le(e\mathsf L/\varepsilon_\iota)^a=e^{o(a\mathsf L)}$, so \eqref{eq:Gsmall} gives
$\mathsf F(a,b)\le e^{-a\mathsf L/8+o(d)}+2e^{-d/4}\le e^{-\varepsilon_\iota d/8+o(d)}$. For the partner, $\binom dbe^{-b\mathsf L/4}\le(de^{-\mathsf L/4})^b/b!\le\exp(de^{-\mathsf L/4})$
and $e^{-\mathsf L/4}=(d/(n-2d))^{1/4}\to0$, so \eqref{eq:Gsmall} gives $\mathsf F(b,a)\le e^{o(d)}$. Hence each of the at most $(d+1)^2$ terms of
region B is at most $e^{-\varepsilon_\iota d/8+o(d)}$, and their sum tends to $0$.

\emph{Region A: $\max(a,b)<\varepsilon_\iota d/\mathsf L$ and $(a,b)\ne(0,0)$.} We show that $\mathcal Q(a,b)\le C\mathsf m^8e^{3(a+b)}$ for all such
$(a,b)$. This is clear if $b=0$, so let $b\ge1$; then $b\le(d-2)/2$, and $a=o(d)$, $a\mathsf L<\varepsilon_\iota d$. On $\{\rho\le\rho_\iota\}$ we use
Lemma~\ref{lem:Gcond}(iii) with $\mathsf p_u=\frac d{d-b}(q_1q_2)^{-1}\le2(q_1q_2)^{-1}$, which is allowed by Lemma~\ref{lem:GD}. Since $\rho\le\frac14$,
$\upsilon\le a\rho$, $\mathsf m^2\le2\mathsf L$, $4\upsilon^2/d\le a$ and $6\upsilon(\mathsf m+1)/\sqrt d\le a$, the conditional expectation is at most
$C\mathsf m^8e^{3a}(q_1q_2)^{-1}e^{2a\mathsf L\rho}$. By the Cauchy--Schwarz inequality and Lemma~\ref{lem:Gdir}(ii),(iii), with
$4a\mathsf L/d\le4\varepsilon_\iota\le\frac1{12}$,
\[
\E\big[(q_1q_2)^{-1}e^{2a\mathsf L\rho}\big]\le\big(\E(q_1q_2)^{-2}\big)^{1/2}\big(\E e^{4a\mathsf L\rho}\big)^{1/2}\le2\big(1-\tfrac{4a\mathsf L}d\big)^{-b/2}\le2e^{b}.
\]
On $\{\rho_\iota<\rho\le1-e^{-40}\}$ we use Lemma~\ref{lem:Gcond}(ii) with $\mathsf p_u=\sqrt{\pi d/2}$: as $\upsilon\mathsf m^2\le a\mathsf L$ and $a=o(d)$,
the conditional expectation is at most $e^{\varepsilon_\iota d+o(d)}$, while $\P(\rho>\rho_\iota)\le e^{-d\mathsf k_{b/d}(\rho_\iota)}\le e^{-\rho_\iota d+o(d)}$ by
Lemma~\ref{lem:Gdir}(ii), because $\mathsf k_y(x)\ge x-y(1+\log(1/y))$ and $b/d\le\varepsilon_\iota/\mathsf L\to0$; this part is at most $1$. On
$\{\rho>1-e^{-40}\}$, Lemma~\ref{lem:Gcond}(i) with $\mathsf p_u=\sqrt{\pi d/2}$ and Lemma~\ref{lem:Gdir}(i) bound the contribution by
$e^{\varepsilon_\iota d+14d+o(d)}e^{-39.6d}\le1$. This proves the claim. With \eqref{eq:Gw}, $\binom da\le d^a$ and
$x_n=e^6d^2/(n-2d)\to0$, the terms of region A have sum at most
\[
C\mathsf m^{16}\sum_{(a,b)\ne(0,0)}x_n^{a+b}\le4C\mathsf m^{16}x_n\le C(\log n)^8n^{2\iota-1}\to0 .
\]

The corner and the regions C, B and A cover all pairs $(a,b)\ne(0,0)$, so $\E Z_d^2/(\E Z_d)^2\to1$. This proves part (b), and
Chebyshev's inequality gives $Z_d/\E Z_d\to1$ in probability.

The restriction $\iota<\frac12$ enters through $d^2/n\to0$, which is used for $\varpi(0)\to1$ and in region A, and through
$\rho_\iota>0$, which makes the factor $e^{2\mathcal X}$ of Lemma~\ref{lem:Gbiv} negligible for small $\rho$.

\section{Discussion}\label{sec:discussion}
The average number of equilibria of a random game exceeds what a typical game has by a factor at least $e^{0.0025n}$.
Part of the reason is that strategies carry qualities that all equilibria share. Conditioning on a few shared
statistics is a familiar device in random graphs: for spanning trees, Hamilton cycles and perfect matchings in $G(n,p)$
the second moment is repaired by conditioning on the number of edges \cite{Janson1994}, and in random regular graphs by
conditioning on the numbers of short cycles (small subgraph conditioning \cite{RobinsonWormald1994,Janson1995}). In the
pure spherical $p$-spin model, by contrast, the second moment of the number of critical points with values near the
ground state matches the squared mean without any conditioning \cite{Subag2017}; random games are not of that kind. What is particular here is that the shared statistics are the $2n$ row and
column sums, that the conditional mean is given by an exact Kac--Rice integral whose upper bound is, at exponential
scale, a functional of their empirical law, and that this reduces the bound to a low-dimensional variational problem
(a supremum over $(\alpha,r,\tau)$ of an infimum over one multiplier) that can be certified essentially to its exact value.

The value $s_c=0.27909$ of our conditional bound still lies above the replica-symmetric prediction $0.27725$ for the typical
rate; if that prediction is correct, conditioning on the qualities does not capture all of the gap, and a finer conditioning,
for instance on the approximate-message-passing fixed point, would be needed to close it. Three problems remain open: proving that
$\frac1n\log N_n$ converges; proving the replica-symmetric value; and proving any exponential lower bound
$N_n\ge e^{cn}$ with high probability, for some $c>0$. Corollary~\ref{cor:everyalpha} shows that the last cannot come from
the second moment of the count at one support size. B\'ar\'any, Vempala and Vetta \cite{BaranyVempalaVetta2007} prove
that with high probability there is an equilibrium with small support; Corollary~\ref{cor:polylog} (which, for fixed $d$,
also follows from their estimates with Remark~\ref{rem:polytope}) and Theorem~\ref{thm:G} show
moreover that $N_n\to\infty$, faster than $\exp(n^\iota)$ for every $\iota<\frac12$, with high probability.

\paragraph{Results in progress.} Two further computations are not part of the results of this paper and are not used above.
(i) A ball-arithmetic bound on the variational formula of Theorem~\ref{thm:Aexact} gives $\beta_2\le0.57157802$, which with
Theorem~\ref{thm:A} would bring $\beta_2$ within $10^{-7}$ of the value in Conjecture~\ref{conj:sharp}; the reduction of the
supremum to a compact box has not been checked independently, and the program (\texttt{code/beta2\_upper.py}) was not rerun
for this version. (ii) A conditional second-moment argument, using Gurvits' capacity bound for permanents, suggests that
$\E[N_n^2\mid R,C]\ge e^{0.0036n}(\E[N_n\mid R,C])^2$ with probability $1-e^{-cn}$; it is not proved in this paper. Updates
will be posted at \url{https://github.com/tatashbar/typical-random-game-fewer-nash-equilibria}.

\paragraph{Programs.} The programs and their saved outputs are in the folder \texttt{code} of the repository; see
Section~\ref{sec:how} and Appendix~\ref{app:cert}.

\section{How this work was carried out}\label{sec:how}

\textbf{Status of the claims:} Proved in the text: Theorems~\ref{thm:A}, \ref{thm:Aexact}, \ref{thm:B}, \ref{thm:cond},
\ref{thm:C} and~\ref{thm:G}, Corollaries~\ref{cor:everyalpha} and~\ref{cor:polylog}, Proposition~\ref{prop:soft}, and all
lemmas and propositions of Sections~\ref{sec:one}--\ref{sec:typical} and~\ref{sec:fixedd}. Theorems~\ref{thm:Aexact},
\ref{thm:cond}, \ref{thm:C} and~\ref{thm:G}, Proposition~\ref{prop:soft} and Corollaries~\ref{cor:everyalpha}
and~\ref{cor:polylog} use no numerical input. Three statements are computer-assisted, and their constants are certified by
interval (ball) arithmetic in Arb through python-flint, under the conventions of Appendix~\ref{app:cert} and relying on the
correctness of Arb's integrator: the bounds $0.2816443\le\beta\le0.28164439$ of Lemma~\ref{lem:betacert}
(\texttt{beta\_lower.py}, \texttt{beta\_cert.py}); the bound $\liminf\frac1n\log\E N_n^2\ge0.5715780$ of
Theorem~\ref{thm:A} (\texttt{cert.py}); and the bound $s_c\le0.279088$ of Lemma~\ref{lem:certcond}, which gives the constant
$0.27909$ of Theorem~\ref{thm:B} (\texttt{certcond\_sharp.py} with \texttt{certlib.py}). Also certified: the fallback
$s_c\le0.2797$ (\texttt{certcond\_tight.py}), the coarser $s_c\le0.2805$ (\texttt{certcond.py}, \texttt{certcond\_v2.py}),
and the lower bounds $s_c\ge0.27908613$ and $s_c\ge0.27907870$ (\texttt{sc\_lower.py}) and $s_c\ge0.27907877$
(\texttt{sc\_cert.py}). Quoted and not proved here: the formula \eqref{eq:beta} for $\beta$ and $\E N_n=e^{\beta n+o(n)}$ of
McLennan and Berg \cite{McLennanBerg2005}, and the standard results named where they are used (Rice formula, Cram\'er's and
the G\"artner--Ellis theorems, Gaussian concentration, Sampford's inequality, results of convex analysis). Numerical and not
certified: the value $0.5715780083$ of $\beta_2$ beyond the certified lower bound and the statement that $\beta_2$ equals it
(Conjecture~\ref{conj:sharp}; floating-point searches of Remark~\ref{rem:numexact}); the bound $\beta_2\le0.57157802$
(\texttt{beta2\_upper.py}, computed but not checked independently and not rerun for this version); the value
$s_c=0.2790861353$ inside the certified interval; the replica-symmetric prediction $\beta^*=0.2772491158$, the
replica-symmetric value at $m=2$, the replicon eigenvalue $0.5758$ and the slope $v$ (\texttt{rs\_quenched.py},
\texttt{rs\_general\_m.py}, \texttt{at\_stability.py}), which are heuristic as well as numerical; the share of $58\%$ of the gap
$\beta-\beta^*$, which assumes that prediction; the quality profile of Remark~\ref{rem:sanov} (\texttt{tilt\_profile.py},
heuristic); the pair exponents of Remark~\ref{rem:pairnum} and after Corollary~\ref{cor:everyalpha}
(\texttt{pair\_small\_alpha.py}); and the values of $\E Z_d$ in Remark~\ref{rem:fixedd} (\texttt{fixed\_d\_mean.py}). Monte Carlo
and enumeration: \texttt{kr\_exact.py} compares the pair identity of Proposition~\ref{prop:pair} with direct simulation in six
small configurations (agreement within two combined standard errors), \texttt{pairtest.py} shows that the determinant factor
$\mathcal R$ is needed, and \texttt{c3\_check.py} compares Proposition~\ref{prop:C3} with simulation. Exact enumeration of all
equilibria for $n\le18$ (\texttt{nashcount.c}) reproduces $\E N_n$ within sampling error and gives
$\E N_n^2/(\E N_n)^2$ between $1.28$ and $1.45$; at these sizes it cannot test the asymptotic statements. For this version the
saved counts were analysed again with \texttt{analyze.py}, which reproduces every enumeration number of Appendix~\ref{app:num}
except the quality regression (which needs the compiled enumerator), and a separately written enumerator, used only in the
checks, confirmed the means and second moments for $n=2,\dots,6$ with $50\,000$ games each. The proofs of the first version
were read line by line in three separate AI-assisted checks, one for Sections~\ref{sec:one}--\ref{sec:second}, one for
Section~\ref{sec:typical} and one for Section~\ref{sec:fixedd} (with the results of other sections that it uses), and the
programs and the earlier literature were checked separately. No error was found in any proof, and no theorem changed. The
text now corrects the following. Hypotheses: Lemma~\ref{lem:D2}, Proposition~\ref{prop:C3} and Lemma~\ref{lem:detlower} now
state $k<n$, which their proofs need and which holds wherever they are used; Lemma~\ref{lem:D1} is stated for $|T_s|$, as its
use in Proposition~\ref{prop:lowerexact} requires; the conditions at the point of Theorem~\ref{thm:A} are stated through the
inequalities that define $\mathcal T(t_0)$; the symmetric tilt problem $\beta_2^{\rm sym}$ of Conjecture~\ref{conj:sharp} is
now defined. Wording: the abstract and the introduction now say ``for all large $n$'', restrict the concentration at fixed
support size to $d\ge2$, call $(\pi\log n)^{d-1}/d$ the asymptotic equivalent of the mean, give the factor $1-\iota$ for growing
supports, say that the conditioning is on the row sums of $A$ and the column sums of $B$ and that the probability bound depends
on $\varepsilon$, and state the equality $\beta_2=0.5715780\ldots$ as an uncertified finding and a conjecture; the share of the
gap removed by conditioning is now stated as $58\%$ under the assumption that the replica prediction is correct, and the
heuristic $0.0025$ of Remark~\ref{rem:sanov} as a lower estimate, not a measure, of the part of the second-moment excess due to
the qualities; the slow convergence in Theorem~\ref{thm:C} and the ineffective constants of Theorem~\ref{thm:G} are now noted.
Credits: the indication that a typical game has exponentially fewer equilibria than the mean is now
credited to the replica computations of Berg and Weigt and of Berg; Theorem~\ref{thm:C}(a) to R\'enyi and Sulanke and to Raynaud, Theorem~\ref{thm:C}(b) to B\'ar\'any, Vempala and
Vetta, and Theorem~\ref{thm:G}(a) to B\"or\"oczky, Lugosi and Reitzner (Remarks~\ref{rem:polytope} and~\ref{rem:fixedd}); with these
credits the abstract and the introduction no longer present the results for fixed support size as new, and what is new for
small supports is the concentration for supports of size $n^\iota$ (Theorem~\ref{thm:G}(b)) and the bound on $\log N_n$ that it gives; the citation of Bizeul and Najim and four bibliographic entries were
corrected. Numbers: the Monte Carlo values after Proposition~\ref{prop:C3} are now those printed by the seeded
\texttt{c3\_check.py}; the worst-rectangle value in Lemma~\ref{lem:certcond} is now given as $0.2790879$, since the log's
enclosure does not show the earlier $0.27908785$; the slope $v$ is
now described by the program that prints the values it comes from; software versions and the checksums of all certificate
programs and of the data were updated. For this version the programs \texttt{beta\_lower.py}, \texttt{beta\_cert.py},
\texttt{cert.py}, \texttt{cert\_check.py}, \texttt{pair\_values.py}, \texttt{sc\_lower.py}, \texttt{sc\_cert.py},
\texttt{certcond.py}, \texttt{certcond\_v2.py} and \texttt{certcond\_tight.py} (the fallback $s_c\le0.2797$) were rerun on a
second machine and reproduced their certified values. For the certificate \texttt{certcond\_sharp.py} ($s_c\le0.279088$, Lemma~\ref{lem:certcond}): it was rerun in full on the second machine in a single process, with the same cells and the same arithmetic, and certified the same bound (this rerun ended after version~v1.0 was made, which reported only its first stage).

\textbf{Programs:} The programs are written in Python~3 (the enumerator in C) and are at
\url{https://github.com/tatashbar/typical-random-game-fewer-nash-equilibria}, in the folder \texttt{code}; the raw
enumeration counts are in \texttt{data/nash\_count\_data.zip}. The certificates need python-flint (Arb); the other programs use
numpy, scipy and mpmath. Each program is run from the folder \texttt{code} with \texttt{python3 -I -B}. The file
\texttt{code/README.md} gives the command, the run time and what each program checks; the saved outputs of the runs made for
this version are in \texttt{code/outputs}, together with the logs of the original runs of \texttt{certcond\_sharp.py} and
\texttt{beta2\_upper.py}. Not rerun for this version: \texttt{nashcount.c} and the programs that need its binary
(\texttt{quality.py}, \texttt{run\_enum.sh}, and the optional last part of \texttt{analyze.py}), because no C compiler was
available, and \texttt{beta2\_upper.py}, which needs four processor cores for about ten minutes and supports no claim of the
paper. The enumeration data in \texttt{nash\_count\_data.zip} were produced by \texttt{nashcount.c}. The proofs establish the
results; the programs certify the constants named above and check the rest numerically.

\textbf{Earlier work:} The rate $\beta$ is due to McLennan and Berg \cite{McLennanBerg2005}. That the typical number of equilibria is exponentially below the mean is indicated by the replica-symmetric
computation of Berg \cite{Berg1999} set against the annealed computation of Berg and Weigt \cite{BergWeigt1999};
the value $0.2772491$ is our evaluation of Berg's replica-symmetric functional at $\kappa=0$. For fixed support size, the mean
in Theorem~\ref{thm:C}(a) follows from the facet counts of R\'enyi and Sulanke \cite{RenyiSulanke1963} and Raynaud
\cite{Raynaud1970}, and the concentration in Theorem~\ref{thm:C}(b) from the estimates of B\'ar\'any, Vempala and Vetta
\cite{BaranyVempalaVetta2007}; for supports of size $n^\iota$ the mean in Theorem~\ref{thm:G}(a) follows from
Theorem~1.1 of B\"or\"oczky, Lugosi and Reitzner \cite{BoroczkyLugosiReitzner2024} (Remark~\ref{rem:polytope}). We found
no earlier rigorous result on the second-moment exponent $\beta_2$, on a bound
$N_n\le e^{(\beta-c)n}$ with high probability, on the conditional rate $s_c$, or on concentration for supports of size $n^\iota$.
The search, on 12 December 2026 (UTC), covered arXiv, Crossref records of all cited works, the works citing Berg and Weigt, Berg,
B\'ar\'any--Vempala--Vetta and McLennan (Semantic Scholar), the web, and GitHub code and issues. Read in full: Berg and Weigt and
Berg (arXiv versions), the journal and conference versions of B\'ar\'any, Vempala and Vetta (from the authors' and an
open repository), B\"or\"oczky, Lugosi and Reitzner (arXiv),
Leroux and Rademacher (arXiv) and McLennan's 1999 working paper. Not opened: McLennan and Berg \cite{McLennanBerg2005} (we
know its abstract only), R\'enyi and Sulanke \cite{RenyiSulanke1963} and
Raynaud \cite{Raynaud1970} (whose result we quote from \cite{BoroczkyLugosiReitzner2024}), Roberts \cite{Roberts2006}, and
several works cited only as background.

\textbf{Use of AI:} {\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems,
Astra~6.2 (OpenAI) and Claude Fable~5.2 (Anthropic), inside his own AI modeling tool, Economic Modeling Studio (``The
Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step
guidance. The research is the author's: he chose the problem, directed the work at each stage, decided which results to
pursue and set the standards of verification. Under that direction the results, their proofs, the programs and certificates
and the first version of the text were produced mainly with Astra~6.2. Claude Fable~5.2 carried out the independent checks of
the proofs, reran the certificates and the programs, searched for earlier work, and made the corrections listed under Status
of the claims: wording, hypotheses of three lemmas and a proposition, credits to earlier work and corrected numbers; no theorem
changed. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable~5.2, which checked the arguments in separate readings and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Limits:} The results are for independent standard normal payoffs; the conditional Kac--Rice formula uses Gaussianity,
and other payoff laws are not treated. We do not prove that $\frac1n\log N_n$ converges, we do not identify the typical rate,
and we prove no exponential lower bound on $N_n$; the replica prediction $0.27725$ is heuristic. The computer-assisted
constants rest on Arb's rigorous quadrature. The proofs of Theorems~\ref{thm:C} and~\ref{thm:G} are asymptotic, with slow
convergence and, for Theorem~\ref{thm:G}, no usable threshold $n_0(\iota)$. The enumeration reaches only $n\le18$. The checks
share the limits of AI-assisted checking, and the results have not yet been peer reviewed.

\appendix
\section{Certified computations}\label{app:cert}
All certificates use ball arithmetic (Arb, via python-flint 0.9.0) at working precision between 64 and 120 bits; since every
enclosure is rigorous, the precision affects only the width of the balls, not their validity. A box is discarded only
when the upper endpoint of the enclosure is below the target; a non-finite enclosure counts as $+\infty$. Targets and
split points may come from floating-point optimisers, since any value gives a valid inequality once it is entered as an
exact decimal. Every inequality that discards a box or closes a case is decided between Arb balls, and a box whose
enclosure is not finite is split further, never discarded; floating point is used only to choose targets, tilts and
split points and to order the work. The original runs used python-flint 0.9.0, numpy 2.5.3 and scipy 1.18.1; the reruns
for this version, whose outputs are saved in the folder \texttt{code/outputs}, used Python 3.11, python-flint 0.9.0, mpmath
1.3.0, numpy 2.4.2 and scipy 1.17.1. No certificate uses mpmath; it is used only by the uncertified cross-checks
\texttt{cert\_check.py}, \texttt{pair\_values.py}, \texttt{exact\_mean.py} and \texttt{fixed\_d\_mean.py}. Each program is run from the
folder \texttt{code} as \texttt{python3 -I -B} followed by the program name, with the default arguments (for
\texttt{certcond\_sharp.py} they are printed at the top of its log). The rigorous quadrature is Arb's \texttt{acb\_calc\_integrate}
(through \texttt{acb.integral} in python-flint), and the certificates rely on its correctness.

\subsection*{Analytic facts used by the certificates}
\emph{Domain truncation.} If $\alpha<10^{-4}$ then $g\le H(\alpha)<0.00103$; if $\alpha>0.999$ then $g\le H(\alpha)-\alpha\log2<0$; if
$u\ge12$ and $\alpha\ge10^{-4}$ then $g\le H(\alpha)-72\alpha\le\alpha(1+\log(1/\alpha))-72\alpha<0$; if $u\le-4$ then
$g\le H(\alpha)+(1-\alpha)\log\Phi(-4)\le\log(1+\Phi(-4))<3.2\cdot10^{-5}$ by the identity
$\sup_\alpha[H(\alpha)+(1-\alpha)\log a+\alpha\log b]=\log(a+b)$. So $2g\le0.0021$ off $[10^{-4},0.999]\times[-4,12]$, and the same holds
for $g-\alpha I$.

\emph{Monotonicity of $\mathcal J$.} $\mathcal J'(u)=2e^{-u^2/2}(1/\sqrt{2\pi}-u/2)/(\Phi(u)+\frac12e^{-u^2/2})$, so $\mathcal J$ increases on
$(-\infty,u_0]$ and decreases on $[u_0,\infty)$, $u_0=\sqrt{2/\pi}$, with $\mathcal J(u_0)=\beta$.

\emph{Derivative bounds.} Let $F(z,\lambda)=\log D$, $D=\Phi(z)+e^\lambda\varphi(z)$ and $p=e^\lambda\varphi/D\in(0,1)$. Since
$D_z=\varphi(1-e^\lambda z)$, $D_{zz}=-\varphi(z+e^\lambda-e^\lambda z^2)$ and $\varphi/D\le e^{-\lambda}$,
\begin{gather*}
|F_z|\le e^{-\lambda}+|z|,\qquad|F_{zz}|\le2z^2+3e^{-\lambda}|z|+1+e^{-2\lambda},\\
|F_{z\lambda}|=|p(-z-F_z)|\le2|z|+e^{-\lambda},\qquad0<F_\lambda<1,\qquad F_{\lambda\lambda}=p(1-p)\le\tfrac14.
\end{gather*}
In part (iv), $\lambda=c(\sigma)+\mu$ with $\mu$ fixed on each strip, and since $c$ increases, $e^{-\lambda}\le e^{-c(s_i)-\mu}$ on the strip
$[s_i,s_{i+1}]$; over all strips used this is at most $0.782$. (The linear term $-\varkappa(\sigma-s_i)$ of part (iv) changes only the $\sigma$-gradient.) For $f(\sigma,\tau)=\Psi(\sigma,\tau,c(\sigma)+\mu)$ and
$z=\tau-\sigma Z$, $f_{\tau\tau}=\E F_{zz}$, $f_{\sigma\tau}=\E[-ZF_{zz}+c'F_{z\lambda}]$ and
$f_{\sigma\sigma}=\E[Z^2F_{zz}-2Zc'F_{z\lambda}+c'^2F_{\lambda\lambda}+c''F_\lambda]$, with $c'=\sigma/(1+\sigma^2)$ and $|c''|\le1$;
differentiation under $\E$ is justified by the polynomial bounds above. On a box, $|z|\le\tau_{\max}+\sigma_{\max}|Z|$ with $\tau_{\max},\sigma_{\max}$ the largest
$|\tau|,\sigma$, so each Hessian entry is bounded by exact Gaussian moments $\E|Z|^m=2^{m/2}\Gamma(\frac{m+1}2)/\sqrt\pi$, and
$\sup_Qf\le f(c)+|f_\sigma(c)|h_\sigma+|f_\tau(c)|h_\tau+\frac12(M_{\sigma\sigma}h_\sigma^2+2M_{\sigma\tau}h_\sigma h_\tau+M_{\tau\tau}h_\tau^2)$
for a box of half-widths $h$ around $c$ (Taylor with Lagrange remainder).

\emph{Tails.} Integrals over $Z$ are computed by rigorous quadrature on $|Z|\le10$. With $\varepsilon_0=2\Phi(-10)$,
$\varepsilon_1=\E[|Z|;|Z|>10]=2\varphi(10)$ and $\varepsilon_2=\E[Z^2;|Z|>10]=2(10\varphi(10)+\Phi(-10))$, the tail of $\E F$ is at most
$\varepsilon_0\log(1+e^{\lambda}/\sqrt{2\pi})$, that of $\E|F_z|$ at most $(e^{-\lambda}+\tau_{\max})\varepsilon_0+\sigma_{\max}\varepsilon_1$, and that of the
$\sigma$-gradient at most $(e^{-\lambda}+\tau_{\max})\varepsilon_1+\sigma_{\max}(\varepsilon_2+\varepsilon_0)$; all are below $1.2\cdot10^{-21}$.

\emph{The $\tau$-tails in the proof of Theorem~\ref{thm:B}} hold with $L=8$. By the estimate there and
$K_k(1+\sigma^2)^{k/2}\le e^{n[\alpha(\frac12\log2\pi-\log2)+\frac\alpha2\log\frac1{1-\alpha}+o(1)]}$ (from $1+\sigma^2\le1/(1-\alpha)$), the contribution of
$|\tau|>L$ is at most $e^{n\,e(\alpha)+o(n)}$ with $e(\alpha)=\log2+\frac\alpha{1-\alpha}+\alpha(\frac12\log2\pi-\log2)+\frac\alpha2\log\frac1{1-\alpha}-\frac{\alpha L^2}4$.
On $U$, $e$ is largest at $\alpha=0.282$, since its derivative $\frac1{(1-\alpha)^2}+\frac12\log2\pi-\log2+\frac12\log\frac1{1-\alpha}+\frac{\alpha}{2(1-\alpha)}-\frac{L^2}4$ is negative on all of $U$ (every term but the last increases in $\alpha$, and at $\alpha=0.35$ the sum is about $-12.9$); there $e\le0.694+0.393+0.064+0.047-4.512<-3.3$.

\subsection*{Certificates}
\begin{itemize}
\item \texttt{beta\_lower.py}: $\beta\ge0.2816443824$ (point evaluation). \texttt{beta\_cert.py}: $\beta\le0.28164439$
(563 boxes, centred form, analytic reduction to $[0.01,0.99]\times[0,3]$; box endpoints are dyadic and entered as exact balls).
\item \texttt{cert.py}: lower bound $0.571578008274653$ for the pair exponent at the explicit point of
Section~\ref{sec:second} (decimal inputs entered as exact balls), with $\Phi_2$ enclosed from below by a rigorous integral. \texttt{cert\_check.py}
recomputes the same point in 30-digit arithmetic, with the tilt moments obtained by two-dimensional quadrature rather
than closed forms: $\rho=0.283805095392846$, rate $0.000744380380211228$, exponent $0.571578008274653267$.
\item \texttt{certcond\_sharp.py} with \texttt{certlib.py}: parts (i)--(iv) of Lemma~\ref{lem:certcond}, hence $s_c\le0.279088$. In the original run, the rectangles of part (iv) are $693$ cells, obtained from a $34\times19$ grid
of $U\times W_r$ by $47$ bisections, with $44$ distinct $r$-rates and $81$ distinct multipliers $\mu_R$ between $-74/1024$ and
$91/1024$. The strip bounds of Lemma~\ref{lem:reduction}(f) are certified for $2\,113$ pairs of a strip and a multiplier, on
$434$ strips, with $312\,471$ boxes; parts (i), (ii) and (iii) use $38\,754$, $25\,585$ and $136$ boxes. The rates in part (ii)
are at least $0.0060193$ for $r\ge1.67$ and $0.0069019$ for $r\le1.48$. The worst
rectangle, $\alpha\in[0.308,0.310]$ and $r\in[1.5759375,1.57625]$, with $\mu_R=-9/1024$ and $I_R\approx1.868\cdot10^{-5}$, gives
the enclosure $[0.27908785\pm2.51\cdot10^{-9}]$, below $0.2790879$. The original run took about $9$ minutes ($547$ seconds) on
$4$ cores with $64$-bit balls; its log is saved as \texttt{code/outputs/certcond\_sharp\_original.log}. With several worker
processes the program uses the \texttt{fork} start method, which exists on Linux and macOS; where it is not available, or with
the option \texttt{SERIAL=1}, the program evaluates the same tasks one after the other in a single process, with the same cells,
strips, multipliers and ball arithmetic. For this version the program was rerun in full on a second machine in a single process; it certified the same bound $s_c\le0.279088$ with the same $693$ cells, $2\,113$ (strip, multiplier) pairs, $312\,471$ boxes and worst rectangle as the original log, in about $10\,155$ seconds (\texttt{code/outputs/certcond\_sharp\_serial.txt}).
\item \texttt{certcond\_tight.py}: the simpler fallback described after Lemma~\ref{lem:certcond}, with the multiplier fixed at
$\lambda=c(\sigma)$, a $29\times15$ grid of cells and $44$ strips: $s_c\le0.2797$ ($435$ cells, worst cell $0.27956$, $4\,290$ strip
boxes; $72$ seconds in the original run and about $370$ seconds in a single process here). It already gives $N_n\le e^{-0.0019n}\E N_n$ with probability $1-e^{-cn}$. With $\lambda$ fixed, targets $0.2793$ to $0.2795$ fail even with twice as many
strips; the obstruction is the fixed multiplier, not the cells of $r$. \texttt{certcond.py} and \texttt{certcond\_v2.py}: the coarser bound $s_c\le0.2805$.
\item \texttt{sc\_lower.py}: the lower bounds $s_c\ge0.27907870$ and $s_c\ge0.27908613$ of Remark~\ref{rem:sclower}.
\texttt{sc\_cert.py}: the separately written bound $s_c\ge0.27907877$ at $r=\pi/2$.
\end{itemize}
The programs \texttt{beta\_lower.py}, \texttt{beta\_cert.py}, \texttt{cert.py}, \texttt{cert\_check.py}, \texttt{pair\_values.py},
\texttt{sc\_lower.py}, \texttt{sc\_cert.py}, \texttt{certcond.py}, \texttt{certcond\_v2.py} and \texttt{certcond\_tight.py} were rerun
for this version on a second machine, in a single process, and reproduced the certified values stated here. Since the original
runs, the certificate programs have changed only in comments, in the way a program finds the files next to it, for
\texttt{certcond\_sharp.py} in the single-process option described above, and for \texttt{sc\_cert.py} in the default bound it
checks and prints (now $0.27907877$, the value quoted in Remark~\ref{rem:sclower}); no numerical step has changed. SHA-256 checksums of
the certificate programs and of the data archive, as published:
{\footnotesize
\begin{tabbing}
\texttt{nash\_count\_data.zip}\quad\=\kill
\texttt{beta\_lower.py}\>\texttt{659d397bc040b4d6ff1d1ad81d84dc33633c0333a430c16005372b0784adcd48}\\
\texttt{beta\_cert.py}\>\texttt{4c66088a8456b1df333908e8cbe95e2930bd85358e210fac62575b98a7eb56c4}\\
\texttt{cert.py}\>\texttt{9c414e7a2727f5ad41cd79498cc95033cda6062724976291b256665177c93c88}\\
\texttt{certcond.py}\>\texttt{8ae0e71669721af2d5418348e7b24ca4fd360c20838de07f99c4133bd8d15d29}\\
\texttt{certcond\_v2.py}\>\texttt{1105cd17b1044cd21b80b5007d7a980d3a058a6dbfba24608410dbf3cb1d48d7}\\
\texttt{certcond\_tight.py}\>\texttt{464d049f84b40b5539e70289d2c86aff64cde308b4b35615c115c53b26b2338b}\\
\texttt{certcond\_sharp.py}\>\texttt{f6cfd02a54ef644f328bddea17ce9ee5ebffb592bad0e350c95d53e8b95f9d83}\\
\texttt{certlib.py}\>\texttt{4ee05031ba9b9cf599166cc83ac100dcc46f5e2934985c6c92d2cc3d078aa64e}\\
\texttt{sc\_lower.py}\>\texttt{798513e9b4e15a4494993939d4dfeec161231e7696fc33717668b47af04d2f77}\\
\texttt{sc\_cert.py}\>\texttt{aba692cae1e6f26362328b4c2e90df255898f2f46f707de6232b58632f779a1e}\\
\texttt{beta2\_upper.py}\>\texttt{94bcebc6b62f34ce07ae31b83fa6811c81ab7c5fbe19061e2fb4d4f5ffe18726}\\
\texttt{nash\_count\_data.zip}\>\texttt{75dbd22f03276f1b27c7cee3d6251a912e15268ec7b44e46c4dae4d86d529a95}
\end{tabbing}}

\section{Numerical and heuristic results}\label{app:num}
These results are not used in the proofs.
\begin{itemize}
\item \emph{Exact enumeration} (\texttt{nashcount.c}, a C program; it was not rerun for this version, since no C compiler was
available on the second machine). For each game the program walks the whole $1$-skeleton of
player 2's best-response polytope $\{y\ge0:(A+c)y\le\one\}$, whose nonzero vertices are the support pairs where the
$A$-half of the equilibrium conditions holds, and tests the $B$-half at each vertex. It was checked against an
independent brute-force support enumeration (\texttt{brute.py}) on $300$ games for each $n=2,\dots,7$ (no mismatch); every count is odd,
as it must be for nondegenerate games, and no even count occurred at any $n$. Games with a ratio or sign test closer than
$10^{-9}$ (relative) are flagged ($205$ of $10\,000$ games at $n=16$, $196$ of $2\,000$ at $n=18$, none for $n\le8$) and are included as counted in double
precision; excluding them changes the ratio below at $n=16$ only from $1.3387$ to $1.3397$. Sample sizes are $10^5$ games
for $n\le10$, then $5\cdot10^4$ ($n=11,12$), $2\cdot10^4$ ($13,14$), $10^4$ ($15,16$), $4\,000$ ($17$) and $2\,000$ ($18$). The sample
means of $N_n$ match Lemma~\ref{lem:one} (all $|z|\le1.71$; the largest is $1.701$, at $n=13$). The ratio $\E N_n^2/(\E N_n)^2$, estimated as the sample second
moment over the squared sample mean, is $1.280\pm0.001$ ($n=2$), $1.445\pm0.002$ ($n=5$), $1.384\pm0.002$ ($n=10$),
$1.339\pm0.006$ ($n=16$), $1.330\pm0.009$ ($n=17$) and $1.359\pm0.014$ ($n=18$). $\operatorname{Var}\log N_n$ is $0.38$--$0.55$ for
$4\le n\le16$ and is not yet growing. In a linear regression of $\log N_n$ on symmetric functions of the centred qualities of each player (sums of squares,
cubes and fourth powers, maximum and minimum), the explained variance grows from
$0.063$ ($n=4$) to $0.20$ ($n=15,16$) and $0.26$ ($n=18$), and is still growing; the sum
of squares alone explains $0.049$ to $0.21$. The slope on $\sum_i(t_i-\bar t)^2+\sum_j(t'_j-\bar t')^2$ is between $-0.040$ and
$-0.033$ at every $n$ from $4$ to $18$, with ordinary least-squares standard error at most $0.0008$ for $n\le16$, $0.0011$ at $n=17$ and $0.0015$ at
$n=18$ (\texttt{quality.py}; its output is saved as \texttt{code/outputs/quality\_regression\_original.json}). The raw counts are
in \texttt{data/nash\_count\_data.zip}, and \texttt{run\_enum.sh} regenerates them from the seed. All numbers of this item except
the regression, which needs the row and column sums regenerated by the compiled enumerator, are recomputed from the archive by
\texttt{analyze.py} (saved output \texttt{code/outputs/analyze.txt}). For this version a separately written enumerator, used only
in the checks, gave the same means and second moments within sampling error for $n=2,\dots,6$ ($50\,000$ games each).
\item \emph{Replica-symmetric computation} (\texttt{rs\_quenched.py}, \texttt{rs\_general\_m.py},
\texttt{at\_stability.py}): typical rate $0.2772491158$ at support fraction $0.3035$; replicon eigenvalue $0.576$.
The conditional rate $s_c$ was computed in three ways (direction on the sphere, direction on the simplex, and the
replica functional at $q_0=1$), which agree to ten digits; \texttt{typical\_bound2.py} prints the value $0.2790861353$, and the
other two computations are not among the published programs. A scan over $\alpha\in[0.28,0.35]$ finds no maximum of the
variational problem other than the interior one.
\item \emph{Quality profile} (\texttt{tilt\_profile.py}): the numbers in Remark~\ref{rem:sanov}.
\end{itemize}


\begin{thebibliography}{99}
\bibitem{AchlioptasPeres2004} D.~Achlioptas and Y.~Peres, The threshold for random $k$-SAT is $2^k\log2-O(k)$, \emph{J. Amer. Math. Soc.} 17 (2004), 947--973.
\bibitem{AlonRudovYariv2021} N.~Alon, K.~Rudov and L.~Yariv, Dominance solvability in random games, arXiv:2105.10743 (2021).
\bibitem{AmietEtAl2021} B.~Amiet, A.~Collevecchio, M.~Scarsini and Z.~Zhong, Pure Nash equilibria and best-response dynamics in random games, \emph{Math. Oper. Res.} 46 (2021), 1552--1572.
\bibitem{AuffingerBenArousCerny2013} A.~Auffinger, G.~Ben Arous and J.~\v{C}ern\'y, Random matrices and complexity of spin glasses, \emph{Comm. Pure Appl. Math.} 66 (2013), 165--201.
\bibitem{AzaisWschebor2009} J.-M.~Aza\"is and M.~Wschebor, \emph{Level Sets and Extrema of Random Processes and Fields}, Wiley, 2009.
\bibitem{BaranyVempalaVetta2007} I.~B\'ar\'any, S.~Vempala and A.~Vetta, Nash equilibria in random games, \emph{Random Structures Algorithms} 31 (2007), 391--405.
\bibitem{BaranyVempalaVettaFOCS} I.~B\'ar\'any, S.~Vempala and A.~Vetta, Nash equilibria in random games, in \emph{Proc. 46th Annual IEEE Symposium on Foundations of Computer Science (FOCS 2005)}, 2005, 123--131. doi:10.1109/SFCS.2005.52.
\bibitem{BenArousFyodorovKhoruzhenko2021} G.~Ben Arous, Y.~V.~Fyodorov and B.~A.~Khoruzhenko, Counting equilibria of large complex systems by instability index, \emph{Proc. Natl. Acad. Sci. USA} 118 (2021), e2023719118.
\bibitem{Berg1999} J.~Berg, Statistical mechanics of random two-player games, \emph{Phys. Rev. E} 61 (2000), 2327--2339. arXiv:cond-mat/9910357.
\bibitem{BergEngel1998} J.~Berg and A.~Engel, Matrix games, mixed strategies, and statistical mechanics, \emph{Phys. Rev. Lett.} 81 (1998), 4999--5002. arXiv:cond-mat/9809265.
\bibitem{BergWeigt1999} J.~Berg and M.~Weigt, Entropy and typical properties of Nash equilibria in two-player games, \emph{Europhys. Lett.} 48 (1999), 129--135. arXiv:cond-mat/9905076.
\bibitem{BizeulNajim2021} P.~Bizeul and J.~Najim, Positive solutions for large random linear systems, \emph{Proc. Amer. Math. Soc.} 149 (2021), 2333--2348. arXiv:1904.04559.
\bibitem{BoroczkyLugosiReitzner2024} K.~J.~B\"or\"oczky, G.~Lugosi and M.~Reitzner, Facets of high-dimensional Gaussian polytopes, \emph{J. Geom. Anal.} 34 (2024), no.~3, Paper No.~69. doi:10.1007/s12220-023-01440-5. arXiv:1808.01431.
\bibitem{CojaOghlanPanagiotou2016} A.~Coja-Oghlan and K.~Panagiotou, The asymptotic $k$-SAT threshold, \emph{Adv. Math.} 288 (2016), 985--1068. arXiv:1310.2728.
\bibitem{CollevecchioEtAl2024} A.~Collevecchio, H.~A.~Mimun, M.~Quattropani and M.~Scarsini, Basins of attraction in two-player random ordinal potential games, arXiv:2407.05460 (2024).
\bibitem{DaskalakisDimakisMossel2011} C.~Daskalakis, A.~G.~Dimakis and E.~Mossel, Connectivity and equilibrium in random games, \emph{Ann. Appl. Probab.} 21 (2011), 987--1016.
\bibitem{DemboZeitouni} A.~Dembo and O.~Zeitouni, \emph{Large Deviations Techniques and Applications}, 2nd ed., Springer, 1998.
\bibitem{Dresher1970} M.~Dresher, Probability of a pure equilibrium point in $n$-person games, \emph{J. Combin. Theory} 8 (1970), 134--145.
\bibitem{Fyodorov2004} Y.~V.~Fyodorov, Complexity of random energy landscapes, glass transition, and absolute value of the spectral determinant of random matrices, \emph{Phys. Rev. Lett.} 92 (2004), 240601.
\bibitem{Galla2007} T.~Galla, Two-population replicator dynamics and number of Nash equilibria in matrix games, \emph{Europhys. Lett.} 78 (2007), 20005. arXiv:q-bio/0608032.
\bibitem{Heinrich2023} T.~Heinrich, Y.~Jang, L.~Mungo, M.~Pangallo, A.~Scott, B.~Tarbush and S.~Wiese, Best-response dynamics, playing sequences, and convergence to equilibrium in random games, \emph{Internat. J. Game Theory} 52 (2023), 703--735. arXiv:2101.04222.
\bibitem{HartRinottWeiss2008} S.~Hart, Y.~Rinott and B.~Weiss, Evolutionarily stable strategies of random games, and the vertices of random polygons, \emph{Ann. Appl. Probab.} 18 (2008), 259--287.
\bibitem{Janson1994} S.~Janson, The numbers of spanning trees, Hamilton cycles and perfect matchings in a random graph, \emph{Combin. Probab. Comput.} 3 (1994), 97--126.
\bibitem{Janson1995} S.~Janson, Random regular graphs: asymptotic distributions and contiguity, \emph{Combin. Probab. Comput.} 4 (1995), 369--405.
\bibitem{Keiding1997} H.~Keiding, On the maximal number of Nash equilibria in an $n\times n$ bimatrix game, \emph{Games Econom. Behav.} 21 (1997), 148--160.
\bibitem{Kivimae2023} P.~Kivimae, The ground state energy and concentration of complexity in spherical bipartite models, \emph{Comm. Math. Phys.} 403 (2023), 37--81. arXiv:2107.13138.
\bibitem{LacroixDoussalRos2026} B.~Lacroix-A-Chez-Toine, P.~Le Doussal and V.~Ros, Typical number and stability of equilibria in large non-reciprocal complex systems, arXiv:2611.08324 (2026).
\bibitem{LerouxRademacher2025} B.~Leroux and L.~Rademacher, Estranged facets and $k$-facets of Gaussian random point sets, \emph{J. Appl. Probab.} 62 (2025), 859--875. doi:10.1017/jpr.2024.114. arXiv:2307.00687.
\bibitem{Ledoux2001} M.~Ledoux, \emph{The Concentration of Measure Phenomenon}, Amer. Math. Soc., 2001.
\bibitem{McLennan2005} A.~McLennan, The expected number of Nash equilibria of a normal form game, \emph{Econometrica} 73 (2005), 141--174.
\bibitem{McLennanBerg2005} A.~McLennan and J.~Berg, Asymptotic expected number of Nash equilibria of two-player normal form games, \emph{Games Econom. Behav.} 51 (2005), 264--295.
\bibitem{PangalloEtAl2019} M.~Pangallo, T.~Heinrich and J.~D.~Farmer, Best reply structure and equilibrium convergence in generic games, \emph{Sci. Adv.} 5 (2019), eaat1328.
\bibitem{Powers1990} I.~Y.~Powers, Limiting distributions of the number of pure strategy Nash equilibria in $N$-person games, \emph{Internat. J. Game Theory} 19 (1990), 277--286.
\bibitem{QuintShubik1997} T.~Quint and M.~Shubik, A theorem on the number of Nash equilibria in a bimatrix game, \emph{Internat. J. Game Theory} 26 (1997), 353--359.
\bibitem{RinottScarsini2000} Y.~Rinott and M.~Scarsini, On the number of pure strategy Nash equilibria in random games, \emph{Games Econom. Behav.} 33 (2000), 274--293.
\bibitem{Roberts2006} D.~P.~Roberts, Nash equilibria of Cauchy-random zero-sum and coordination matrix games, \emph{Internat. J. Game Theory} 34 (2006), 167--184.
\bibitem{RobinsonWormald1994} R.~W.~Robinson and N.~C.~Wormald, Almost all regular graphs are Hamiltonian, \emph{Random Structures Algorithms} 5 (1994), 363--374.
\bibitem{Raynaud1970} H.~Raynaud, Sur l'enveloppe convexe des nuages de points al\'eatoires dans $\mathbb R^n$.~I, \emph{J. Appl. Probab.} 7 (1970), 35--48. doi:10.1017/S0021900200026917.
\bibitem{RenyiSulanke1963} A.~R\'enyi and R.~Sulanke, \"Uber die konvexe H\"ulle von $n$ zuf\"allig gew\"ahlten Punkten, \emph{Z. Wahrscheinlichkeitstheorie verw. Gebiete} 2 (1963), 75--84. doi:10.1007/BF00535300.
\bibitem{Rockafellar1970} R.~T.~Rockafellar, \emph{Convex Analysis}, Princeton University Press, 1970.
\bibitem{RosBenArousBiroliCammarota2019} V.~Ros, G.~Ben Arous, G.~Biroli and C.~Cammarota, Complex energy landscapes in spiked-tensor and simple glassy models: ruggedness, arrangements of local minima, and phase transitions, \emph{Phys. Rev. X} 9 (2019), 011003. arXiv:1804.02686.
\bibitem{RosEtAl2023} V.~Ros, F.~Roy, G.~Biroli, G.~Bunin and A.~M.~Turner, Generalized Lotka--Volterra equations with random, nonreciprocal interactions: the typical number of equilibria, \emph{Phys. Rev. Lett.} 130 (2023), 257401.
\bibitem{Sampford1953} M.~R.~Sampford, Some inequalities on Mill's ratio and related functions, \emph{Ann. Math. Statist.} 24 (1953), 130--132.
\bibitem{Stanford1995} W.~Stanford, A note on the probability of $k$ pure Nash equilibria in matrix games, \emph{Games Econom. Behav.} 9 (1995), 238--246.
\bibitem{vonStengel1999} B.~von Stengel, New maximal numbers of equilibria in bimatrix games, \emph{Discrete Comput. Geom.} 21 (1999), 557--568.
\bibitem{Subag2017} E.~Subag, The complexity of spherical $p$-spin models: a second moment approach, \emph{Ann. Probab.} 45 (2017), 3385--3450.
\bibitem{Villani2009} C.~Villani, \emph{Optimal Transport: Old and New}, Springer, 2009.
\end{thebibliography}
\end{document}